%% file: abelian-ubc.tex
\documentclass[11pt]{article}
\input{shared/preamble.tex}

\hypersetup{pdftitle={Uniform boundedness of rational torsion for
  abelian varieties over global function fields},
  pdfauthor={Fengyuan Lin}}

\title{Uniform Boundedness of Rational Torsion\\
for Abelian Varieties over Global Function Fields}
\author{Fengyuan Lin}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every prime power $q$ and every $g\ge1$ we prove that the rational
torsion subgroup of a $g$-dimensional abelian variety over $\F_q(T)$
has order bounded in terms of $q$ and $g$ alone. The bound covers the
whole torsion group, including its $p$-primary part, and makes no
assumption on polarization or reduction. Over a finite extension of
$\F_q(T)$ of degree at most $d$, the same holds with a bound depending
on $q$, $g$ and $d$. The proof first replaces a variety by a radicial
isogenous one of controlled height without changing its rational points.
It then fixes one principally polarized ambient variety and uses local
semipositive metrics, including at wildly ramified places, to construct
sections vanishing to high order at all rational torsion points. A zero
estimate and a rational descent step place a bounded multiple of a
torsion point on a strictly smaller abelian subvariety. Since the ambient
is fixed, there are at most eight such steps.
\end{abstract}

\tableofcontents

\input{abelian-ubc/introduction.tex}
\input{abelian-ubc/base-field.tex}
\input{abelian-ubc/normalization.tex}
\input{abelian-ubc/ambient.tex}
\input{abelian-ubc/heights.tex}
\input{abelian-ubc/local-bumps.tex}
\input{abelian-ubc/moving-periods.tex}
\input{abelian-ubc/multiplicity.tex}
\input{abelian-ubc/sections.tex}
\input{abelian-ubc/descent.tex}

\bibliographystyle{plainnat}
\bibliography{abelian-ubc/references}

\end{document}

%% file: shared/preamble.tex
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
  urlcolor=blue,linktoc=all]{hyperref}
\setlist[enumerate]{leftmargin=2.2em,itemsep=.2em,topsep=.3em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\input{shared/math-macros.tex}

%% file: shared/math-macros.tex
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\st}{\mathrm{st}}
\newcommand{\HN}{\mathrm N}
\newcommand{\can}{\mathrm{can}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dep}{\mathfrak h}

%% file: abelian-ubc/introduction.tex
\section{Introduction}\label{sec:intro}

The uniform boundedness conjecture predicts that for every number field
$K$ and every integer $g\ge1$ there is a constant $B(K,g)$ such that
$\#A(K)_\tor\le B(K,g)$ for every $g$-dimensional abelian variety $A/K$;
see \citet[Conjecture~1.1]{GG}. Here $A(K)_\tor$ denotes the group of
rational torsion points. We prove the corresponding statement over
global function fields.

Throughout, $q=p^f$ is a power of a prime $p$, where $f\ge1$.

\begin{theorem}[Uniform boundedness]\label{thm:ubc}
  For every prime power $q$ and every integer $g\ge1$ there is a
  constant $B(q,g)$ such that
  \begin{equation}\label{eq:torsion-bound}
    \#A(\F_q(T))_\tor\le B(q,g)
  \end{equation}
  for every $g$-dimensional abelian variety $A/\F_q(T)$.
\end{theorem}

The bound is for the entire torsion group, including its $p$-primary
part, and it is uniform over all $A$: no polarization type, reduction
type, height or conductor is fixed. Proposition~\ref{prop:finite-extension}
deduces the analogous bound over every finite extension $L/\F_q(T)$, with
a constant depending on $q$, $g$ and an upper bound for $[L:\F_q(T)]$;
in particular every global function field has such a bound in each
dimension.

\subsection{What has to be overcome}\label{sec:intro-difficulties}
Fix $g$ and a $K$-simple $g$-dimensional abelian variety $A$ over
$K=\F_p(T)$ (the reduction to this case is explained below). The goal is
to bound the order of a single rational torsion point $Q$ by a constant
depending only on $p$ and $g$. Three features of the problem shape the
proof.

\emph{The height of $A$ is unbounded.} Every argument that turns a
torsion point into an estimate must compare the arithmetic size of $A$
with something. The natural size is the Hodge height, but it is
unbounded in families, and so are the genus, bad support and
ramification of the field over which $A$ acquires semistable reduction.
Section~\ref{sec:normalization} trades the height for the logarithmic
canonical degree $m$ of that semistabilizing curve, by passing along
radicial isogenies that are bijective on rational points. This does not
bound anything yet: $m$ is unbounded as well. What saves the argument is
that $m$ will reappear, place by place, in the local estimates of
Section~\ref{sec:local-bumps}, with matching weights. The decisive
inequality~\eqref{eq:cancellation} is a ratio in which the unbounded
quantities cancel; none of them is ever assumed bounded.

\emph{Small sections only see one variety at a time.} The core estimate
(Theorem~\ref{thm:multiplicity}) constructs, on an abelian variety $H$,
a section of a power of a fixed line bundle which vanishes to high order
at every rational torsion point, with the ratio between degree and
multiplicity controlled. A zero estimate (Lemma~\ref{lem:covering} and
Proposition~\ref{prop:geometric-capture}) then shows that a bounded
multiple of $Q$ lies on a proper abelian subvariety. To iterate, one must
apply the same estimate to that subvariety. If each step formed a new
auxiliary variety, the dimensions could not be controlled and nothing
would bound the number of steps.

\emph{A geometric subvariety need not be rational.} The zero estimate
produces an abelian subvariety over an algebraic closure. To continue
over $K$, it must be replaced by an abelian $K$-subvariety, at the cost
of a further bounded multiplier and a bounded increase of degree.

\subsection{The structure of the proof}\label{sec:intro-outline}
The proof has six stages, one per block of sections.

\begin{enumerate}[label=\arabic*.]
\item \emph{Base field} (Section~\ref{sec:base-field}). Weil
  restriction and transport by Frobenius reduce every finite extension
  of $\F_q(T)$ to $\F_q(T)$, and $\F_q(T)$ to $K=\F_p(T)$.
\item \emph{Height normalization} (Section~\ref{sec:normalization}).
  Proposition~\ref{prop:height} replaces $A$ by a radicial isogenous
  $A_*\to A$, bijective on $K$-points, whose semistable height is at most
  $C_{g,p}\max(0,m)$.
\item \emph{One ambient variety} (Section~\ref{sec:ambient}). Either $A$
  is geometrically isogenous to a constant abelian variety, and
  Lemma~\ref{lem:constant} bounds point orders by a Weil-number
  argument, or we embed $A_*$ in $Z=(A_*\times A_*^\vee)^4$, which is
  principally polarized of dimension $G=8g$. This ambient is never
  changed. Every abelian $K$-subvariety of $Z$ is isogenous to $A_*^r$
  with $1\le r\le8$ (Lemma~\ref{lem:ambient}); this is what bounds the
  number of descent steps by eight.
\item \emph{Heights and weights} (Section~\ref{sec:heights}). For each
  abelian $K$-subvariety $H\subset Z$ we compare its Néron height with
  that of $Z$, keep the different of the semistabilizing extension, and
  bound the component energy of $H$. A Cauchy--Schwarz argument with
  place weights then bounds the height of $H$ by a uniform multiple of an
  \emph{inverse moment} $I_H$; see~\eqref{eq:cancellation}.
\item \emph{Local bumps and uniform multiplicity}
  (Sections~\ref{sec:local-bumps}--\ref{sec:multiplicity}). At each bad
  place we construct a nonnegative semipositive perturbation of the
  canonical metric, vanishing at all integral points of interest, whose
  mean is at least a uniform multiple of the local term of $I_H$. Tame
  toric places use a cosine bump; places where deep inertia fixes the
  periods use a congruence ideal; places where deep inertia moves some
  periods need the construction of Section~\ref{sec:moving}. Summing,
  perturbing the canonical metric and counting sections yields
  Theorem~\ref{thm:multiplicity}.
\item \emph{Strict dimension descent and the bound}
  (Sections~\ref{sec:sections}--\ref{sec:descent}). The covering lemma,
  the geometric capture argument and the rational core give
  Theorem~\ref{thm:strict-descent}: a bounded multiple of $Q$ lies on a
  strictly smaller abelian $K$-subvariety of $Z$ of bounded degree. After
  at most eight steps the subvariety is zero, which bounds the order of
  $Q$ (Theorem~\ref{thm:point-orders}). A counting lemma turns this into
  a bound for the group, and induction over simple factors finishes the
  proof.
\end{enumerate}

\subsection{Relation to other work}\label{sec:intro-relation}
The overall strategy follows Gao and Gu: perturb canonical adelic metrics
by local bumps, construct small sections, and compare their first
nonzero jets with cotangent slopes and a zero estimate
\citep[\S1.3 and Propositions~7.1--7.2]{GG}. Their inverse-component
invariant and bump-integral estimate are also used here
\citep[Proposition~5.1]{GG}. Gao and Gu trace the small-section approach
to Vojta's Arakelov proof of the Mordell conjecture; the general
framework is not claimed as new here.

What is specific to positive characteristic in this paper is the
point-preserving height normalization, the zero estimate with full
ideal-power jets in place of derivatives with factorial denominators,
and the local constructions at wildly ramified places, including places
where the inertia fixes some period directions and moves others. The
geometric inputs are the integral logarithmic crystalline realization of
\citet{KT03}, the degeneration theory of \citet{FC90}, the cubical and
theta-model theorems of \citet{MB85}, and Gubler's description of
canonical measures \citep{Gub10}. They are cited at their points of use.

\subsection{Conventions}\label{sec:conventions}
An \emph{abelian subvariety} of an abelian variety over a field $F$ is a
closed subgroup scheme which is itself an abelian variety over $F$; it
is not merely a factor up to isogeny. A \emph{geometric} abelian
subvariety is one defined over an algebraic closure. All morphisms and
inclusions are over the field under discussion unless another field is
named. For an isogeny $f:U\to X$ we say that $f$ is \emph{incoming} to
$X$; it is \emph{radicial} if it is purely inseparable, equivalently if
its kernel is infinitesimal. Such an isogeny is injective on points over
any field. We write $\mu_{\max}$ and $\mu_{\min}$ for the largest and
smallest Harder--Narasimhan slopes of a vector bundle on a curve, and
$P_V$ for the Harder--Narasimhan polygon of $V$. The symbol $\ord_x$
denotes the order of vanishing with respect to the powers of the
maximal ideal $\mathfrak m_x$, that is, the full ideal-power multiplicity.

%% file: abelian-ubc/base-field.tex
\section{Reduction of the base field}\label{sec:base-field}

This section is independent of the rest of the paper. It shows that the
whole problem reduces to the rational function field over the prime
field, and that a bound over $\F_q(T)$ in all dimensions gives a bound
over every finite extension. Two tools are used: Weil restriction along
separable extensions, which multiplies the dimension by the degree, and
transport of structure along the field isomorphism $x\mapsto x^{p^a}$,
which handles the purely inseparable part.

\begin{proposition}[Finite extensions]\label{prop:finite-extension}
  Suppose that for every $n\ge1$ a finite constant $B(q,n)$ bounds
  $\#X(\F_q(T))_\tor$ for all $n$-dimensional abelian varieties
  $X/\F_q(T)$. Let $L/\F_q(T)$ be a finite extension of degree at most
  $d$. Then every $g$-dimensional abelian variety $A/L$ satisfies
  \begin{equation}\label{eq:base-bound}
    \#A(L)_\tor\le\max_{1\le n\le d}B(q,gn).
  \end{equation}
\end{proposition}

\begin{proof}
  Put $K_q=\F_q(T)$.

  \emph{Step 1: separable extensions.} If $L/K_q$ is separable, then
  $X=\Res_{L/K_q}A$ is an abelian variety over $K_q$ of dimension
  $g[L:K_q]$, and $X(K_q)=A(L)$ as groups; see
  \citet[\S7.6, p.~192, and Proposition~5, pp.~195--196]{BLR90}.
  Hence $\#A(L)_\tor=\#X(K_q)_\tor\le B(q,g[L:K_q])$, and
  $[L:K_q]\le d$.

  \emph{Step 2: the inseparable part.} In general let $E$ be the maximal
  separable subextension of $L/K_q$, and write $[L:E]=p^a$. Since $L$ is
  a function field in one variable over the perfect field $\F_q$, one has
  $[L:L^{p^a}]=p^a$. The extension $L/E$ is purely inseparable of degree
  $p^a$, so $x^{p^a}\in E$ for every $x\in L$, that is,
  $L^{p^a}\subset E$. Comparing degrees gives $L^{p^a}=E$. Thus
  $\phi(x)=x^{p^a}$ is a field isomorphism $\phi:L\xrightarrow{\sim}E$.
  Transporting $A$ along $\phi$ gives an abelian variety $A_0/E$ of
  dimension $g$ together with a group isomorphism $A(L)\simeq A_0(E)$.
  This is transport by a field isomorphism; it is not a claim that
  relative Frobenius is surjective on $L$-points. Step~1 applied to
  $A_0/E$, with $[E:K_q]\le d$, gives~\eqref{eq:base-bound}.
\end{proof}

\begin{remark}\label{rem:base-field}
  (1) Weil restriction cannot be applied directly to a purely
  inseparable extension: the result need not be an abelian variety. This
  is why Step~2 is needed.

  (2) The bound~\eqref{eq:base-bound} takes a maximum over $n$ rather
  than using $B(q,gd)$; no monotonicity of $n\mapsto B(q,n)$ is assumed.

  (3) Step~1 applied to the constant extension $\F_q(T)/\F_p(T)$, which
  is separable of degree $f$, shows that the bound for $\F_p(T)$ in
  dimension $fg$ is a bound for $\F_q(T)$ in dimension $g$:
  \begin{equation}\label{eq:prime-field}
    B(q,g)=B(p,fg)\quad\text{is admissible.}
  \end{equation}

  (4) Let $F$ be a global function field with exact constant field
  $\F_q$. Choose a separating transcendental element $t\in F$ and put
  $d_F=[F:\F_q(t)]$. Then $F/\F_q(t)$ is finite separable and the
  proposition gives $\#A(F)_\tor\le\max_{1\le n\le d_F}B(q,gn)$ for every
  $g$-dimensional $A/F$.
\end{remark}

By~\eqref{eq:prime-field}, from Section~\ref{sec:normalization} until
the end of the proof of Theorem~\ref{thm:ubc} in
Section~\ref{sec:descent} we work over
\[
  K=\F_p(T),
\]
whose smooth proper model is $\mathbb P^1_{\F_p}$. Places of $K$ are
closed points $v$ of $\mathbb P^1_{\F_p}$, and $\deg v=[\kappa(v):\F_p]$.

%% file: abelian-ubc/normalization.tex
\section{Point-preserving height normalization}\label{sec:normalization}

We work over $K=\F_p(T)$. The aim of this section is to replace an
abelian variety of possibly huge height by an isogenous one whose height
is controlled by the geometry of a fixed semistabilizing curve, without
changing the group of rational points.

\subsection{Setting and statement}\label{sec:normalization-setting}
Let $X/K$ be an abelian variety of dimension $g\ge1$. Fix a finite
separable Galois extension $L/K$ over which $X$ has everywhere
semistable reduction. Let $k_L$ be the exact constant field of $L$ and
$C_L/k_L$ the smooth proper curve with function field $L$. For every
abelian variety $Y/K$ isogenous to $X$, the base change $Y_L$ is again
everywhere semistable and has the same places of good reduction
\citep[\S7.3, Propositions~6--7, pp.~180--181]{BLR90}. For such $Y$ write
$G_Y\to C_L$ for the identity component of the Néron model of $Y_L$; it
is semiabelian. Put
\[
  E_Y=e^*\Omega^1_{G_Y/C_L},\qquad h_L(Y)=\deg_{k_L}\det E_Y,
\]
where $e$ is the zero section. Thus $E_Y$ is the invariant cotangent
bundle, of rank $\dim Y$, and $h_L(Y)$ is the (unnormalized) semistable
Hodge height. It is a nonnegative integer
\citep[V, Proposition~2.2 and Lemma~3.4, pp.~164--166]{FC90}.

Let $S_L$ be the reduced divisor of places of $C_L$ at which $G_X$ is
not an abelian scheme; by the isogeny invariance just quoted it is the
same for every $Y$ isogenous to $X$. Put
\[
  \Omega_S=\Omega^1_{C_L/k_L}(S_L),\qquad
  m=\deg_{k_L}\Omega_S=2g(C_L)-2+\deg_{k_L}S_L,
\]
where $\deg_{k_L}[w]=[k(w):k_L]$, and write
\[
  m_+=\max(0,m),\qquad \delta=\max(0,2g(C_L)-2)\le m_+.
\]
In this section $F$ denotes the absolute Frobenius of $C_L$, while for
an abelian variety $U/K$ we write $F_U:U\to U^{(p)}$ for its relative
Frobenius over $K$. An isogeny $f:U\to X$ is of \emph{height one} if
$\ker f\subset U[F_U]$; it is then radicial.

\begin{proposition}[Point-preserving height normalization]
  \label{prop:height}
  In this setting there is a radicial isogeny $X_*\to X$ over $K$, of
  $p$-power degree and bijective on $K$-points, such that
  \begin{equation}\label{eq:height-normalization}
    h_L(X_*)\le C_{g,p}\max(0,m),\qquad C_{g,p}=2g^2p^{g-1}.
  \end{equation}
  The same field $L$ and the same divisor $S_L$, hence the same $m$,
  serve for $X_*$ and for every intermediate variety.
\end{proposition}

\paragraph{Strategy.}
The isogeny $X_*\to X$ is a composite of height-one isogenies
$f:U\to X$, each produced from a subbundle $\mathcal K\subset E_X$.
Three facts are needed.
\begin{enumerate}[label=(\alph*)]
\item \emph{Lifting} (Lemma~\ref{lem:lifting}). A point of $X(K)$ not in
  $f(U(K))$ gives a nonzero map from
  $\mathcal K_f=\ker(f^*:E_X\to E_U)$ to the line bundle $\Omega_S$. So if
  every slope of $\mathcal K_f$ exceeds $m$, then $f$ is bijective on
  $K$-points.
\item \emph{Construction} (Lemma~\ref{lem:height-arrow}). A subbundle
  $\mathcal K\subset E_X$ which is horizontal for the Gauss--Manin
  connection and stable under the dual of the restricted $p$-power map
  is $\mathcal K_f$ for an actual height-one isogeny $f:U\to X$ over $K$,
  and $h_L(U)=h_L(X)-\frac{p-1}{p}\deg\mathcal K$.
\item \emph{Existence} (Lemma~\ref{lem:height-step}). If
  $h_L(X)>C_{g,p}m_+$, Harder--Narasimhan theory produces such a
  $\mathcal K$ with $\mu_{\min}(\mathcal K)>m_+$.
\end{enumerate}
Then $h_L$ strictly decreases while all $K$-points are preserved, and the
iteration stops below~\eqref{eq:height-normalization}. The inputs are a
slope estimate for Frobenius pullbacks (Section~\ref{sec:frob-slopes})
and the integral crystalline realization of Kato and Trihan
(Section~\ref{sec:realization}).

\subsection{Frobenius pullback and slopes}\label{sec:frob-slopes}

\begin{lemma}\label{lem:frob-slopes}
  For a vector bundle $V$ of rank $r$ on $C_L$,
  \begin{equation}\label{eq:frob-slopes}
    \mu_{\max}(F^*V)\le p\mu_{\max}(V)+(r-1)\delta,\qquad
    \mu_{\min}(F^*V)\ge p\mu_{\min}(V)-(r-1)\delta.
  \end{equation}
\end{lemma}

\begin{proof}
  Recall that $F^*V$ carries the canonical (Cartier) connection
  $\nabla_{\can}$, and by Cartier descent its horizontal subbundles are
  exactly the pullbacks $F^*W$ of subbundles $W\subset V$.

  First let $V$ be semistable, and let
  $0\subsetneq\mathcal F_1\subsetneq\cdots\subsetneq\mathcal F_k=F^*V$ be
  the Harder--Narasimhan filtration of $F^*V$, with slopes
  $\nu_1>\cdots>\nu_k$ of the graded pieces. Fix $i<k$. The composite of
  $\nabla_{\can}$ with the projection gives an $\OO$-linear map
  $\mathcal F_i\to(F^*V/\mathcal F_i)\otimes\Omega^1_{C_L/k_L}$. If it were
  zero, $\mathcal F_i$ would be horizontal, hence $\mathcal F_i=F^*W$ with
  $\mu(W)=\mu(\mathcal F_i)/p>\mu(F^*V)/p=\mu(V)$, contradicting
  semistability. So it is nonzero, and therefore
  \[
    \nu_i=\mu_{\min}(\mathcal F_i)\le
    \mu_{\max}\bigl((F^*V/\mathcal F_i)\otimes\Omega^1\bigr)
    =\nu_{i+1}+2g(C_L)-2.
  \]
  Each of the at most $r-1$ gaps $\nu_i-\nu_{i+1}$ is thus at most
  $\delta$ (if $2g(C_L)-2<0$ there is no gap at all). Since
  $\nu_k\le\mu(F^*V)=p\mu(V)\le\nu_1$, we get
  $\nu_1\le p\mu(V)+(r-1)\delta$ and $\nu_k\ge p\mu(V)-(r-1)\delta$.

  In general let $\mathrm{gr}_j$ be the semistable graded pieces of the
  Harder--Narasimhan filtration of $V$, of ranks $r_j\le r$. As $F$ is
  flat, $F^*V$ is filtered with graded pieces $F^*\mathrm{gr}_j$, so
  $\mu_{\max}(F^*V)\le\max_j\bigl(p\mu(\mathrm{gr}_j)+(r_j-1)\delta\bigr)
  \le p\mu_{\max}(V)+(r-1)\delta$, and symmetrically for $\mu_{\min}$.
\end{proof}

\subsection{The integral crystalline realization}\label{sec:realization}
Let $X$ be as in Section~\ref{sec:normalization-setting} and put
$Y=X^\vee$. The logarithmic crystalline realization of $Y$, in the
covariant convention, provides on $C_L$:
\begin{enumerate}[label=(R\arabic*)]
\item a locally free sheaf $H_X$ of rank $2g$ with a logarithmic
  connection $\nabla:H_X\to H_X\otimes\Omega_S$, and an exact sequence
  of locally free sheaves
  \begin{equation}\label{eq:paired-integral}
    0\longrightarrow E_X\longrightarrow H_X\xrightarrow{\ q\ }
    \mathcal V\longrightarrow0,\qquad \mathcal V=\Lie(G_Y),
  \end{equation}
  in which the quotient is the Lie algebra of the identity component of
  the Néron model of $Y_L$, also at the bad places;
\item $\OO$-linear maps $F_H:F^*H_X\to H_X$ and $V_H:H_X\to F^*H_X$,
  horizontal for $\nabla$ and the canonical connections, with saturated
  images and
  \[
    \im V_H=F^*E_X=\ker F_H,\qquad \ker V_H=\im F_H.
  \]
\end{enumerate}
These are the integral exact sequences of
\citet[\S\S4.7--4.8, Lemma~5.3 and Example~5.4(b),
pp.~561--565]{KT03}. On the good open set the functorial de~Rham
realization agrees with the Hodge sequence of $X$
\citep[I.3, pp.~14--15]{FC90}. The Gauss--Manin connection followed by
$q$ gives the Kodaira--Spencer (Higgs) map $E_X\to\mathcal V\otimes\Omega_S$.

Since $\ker F_H=F^*E_X$, the map $F_H$ factors through a saturated
horizontal inclusion
\[
  c:F^*\mathcal V\hookrightarrow H_X .
\]
Write $P_Y:F^*\Lie(G_Y)\to\Lie(G_Y)$ for the restricted $p$-power map
and $\nu_X=P_X^\vee:E_X\to F^*E_X$ for the dual of the restricted
$p$-power map of $\Lie(G_X)$.

\begin{lemma}\label{lem:conjugate}
  \begin{enumerate}[label=(\roman*)]
  \item $q\circ c=P_Y$.
  \item $V_H|_{E_X}=(F^*i_E)\circ\nu_X$, where $i_E:E_X\to H_X$ is the
    inclusion.
  \item If a saturated subbundle $\mathcal D\subset\mathcal V$ is killed
    by $P_Y$, then $c(F^*\mathcal D)$ is a saturated horizontal subbundle
    of $H_X$ contained in $E_X$ and killed by $\nu_X$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (i) Both sides are maps of locally free sheaves, so it suffices to
  compare them on the good open set. There the covariant structural
  Frobenius is induced by the relative Verschiebung of $Y$, and
  naturality of the Lie quotient gives $q\circ F_H=dV_Y\circ F^*q$.
  Equivalently, relative Frobenius on $H^1(X,\OO_X)$ is the tangent map
  of pullback on $\mathrm{Pic}^0_X$, that is, the differential of the
  Verschiebung of $Y$. It remains to recall the standard identity
  $dV_Y=P_Y$. In the distribution algebra of the formal group, with
  $\delta_a$ dual to $t^a$ for a coordinate $t$ and $v=\delta_1$, one has
  $[p]_*\delta_p=\sum_{a_1+\cdots+a_p=p}\delta_{a_1}\cdots\delta_{a_p}=v^p$,
  because the nonconstant tuples fall into cyclic orbits of size $p$ with
  equal products. As $F_*\delta_p=v^{(p)}$ and $[p]=V\circ F$, this gives
  $dV(v^{(p)})=v^{[p]}$, and $p$-semilinearity gives $dV_Y=P_Y$.

  (ii) The same comparison on the good open set, using the actual
  duality between $X$ and $Y$, gives the identity there, and both sides
  are maps of locally free sheaves.

  (iii) Saturation and horizontality hold because $c$ is a saturated
  horizontal inclusion and $F^*\mathcal D$ carries the canonical
  connection. By (i), $q(c(F^*\mathcal D))=P_Y(F^*\mathcal D)=0$, so
  $c(F^*\mathcal D)\subset E_X$. As $c$ factors $F_H$ and
  $V_H\circ F_H=0$ (because $\ker V_H=\im F_H$), $V_H$ kills
  $c(F^*\mathcal D)$; by (ii) and injectivity of $F^*i_E$, so does $\nu_X$.
\end{proof}

\subsection{Frobenius roots}\label{sec:frobenius-roots}

\begin{lemma}\label{lem:actual-frobenius-root}
  An abelian variety $B/K$ with zero Kodaira--Spencer map is isomorphic
  to $U^{(p)}$ for an abelian variety $U/K$. Every homomorphism between
  two such Frobenius twists $U^{(p)}\to U'^{(p)}$ is $\phi^{(p)}$ for a
  unique homomorphism $\phi:U\to U'$.
\end{lemma}

\begin{proof}
  Let $\partial=d/dT$, so that $\ker\partial=K^p$ and $\partial^p=0$.

  \emph{A horizontal derivation.} The obstruction to lifting $\partial$
  to a derivation of $\OO_B$ lies in
  $H^1(B,T_{B/K})=H^1(B,\OO_B)\otimes\Lie(B)$: local lifts differ by a
  tangent-valued Čech cocycle. Contracting with invariant differentials
  identifies this class with the Kodaira--Spencer map, since these
  contractions are precisely the off-Hodge components of the Gauss--Manin
  derivative. So a lift $D$ exists. Two lifts differ by a global
  relative vector field, that is, by an invariant one; subtracting the
  invariant field with the appropriate value at the origin, we may
  assume $e^*\circ D=\partial\circ e^*$, and $D$ is then unique. Now $D^p$
  lifts $\partial^p=0$, so it is a relative vector field, hence
  invariant; it vanishes at the origin because $e^*D^p=\partial^pe^*=0$.
  Therefore $D^p=0$.

  \emph{Compatibility with the group law.} The difference
  $m^*\circ D-(D\otimes1+1\otimes D)\circ m^*$ is a $K$-linear derivation
  with values in $\OO_{B\times B}$, i.e.\ a section of the pullback of
  $T_{B/K}$, which is the trivial bundle with fibre $\Lie(B)$. By
  properness it is constant, and it vanishes at the origin, so it is
  zero. The same argument applies to inversion and to homomorphisms
  between two such varieties: a homomorphism intertwines the normalized
  derivations.

  \emph{Descent.} Every open subset is $D$-stable. On an affine open
  $\Spec R$ put $R_0=\ker D$ and $K_0=K^p\subset R_0$. The operator
  $\Pi(r)=\sum_{j=0}^{p-1}(-T)^jD^j(r)/j!$ takes values in $R_0$, and
  \[
    r=\sum_{i=0}^{p-1}\frac{T^i}{i!}\,\Pi(D^ir),\qquad
    K\otimes_{K_0}R_0\xrightarrow{\ \sim\ }R.
  \]
  Injectivity of the last map follows by successively differentiating a
  relation with coefficients $1,T,\ldots,T^{p-1}$. The invariant
  coefficients of finitely many generators of $R$ show that $R_0$ is of
  finite presentation over $K_0$. The formulas
  $r\mapsto\sum_{i<p}\epsilon^iD^i(r)/i!$ are the corresponding descent
  datum for the $\alpha_p$-torsor $\Spec K\to\Spec K_0$. The affine
  descents glue, and smoothness, properness, the group law and the origin
  descend by faithfully flat descent. We obtain $B_0/K_0$ with
  $B_0\otimes_{K_0}K\simeq B$. Relabelling $K_0$ through the isomorphism
  $K\to K_0$, $a\mapsto a^p$, gives $U/K$ with $U^{(p)}\simeq B$.

  A homomorphism of Frobenius twists commutes with the normalized
  derivations, so its affine maps preserve the invariants and descend.
  Uniqueness holds because base change along $K_0\to K$ is faithful.
\end{proof}

\subsection{Height-one isogenies from horizontal subbundles}
\label{sec:height-arrow}

\begin{lemma}\label{lem:height-arrow}
  Let $\mathcal K\subset E_X$ be a nonzero saturated subbundle which is
  horizontal in $H_X$ and satisfies $\nu_X(\mathcal K)\subset F^*\mathcal K$.
  Suppose its generic fibre is defined over $K$. Then there is a
  height-one isogeny $f:U\to X$ over $K$ such that
  \begin{equation}\label{eq:drop}
    \ker(f^*:E_X\to E_U)=\mathcal K,\qquad
    h_L(U)=h_L(X)-\frac{p-1}{p}\deg\mathcal K.
  \end{equation}
\end{lemma}

\begin{proof}
  Put $k=\rk\mathcal K$ and $r=g-k$, and let $\mathcal D\subset\Lie(G_X)$
  be the annihilator of $\mathcal K$ under the duality
  $E_X=\Lie(G_X)^\vee$; it is saturated of rank $r$.

  \emph{Step 1: an integral height-one subgroup.} Dualizing, the
  condition $\nu_X(\mathcal K)\subset F^*\mathcal K$ says exactly that
  $P_X(F^*\mathcal D)\subset\mathcal D$, i.e.\ $\mathcal D$ is closed
  under the restricted $p$-power map. Brackets vanish because the group
  is commutative. The restricted enveloping algebra of $\mathcal D$ is
  locally free with basis $d_1^{a_1}\cdots d_r^{a_r}$, $0\le a_i<p$, for a
  local frame $(d_i)$. Since $\mathcal D$ is saturated, it embeds as a
  direct-summand Hopf subalgebra in the distribution algebra of the
  Frobenius kernel $G_X[F]$. Dualizing gives a finite locally free closed
  subgroup scheme $\mathcal J\subset G_X[F]$ of rank $p^r$ with Lie
  algebra $\mathcal D$.

  \emph{Step 2: the smooth quotient.} We construct $G_X/\mathcal J$
  locally. On a smooth affine chart $\Spec R$ on which $\mathcal D$ is
  free, the $R$-span of $\mathcal D$ is a module of derivations closed
  under brackets and $p$-th powers. Choose $x_1,\ldots,x_r\in R$ such that
  the matrix of derivatives of the $x_j$ along a frame is invertible, and
  normalize the frame to $\partial_1,\ldots,\partial_r$ with
  $\partial_ix_j=\delta_{ij}$. Then $[\partial_i,\partial_j]$ and
  $\partial_i^p$ lie in the span and kill every $x_j$, so they vanish.
  The commuting Taylor projections
  $\Pi_i=\sum_{a=0}^{p-1}(-x_i)^a\partial_i^a/a!$ give
  \begin{equation}\label{eq:quotient-slices}
    R=\bigoplus_{0\le a_i<p}x_1^{a_1}\cdots x_r^{a_r}R_0,\qquad
    R_0=\bigcap_i\ker\partial_i .
  \end{equation}
  Uniqueness of the decomposition follows by successive differentiation.
  The invariant coefficients of finitely many generators, together with
  the $x_i^p$, show that $R_0$ is finitely presented, and the projections
  show that its formation commutes with base change. Invariance under the
  derivations is the same as invariance under $\mathcal J$, since they
  generate its distribution algebra. The action relation and the fibre
  relation of $R_0\subset R$ are finite locally free of the same rank and
  coincide, so these affine invariant quotients glue to the fppf
  quotient $G_X/\mathcal J$.

  The quotient is flat. On geometric fibres its coordinate ring embeds in
  the reduced source ring by~\eqref{eq:quotient-slices}, so its fibres
  are reduced group schemes of finite type over perfect fields, hence
  smooth. The action relation is closed because $\mathcal J\subset G_X$
  is closed, and descent of the diagonal along the finite faithfully flat
  quotient map proves separatedness. Dividing the torus and abelian parts
  by the corresponding finite subgroups shows that the connected fibres
  are semiabelian. By the canonical comparison of identity components
  \citep[\S7.4, Proposition~3, pp.~182--183]{BLR90}, $G_X/\mathcal J=G_B$,
  where $\phi:X\to B=X/J$ is the quotient by the generic fibre $J$ of
  $\mathcal J$; here $\phi$ is defined over $K$ because the generic fibre
  of $\mathcal K$ is.

  \emph{Step 3: the cotangent sequence.} The height-one cotangent
  calculation gives an exact sequence of canonical lattices
  \begin{equation}\label{eq:quotient-cotangent}
    0\longrightarrow F^*\mathcal D^\vee\longrightarrow E_B
    \xrightarrow{\ \phi^*\ }E_X\longrightarrow\mathcal D^\vee
    \longrightarrow0 .
  \end{equation}
  Indeed, locally the coordinate algebra of $\mathcal J$ is generated by
  $r$ coordinates subject to $p$-th power relations. Its cotangent module
  is $\mathcal D^\vee$, and its relation module transforms by the
  Frobenius of the linear coordinate-change matrix, hence is
  $F^*\mathcal D^\vee$. The image of $\phi^*$ is the annihilator of
  $\mathcal D$, namely $\mathcal K$, so
  $\deg\mathcal D^\vee=h_L(X)-\deg\mathcal K$ and
  \begin{equation}\label{eq:quotient-height}
    h_L(B)=h_L(X)+(p-1)\deg\mathcal D^\vee=p\,h_L(X)-(p-1)\deg\mathcal K.
  \end{equation}

  \emph{Step 4: $B$ has zero Kodaira--Spencer map.} We show that the full
  de~Rham kernel of $\phi^*$ lies in the Hodge subspace. Pass to a
  perfect algebraic closure $k$ of the generic field and evaluate the
  crystals over $W=W(k)$, with Witt Frobenius $\sigma$. In the
  contravariant convention for an abelian variety $A'$ (which is the
  covariant convention for its dual) the free realization $M_{A'}$ has
  functorial maps
  \[
    F_{A'}:\sigma^*M_{A'}\to M_{A'},\qquad
    V_{A'}:M_{A'}\to\sigma^*M_{A'},\qquad F_{A'}V_{A'}=V_{A'}F_{A'}=p,
  \]
  its reduction modulo $p$ is the de~Rham realization, and
  $\im\overline V_{A'}=\sigma^*E_{A'}$. These are the integral identities
  and Hodge comparison of \citet[proof of Lemma~5.3 and Example~5.4(a),
  pp.~564--565]{KT03}, with the Hodge convention
  of~\eqref{eq:paired-integral}.

  Factor the relative Frobenius of $X$ as $X\xrightarrow{\phi}B
  \xrightarrow{j}X^{(p)}$, and put $u=\phi^*:M_B\to M_X$ and
  $t=j^*:\sigma^*M_X\to M_B$. Then $F_X=u\circ t$. Since $F_X$ is
  invertible after inverting $p$, both $u$ and $\sigma^*u$ are injective.
  Naturality of $V$ gives
  \[
    p\,\sigma^*M_X=V_XF_X(\sigma^*M_X)\subset V_Xu(M_B)
    =(\sigma^*u)V_B(M_B).
  \]
  If $(\sigma^*u)w\in p\,\sigma^*M_X$, this inclusion and injectivity of
  $\sigma^*u$ give $w\in V_B(M_B)$. Reducing modulo $p$,
  $\ker(\sigma^*\overline u)\subset\im\overline V_B=\sigma^*E_B$, and
  untwisting by the bijective $\sigma$ gives $\ker\overline u\subset E_B$.

  By~\eqref{eq:quotient-cotangent}, the kernel of $\overline u$ on $E_B$
  has dimension $r$, so the full kernel of $\overline u$ is this Hodge
  kernel. Moreover $\overline u(E_B)=\mathcal K$. Hence
  $\overline u^{-1}(\mathcal K)=E_B$: if $\overline u(w)\in\mathcal K$,
  choose $w'\in E_B$ with $\overline u(w')=\overline u(w)$; then
  $w-w'\in\ker\overline u\subset E_B$. This equality of subspaces descends
  from $k$ to the generic field by faithfulness of scalar extension.
  Since $\overline u$ and $\mathcal K$ are horizontal for the Gauss--Manin
  connections, so is $E_B=\overline u^{-1}(\mathcal K)$; that is, $B_L$
  has zero Kodaira--Spencer map. Since $L/K$ is separable, so does $B$.

  \emph{Step 5: the Frobenius root.} By
  Lemma~\ref{lem:actual-frobenius-root}, $B=U^{(p)}$ for an abelian
  variety $U/K$, and the homomorphism $j:U^{(p)}\to X^{(p)}$ is
  $f^{(p)}$ for a homomorphism $f:U\to X$. Naturality of relative
  Frobenius gives $j\circ F_U=f^{(p)}\circ F_U=F_X\circ f=j\circ\phi\circ f$.
  Thus $F_U-\phi\circ f$ maps the connected $U$ into the finite group
  $\ker j$, so $F_U=\phi\circ f$. Hence $\ker f\subset U[F_U]$ and
  $\deg f=p^g/p^r=p^k$.

  Since $F_U^*=f^*\circ\phi^*$ vanishes on invariant differentials, $f^*$
  kills $\im\phi^*=\mathcal K$. The generic kernel of $f^*$ has dimension
  $k=\log_p\deg f$ for a height-one isogeny, so it equals the generic
  fibre of $\mathcal K$. Both $\mathcal K$ and $\ker f^*$ are saturated,
  so they coincide. Finally, the canonical semistable model commutes with
  Frobenius base change, so $E_B=F^*E_U$ and $h_L(B)=p\,h_L(U)$
  \citep[\S7.4, Corollary~4, p.~183]{BLR90}. Together
  with~\eqref{eq:quotient-height} this proves~\eqref{eq:drop}.
\end{proof}

\subsection{The obstruction to lifting}\label{sec:lifting}

\begin{lemma}[Obstruction to lifting]\label{lem:lifting}
  Let $f:U\to X$ be a height-one isogeny over $K$, and put
  $\mathcal K_f=\ker(f^*:E_X\to E_U)$. Every
  $Q\in X(K)\setminus f(U(K))$ induces a nonzero $\OO$-linear map
  \[
    \theta_Q:\mathcal K_f\longrightarrow\Omega_S .
  \]
  Consequently, if $\mu_{\min}(\mathcal K_f)>m$, then $f$ induces a
  bijection $U(K)\to X(K)$.
\end{lemma}

The proof has four steps: a differential test for being a Frobenius
image, its logarithmic extension over $C_L$, an integral description of
$\ker f$, and the passage from $F_U$ to $f$.

\begin{proof}
  \emph{Step 1: the Frobenius differential.} Let $U_0/K^p$ be the
  transport of $U$ along the isomorphism $K\to K^p$, $a\mapsto a^p$, so
  that $U^{(p)}=U_0\otimes_{K^p}K$ (the \emph{coefficient-$p$-power
  model}). Let $P\in U^{(p)}(K)$. On an affine chart $\Spec R_0\subset U_0$
  the point $P$ gives a $K^p$-algebra map $P^\#:R_0\to K$, and
  $d\circ P^\#:R_0\to\Omega^1_{K/\F_p}$ is a $K^p$-derivation. It induces
  $\Omega^1_{R_0/K^p}\otimes_{P^\#}K\to\Omega^1_{K/\F_p}$,
  $db\otimes1\mapsto d(P^\#b)$. These maps glue. Translating to the origin
  by invariant differentials identifies the source with
  $e^*\Omega^1_{U^{(p)}/K}=F_K^*\omega_U$, where $\omega_U$ is the space of
  invariant differentials. We obtain
  \[
    \eta_P:F_K^*\omega_U\longrightarrow\Omega^1_{K/\F_p}.
  \]
  Since $\ker(d:K\to\Omega^1_{K/\F_p})=K^p$, $\eta_P=0$ exactly when all
  coordinates of $P$ lie in $K^p$, i.e.\ when $P$ comes from a
  $K^p$-point of $U_0$, i.e.\ when $P\in F_U(U(K))$; the preimage is
  unique because $F_U$ is radicial. After base change to $L$ this is a
  map $(F^*E_U)_L\to\Omega^1_{L/k_L}$, and separability of $L/K$ gives
  $\Omega^1_{K/\F_p}\otimes_KL=\Omega^1_{L/k_L}$, so nonvanishing is
  unchanged.

  \emph{Step 2: logarithmic extension.} We show that $\eta_P$ extends to
  a map of sheaves
  \begin{equation}\label{eq:eta-integral}
    \eta_P:F^*E_U\longrightarrow\Omega_S=\Omega^1_{C_L/k_L}(S_L).
  \end{equation}
  At a good place $w$, $P$ extends to a section of the abelian scheme
  over $\OO_w$ by properness. The construction of Step~1 over the
  coefficient-$p$-power model over $\OO_w^p$ is then integral, so
  $\eta_P$ is regular at $w$.

  At a bad place $w$, complete and pass to a finite unramified extension
  splitting both Raynaud lattices. The rational points have the
  uniformization $\widetilde G(L_w)/\mathcal Y$, with a constant
  torsion-free period lattice $\mathcal Y$
  \citep[III.8.1, pp.~77--78]{FC90}. Building the degeneration data over
  $L_w^p$ and base changing to $L_w$ shows that the periods have
  coordinates in $L_w^p$, i.e.\ they are horizontal; this uses
  functoriality and uniqueness of the Raynaud construction
  \citep[II.1, III.7.1--7.2]{FC90}. In more detail, Frobenius base change
  of the formal Raynaud construction uses the cofinal ideals
  $(\pi^{pn})$, and uniqueness identifies its invariant lattice and
  periods with the given ones. Now choose a lift $\widetilde P$ of $P$. Its
  projection to the abelian part is integral by properness, and the
  split torus torsor is trivial over the discrete valuation ring, so
  $\widetilde P=t+x_0$ with $x_0$ integral and $t$ a torus point. The
  derivative of $x_0$ is regular. That of $t$ has coordinates
  $d\log t_i$, with at most simple poles. Changing the lift by a period
  changes no differential, since periods are horizontal. Differentiation
  by $d/d\pi$ has bounded valuation loss, so it commutes with the
  convergent uniformization charts; the calculation pairs $d/d\pi$ with
  $d\pi$. The pole bound descends along the unramified extension, and the
  invariant lattice is canonical \citep[\S7.4, Proposition~3 and
  Corollary~4]{BLR90}. This proves~\eqref{eq:eta-integral}.

  \emph{Step 3: the integral kernel of $f$.} Let $\mathcal D\subset
  \Lie(G_U)$ be the saturation of the generic Lie algebra of $\ker f$. It
  is closed under the restricted $p$-power map, because this holds
  generically and the quotient $\Lie(G_U)/\mathcal D$ is torsion-free.
  Steps~1--2 of the proof of Lemma~\ref{lem:height-arrow}, applied to $U$
  and $\mathcal D$, give an integral finite locally free height-one
  subgroup and a smooth semiabelian quotient. Its generic subgroup is
  $\ker f$, since height-one subgroups are determined by their restricted
  Lie algebras. So the quotient is the canonical identity model $G_X$,
  and~\eqref{eq:quotient-cotangent} for $f$ reads
  \[
    0\to F^*\mathcal D^\vee\to E_X\xrightarrow{f^*}E_U\to\mathcal D^\vee\to0;
    \qquad\text{in particular}\quad \mathcal K_f\simeq F^*\mathcal D^\vee.
  \]

  \emph{Step 4: from $F_U$ to $f$.} Since $\ker f\subset\ker F_U$, we can
  write $F_U=v\circ f$ with $v:X\to U^{(p)}$. Its kernel $f(\ker F_U)$ is
  infinitesimal, so $v$ is injective on $K$-points. Hence $Q\in X(K)$ lies
  in $f(U(K))$ if and only if $v(Q)\in F_U(U(K))$: if $v(Q)=F_U(P')$, then
  $v(Q-f(P'))=0$ and so $Q=f(P')$. By Step~1, $Q$ fails to lift exactly
  when $\eta_{v(Q)}\ne0$.

  We claim that $\eta_{v(Q)}$ kills $F^*\ann\mathcal D$, where
  $\ann\mathcal D\subset E_U$ is the annihilator of $\mathcal D$. Write a
  local section of $F^*\ann\mathcal D$ as $\omega=\omega_0\otimes1$ with
  $\omega_0$ an invariant form on the coefficient-$p$-power model, and
  let $\widetilde\omega$ be the absolute $1$-form on $U^{(p)}$ defined by
  $\omega_0$ (normalized at the origin, which is a $K^p$-point). Then
  $\eta_P(\omega)=P^*\widetilde\omega$. The relative pullback
  $v^*\omega$ vanishes: in local quotient slices adapted to $\mathcal D$,
  with coordinates $(x_i,z_j)$ on $U$ such that $\mathcal D$ is spanned by
  the $\partial/\partial x_i$, the map $v$ sends the coordinates
  $(x_i^{(p)},z_j^{(p)})$ of $U^{(p)}$ to $(x_i^p,z_j^p)$, where the
  $x_i^p$ and $z_j$ are coordinates on $X$; and $\ann\mathcal D$ is
  spanned by the $dz_j$. Therefore the absolute form $v^*\widetilde\omega$
  lies in $\Gamma(X,\OO_X)\,dT=K\,dT$ by properness, and it vanishes at
  the origin, so it is zero. Thus $\eta_{v(Q)}(\omega)=Q^*v^*
  \widetilde\omega=0$ generically, and since $\ann\mathcal D$ is saturated
  and $\Omega_S$ is torsion-free, the annihilation holds over $C_L$.

  Consequently $\eta_{v(Q)}$ factors through
  $F^*E_U/F^*\ann\mathcal D=F^*\mathcal D^\vee\simeq\mathcal K_f$, and
  for a nonlifting $Q$ this gives the nonzero map $\theta_Q$. If
  $\mu_{\min}(\mathcal K_f)>m=\deg\Omega_S$, there is no nonzero map from
  $\mathcal K_f$ to the line bundle $\Omega_S$, so every $Q\in X(K)$ lifts;
  injectivity holds because $f$ is radicial.
\end{proof}

\subsection{Height decrease and the proof of
Proposition~\ref{prop:height}}\label{sec:height-step}

\begin{lemma}[Height decrease]\label{lem:height-step}
  If $h_L(X)>C_{g,p}m_+$, there is a nonzero saturated subbundle
  $\mathcal K\subset E_X$, horizontal in $H_X$, whose generic fibre is
  defined over $K$, such that
  \[
    \nu_X(\mathcal K)\subset F^*\mathcal K,\qquad
    \mu_{\min}(\mathcal K)>m_+ .
  \]
  The isogeny $f:U\to X$ of Lemma~\ref{lem:height-arrow} for this
  $\mathcal K$ is bijective on $K$-points and satisfies $h_L(U)<h_L(X)$.
\end{lemma}

\begin{proof}
  The last sentence follows from the rest: Lemma~\ref{lem:lifting}
  applies because $\mathcal K_f=\mathcal K$ and $\mu_{\min}(\mathcal K)>
  m_+\ge m$, and $\deg\mathcal K>0$ in~\eqref{eq:drop} because all slopes
  of $\mathcal K$ are positive. Galois descent of the generic fibre is
  automatic in both cases below: $\Gal(L/K)$ acts semilinearly on $C_L$
  and on all the canonical objects $G_X$, $E_X$, $H_X$, $\nabla$, $c$,
  $\nu_X$, and Harder--Narasimhan filtrations are unique, hence stable.
  We distinguish two cases according to the slopes of
  $\mathcal V=\Lie(G_{X^\vee})$.

  \emph{Case 1: $a:=\mu_{\max}(\mathcal V)>g\,m_+$.} Let $\mathcal D$ be the
  first block of the Harder--Narasimhan filtration of $\mathcal V$; it is
  semistable of slope $a$ and rank at most $g$. By
  Lemma~\ref{lem:frob-slopes} and $\delta\le m_+<a/g$,
  \[
    \mu_{\min}(F^*\mathcal D)\ge pa-(g-1)\delta\ge
    a+\bigl(a-(g-1)\delta\bigr)>a>m_+ .
  \]
  The $\OO$-linear map $P_{X^\vee}:F^*\mathcal D\to\mathcal V$ vanishes
  because $\mu_{\min}(F^*\mathcal D)>a=\mu_{\max}(\mathcal V)$. By
  Lemma~\ref{lem:conjugate}(iii), $\mathcal K=c(F^*\mathcal D)$ is a
  saturated horizontal subbundle of $E_X$ killed by $\nu_X$, so certainly
  $\nu_X(\mathcal K)\subset F^*\mathcal K$, and
  $\mu_{\min}(\mathcal K)=\mu_{\min}(F^*\mathcal D)>m_+$.

  \emph{Case 2: $\mu_{\max}(\mathcal V)\le g\,m_+$.} Put $a_0=(g+1)m_+$
  and
  \[
    R=p^{g-1}a_0+(g-1)\delta\,\frac{p^{g-1}-1}{p-1}.
  \]
  Using $\delta\le m_+$ and $(p^{g-1}-1)/(p-1)\le p^{g-1}$ one checks
  $R\le2gp^{g-1}m_+$. Let $\lambda_1>\cdots>\lambda_s$ be the
  Harder--Narasimhan slopes of $E_X$, with $s\le g$. If
  $h_L(X)>C_{g,p}m_+=2g^2p^{g-1}m_+$, then
  $\lambda_1\ge\mu(E_X)=h_L(X)/g>2gp^{g-1}m_+\ge R$.

  We claim that either $\lambda_s>a_0$, or some $1\le i<s$ satisfies
  \begin{equation}\label{eq:slope-gap}
    \lambda_i>p\max\{\lambda_{i+1},a_0\}+(g-1)\delta .
  \end{equation}
  Otherwise $\lambda_s\le a_0$ and
  $\max\{\lambda_i,a_0\}\le p\max\{\lambda_{i+1},a_0\}+(g-1)\delta$ for all
  $i<s$; iterating from $i=s-1$ down to $i=1$ gives
  $\lambda_1\le p^{s-1}a_0+(g-1)\delta(1+p+\cdots+p^{s-2})\le R$, a
  contradiction.

  If $\lambda_s>a_0$, take $\mathcal K=E_X$. Otherwise take the
  Harder--Narasimhan prefix $\mathcal K$ with slopes
  $\lambda_1,\ldots,\lambda_i$, for $i$ as in~\eqref{eq:slope-gap}, and put
  $Q=E_X/\mathcal K$, so $\mu_{\min}(\mathcal K)=\lambda_i$ and
  $\mu_{\max}(Q)=\lambda_{i+1}$. Since $\max\{\lambda_{i+1},a_0\}\ge a_0\ge0$,
  \eqref{eq:slope-gap} implies the four inequalities
  \begin{align*}
    \mu_{\min}(\mathcal K)&>pa_0\ge(g+1)m_+\ge\mu_{\max}(\mathcal V)+m,\\
    \mu_{\min}(\mathcal K)&>\max\{\lambda_{i+1},a_0\}+(p-1)a_0
       \ge\mu_{\max}(Q)+m,\\
    \mu_{\min}(\mathcal K)&>p\mu_{\max}(Q)+(\rk Q-1)\delta
       \ge\mu_{\max}(F^*Q),\\
    \mu_{\min}(\mathcal K)&>m_+ ,
  \end{align*}
  the third by Lemma~\ref{lem:frob-slopes}. (If $m_+=0$ the first reads
  $\mu_{\min}(\mathcal K)>0\ge\mu_{\max}(\mathcal V)+m$.) They are used as
  follows. The first kills the Higgs map
  $\mathcal K\to\mathcal V\otimes\Omega_S$, so $\nabla(\mathcal K)\subset
  E_X\otimes\Omega_S$. Only then is the second fundamental form an
  $\OO$-linear map $\mathcal K\to Q\otimes\Omega_S$, and the second
  inequality kills it; so $\mathcal K$ is horizontal. The third kills the
  component $\mathcal K\to F^*E_X\to F^*Q$ of $\nu_X$, which is restricted
  stability. The fourth is the slope bound required.

  If $\mathcal K=E_X$, then $\lambda_s>a_0=(g+1)m_+\ge\mu_{\max}(\mathcal V)
  +m$ kills the Higgs map, which is all that horizontality requires;
  restricted stability is automatic, and $\mu_{\min}(\mathcal K)=\lambda_s>
  m_+$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:height}]
  Put $X_0=X$. If $h_L(X_i)\le C_{g,p}m_+$, stop. Otherwise
  Lemma~\ref{lem:height-step} gives a height-one isogeny
  $X_{i+1}\to X_i$ over $K$, bijective on $K$-points, with
  $h_L(X_{i+1})<h_L(X_i)$. By isogeny invariance of semistable and good
  reduction, $X_{i+1}$ is everywhere semistable over the same $L$ with
  the same divisor $S_L$, so $m$ does not change. The heights are
  nonnegative integers, so the process stops, at some $X_*=X_j$
  satisfying~\eqref{eq:height-normalization}. The composite
  $X_*\to X$ is radicial of $p$-power degree and bijective on
  $K$-points.
\end{proof}

%% file: abelian-ubc/ambient.tex
\section{A fixed ambient variety}\label{sec:ambient}

We now fix the objects that stay unchanged for the rest of the proof.
Throughout this section and the following ones, $A/K$ is a $K$-simple
abelian variety of dimension $g\ge1$ over $K=\F_p(T)$, and $Q\in A(K)$
is a torsion point whose order we want to bound.

\subsection{A uniform semistabilizing field}\label{sec:level-cover}
Put $\ell=3$ if $p\ne3$ and $\ell=5$ if $p=3$, and
\begin{equation}\label{eq:cover}
  L=K(A[\ell],\mu_\ell),\qquad
  d_g=(\ell-1)\,\#\GL_{2g}(\F_\ell).
\end{equation}

\begin{lemma}[The level cover]\label{lem:level-cover}
  \begin{enumerate}[label=(\roman*)]
  \item $L/K$ is a finite separable Galois extension and
    $[L:K]\le d_g$; in particular every ramification index $e_v$ of
    $L/K$ is at most $d_g$.
  \item $A_L$ has everywhere semistable reduction.
  \item $L/K$ is unramified at every place where $A$ has good reduction.
  \item If $A'\to A$ is a radicial isogeny of $p$-power degree, then
    $K(A'[\ell],\mu_\ell)=L$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (i) Since $\ell\ne p$, $A[\ell]$ is étale, and $\Gal(L/K)$ embeds in
  $\GL_{2g}(\F_\ell)\times(\Z/\ell\Z)^\times$.

  (ii) We do not assume that $A$ is principally polarized. Over $L$ form
  $W=(A\times A^\vee)^4$, which carries Zarhin's principal polarization.
  The Weil pairing identifies $A^\vee[\ell]$ with the Cartier dual of
  $A[\ell]$, which is constant over $L$ because $\mu_\ell\subset L$. So
  $W$ has a full symplectic level-$\ell$ structure over $L$. Properness of
  the toroidal compactification, with its universal semiabelian scheme,
  gives a semiabelian model of $W$ at every place
  \citep[IV.6.7 and Corollary~6.9]{FC90}. The Néron model of a product is
  the product of the Néron models, so its factor $A$ also has
  semiabelian identity fibres.

  (iii) At a good place, the prime-to-$p$ torsion extends to a finite
  étale group scheme, and $\mu_\ell$ is unramified.

  (iv) Such an isogeny induces an isomorphism of $\ell$-torsion Galois
  modules.
\end{proof}

\subsection{The constant case}\label{sec:constant}

\begin{lemma}[The constant case]\label{lem:constant}
  Fix an algebraic closure $\overline K$ of $K$ and let
  $k=\overline\F_p\subset\overline K$. Let $A/K$ be an abelian variety of
  dimension $g$ such that $A_{\overline K}$ is isogenous to
  $B_{\overline K}$ for some abelian variety $B$ over $k$. Then every
  point of $A(K)_\tor$ has order at most
  $C_g(p)=\lceil(1+\sqrt p)^{2g}\rceil$.
\end{lemma}

Here ``constant'' refers to a base change of an abelian variety over
$k$; no model of $B$ over $\F_p$ is assumed. The idea is that an
arithmetic Frobenius $\sigma$ acts on the torsion of $A$ through a
quasi-endomorphism $\pi$ of $B$ some power of which is a finite-field
Frobenius; a rational torsion point is fixed by $\sigma$, hence killed by
the value at $1$ of the characteristic polynomial of $\pi$.

\begin{proof}
  \emph{Step 1: Frobenius as a quasi-endomorphism.} Fix an isogeny
  $a:A_{\overline K}\to B_{\overline K}$. Its equations involve finitely
  many elements of $\overline K$, possibly inseparable over $K$. Hence
  there are $m\ge1$ and a finite normal extension $K''/K$ inside
  $\overline K$ such that $\F_{p^m}\subset K''$, $B=B_1\otimes_{\F_{p^m}}k$
  for an abelian variety $B_1/\F_{p^m}$, and $a$ is defined over $K''$.
  Choose $\sigma\in\Aut(\overline K/K)$ whose restriction to $k$ is
  $x\mapsto x^p$ (lift an arithmetic Frobenius from $\Gal(K^{\rm sep}/K)$
  and extend it uniquely to $\overline K$). Since $K''/K$ is finite and
  normal, $\sigma$ restricts to an element of the finite group
  $\Aut(K''/K)$; choose $r\ge1$ with $\sigma^r|_{K''}=1$. Then $m\mid r$,
  because $\sigma^r$ fixes $\F_{p^m}$.

  For a $\overline K$-scheme $X'$ write
  $X'^\sigma=X'\times_{\overline K,\sigma}\overline K$, and similarly for
  morphisms. Since $A$ is defined over $K$, we identify
  $(A_{\overline K})^\sigma=A_{\overline K}$. For a $k$-scheme $Y'$ put
  $Y'^{(p)}=Y'\otimes_{k,\sigma|_k}k$; then
  $(Y'_{\overline K})^\sigma=(Y'^{(p)})_{\overline K}$. Let
  $F_B:B\to B^{(p)}$ be the relative Frobenius over $k$.

  The composite quasi-isogeny $a\circ(a^\sigma)^{-1}:B^{(p)}_{\overline K}
  \to B_{\overline K}$ is defined over $\overline K$. Since $k$ is
  algebraically closed, base change induces a bijection
  $\Hom_k(B^{(p)},B)\to\Hom(B^{(p)}_{\overline K},B_{\overline K})$
  \citep[Chapter~XII, Remark~(12.1)]{EGM}, and the same holds after
  tensoring with $\Q$. So $a\circ(a^\sigma)^{-1}=u_{\overline K}$ for a
  quasi-isogeny $u:B^{(p)}\to B$ over $k$. Put
  \[
    \pi=u\circ F_B\in\End^0(B)=\End_k(B)\otimes\Q .
  \]

  \emph{Step 2: a power of $\pi$ is a finite-field Frobenius.} Put
  $B_r=B_1\otimes_{\F_{p^m}}\F_{p^r}$. The model $B_r$ gives a canonical
  isomorphism $\iota:B^{(p^r)}\xrightarrow{\sim}B$, and
  \[
    \pi^r=u\,u^{(p)}\cdots u^{(p^{r-1})}\circ F^{(r)},\qquad
    F^{(r)}=F_{B^{(p^{r-1})}}\circ\cdots\circ F_B .
  \]
  After base change to $\overline K$ the product of the $u^{(p^i)}$
  telescopes to $a\circ(a^{\sigma^r})^{-1}$, which is $\iota_{\overline K}$
  because $\sigma^r$ fixes $K''$. By injectivity of base change, the
  product is $\iota$ over $k$, so $\pi^r=\iota\circ F^{(r)}$, which is the
  base change of the $p^r$-Frobenius endomorphism of $B_r$.

  \emph{Step 3: $\sigma$ acts as $\pi$ on Tate modules.} For every prime
  $\ell'$, including $\ell'=p$, let $T_{\ell'}$ be the geometric Tate module
  and $V_{\ell'}=T_{\ell'}\otimes\Q$; for $\ell'=p$ these have dimension the
  $p$-rank, possibly zero, and $a$ induces isomorphisms
  $V_{\ell'}(A)\to V_{\ell'}(B)$. Let $x$ be a torsion point of
  $A(\overline K)$. Then $a(x)$ is a geometric point of the finite
  $k$-scheme $B[n]$, hence lies in $B(k)$, and conjugation by $\sigma$
  acts on $B(k)$ as $F_B$. So $a^\sigma(\sigma x)=\sigma(a(x))=F_B(a(x))$,
  and composing with $u$ gives
  \begin{equation}\label{eq:constant-frobenius}
    a\circ\sigma=\pi\circ a\qquad\text{on }V_{\ell'}(A)
    \text{ for every prime }\ell'.
  \end{equation}

  \emph{Step 4: the characteristic polynomial.} Fix $\ell'\ne p$ and let
  $P\in\Q[X]$ be the characteristic polynomial of $\pi$ on $V_{\ell'}(B)$;
  it has degree $2g$, and $\End^0(B)$ acts faithfully on $V_{\ell'}(B)$
  \citep[I, Theorem~10.9 and Proposition~10.20]{Mil08}. The $r$th powers
  of the roots of $P$ are roots of the characteristic polynomial of the
  $p^r$-Frobenius of $B_r$, which are Weil $p^r$-numbers
  \citep[II, Theorem~1.1]{Mil08}. So the roots of $P$ are algebraic
  integers all of whose conjugates have absolute value $\sqrt p$. Hence
  $P\in\Z[X]$ and
  \[
    0<|P(1)|=\prod_{i=1}^{2g}|1-\alpha_i|\le(1+\sqrt p)^{2g}.
  \]

  \emph{Step 5: conclusion.} By Cayley--Hamilton and faithfulness,
  $P(\pi)=0$ in $\End^0(B)$, so $P(\pi)$ also vanishes on $V_p(B)$. By
  \eqref{eq:constant-frobenius}, $a\circ P(\sigma)=P(\pi)\circ a=0$, so
  $P(\sigma)=0$ on $V_{\ell'}(A)$ for every prime $\ell'$. As $P\in\Z[X]$,
  $P(\sigma)$ preserves the lattice $T_{\ell'}(A)$ and is zero on it. The
  groups $A[\ell'^n](\overline K)$ are $\sigma$-equivariant quotients of
  $T_{\ell'}(A)$, also for $\ell'=p$, since $A(\overline K)[p^\infty]$ is
  divisible of corank the $p$-rank. Hence $P(\sigma)$ kills
  $A(\overline K)_\tor$. This uses only
  the Tate modules of $A$ itself; no comparison of point orders through
  $a$ is made. Finally, if $x\in A(K)_\tor$ then $\sigma x=x$, so
  $0=P(\sigma)x=P(1)x$, and the order of $x$ divides the nonzero integer
  $P(1)$.
\end{proof}

\subsection{The normalized ambient}\label{sec:normalized-ambient}
Suppose from now on that $A_{\overline K}$ is \emph{not} isogenous to a
constant abelian variety. Apply Proposition~\ref{prop:height} to $A$
with the field $L$ of~\eqref{eq:cover}; this is legitimate by
Lemma~\ref{lem:level-cover}(ii). We obtain a radicial isogeny
$A_*\to A$ over $K$, bijective on $K$-points, with
$h_L(A_*)\le C_{g,p}\max(0,m)$. By Lemma~\ref{lem:level-cover}(iv) the
field $L$ is also the level field of $A_*$. Let $Q_*\in A_*(K)$ be the
unique preimage of $Q$; it has the same order.

Zarhin's construction gives a principal polarization $\lambda_Z$ over
$K$ on
\[
  Z=(A_*\times A_*^\vee)^4,\qquad G=\dim Z=8g .
\]
Let $\mathcal P$ be the normalized Poincaré bundle on $Z\times Z^\vee$
and put
\[
  \mathcal L_Z=\bigl((1,\lambda_Z)^*\mathcal P\bigr)^{\otimes3}.
\]
This is a rigidified symmetric line bundle with $\phi_{\mathcal L_Z}=
6\lambda_Z$; it is very ample, being the cube of an ample line bundle.
For an abelian subvariety $i:H\hookrightarrow Z$ of dimension $n$, defined
over $K$ or geometrically, put
\[
  b_Z(H)=\sqrt{\deg(i^\vee\lambda_Zi)},\qquad
  \mathcal L_H=\mathcal L_Z|_H .
\]
Since $\phi_{\mathcal L_H}=6\,i^\vee\lambda_Zi$, the Riemann--Roch theorem
for abelian varieties gives $\chi(\mathcal L_H)^2=6^{2n}b_Z(H)^2$, hence
\begin{equation}\label{eq:volume}
  \chi(\mathcal L_H)=6^nb_Z(H),\qquad
  \deg_{\mathcal L_Z}H=(\mathcal L_H^n)=n!\,6^n\,b_Z(H).
\end{equation}
In particular $b_Z(H)\le\deg_{\mathcal L_Z}H$, and $b_Z(Z)=1$ because
$\lambda_Z$ is principal. We embed $Q_*$ in $Z$ through the first factor
$A_*$ and call the resulting point $Q_0\in Z(K)_\tor$.

\begin{lemma}[Dimensions in the fixed ambient]\label{lem:ambient}
  Every nonzero abelian $K$-subvariety $H\subset Z$ is isogenous over $K$
  to $A_*^r$ for some $1\le r\le8$. In particular $\dim H=rg$, and a
  strictly decreasing chain $Z=H_0\supsetneq H_1\supsetneq\cdots
  \supsetneq H_j=0$ of abelian $K$-subvarieties has length $j\le8$.
\end{lemma}

\begin{proof}
  The isogeny $A_*\to A$ maps abelian $K$-subvarieties of $A_*$ onto
  abelian $K$-subvarieties of $A$ of the same dimension; as $A$ is
  $K$-simple, so is $A_*$. A $K$-polarization of $A_*$ is a $K$-isogeny
  $A_*\to A_*^\vee$, so $Z$ is $K$-isogenous to $A_*^8$. By Poincaré's
  complete reducibility over $K$, $H$ is $K$-isogenous to a product of
  $K$-simple abelian varieties. Each factor admits a nonzero
  $K$-homomorphism to $Z$, hence to $A_*^8$ and to some factor $A_*$;
  this is an isogeny because both are $K$-simple. Thus $H\sim A_*^r$ with
  $r\ge1$ and $rg=\dim H\le8g$. In a strictly decreasing chain the
  dimensions $8g=r_0g>r_1g>\cdots$ strictly decrease until $0$.
\end{proof}

\begin{remark}[Why the ambient is never changed]\label{rem:fixed-ambient}
  Every later step works with an abelian $K$-subvariety $H\subset Z$ (a
  \emph{current} subvariety), measured by the restricted line
  $\mathcal L_H$ and by $b_Z(H)$. After a descent step we pass to a
  smaller $H'\subset H$ inside the same $Z$; we never form a new Zarhin
  ambient. This is what makes Lemma~\ref{lem:ambient} bound the number of
  steps. On the other hand the local data at each step belong to $H$
  itself: its Néron model, its component groups and its canonical metrics.
  The height of $Z$ bounds the height of $H$
  (Proposition~\ref{prop:height-comparisons}(a)) but does not replace it.

  Every nonzero current $H$ is semistable over $L$, and its rational
  Tate module is a positive power of that of $A_*$. Hence the places of
  good reduction, the places of positive toric rank and the inertia
  action are the same for all of them; only component groups and
  period lattices change.
\end{remark}

%% file: abelian-ubc/heights.tex
\section{Heights on the ambient and one positive weight}
\label{sec:heights}

The normalization of Section~\ref{sec:normalization} bounds the height of
$A_*$ by $C_{g,p}\max(0,m)$, but $m$ is unbounded. This section turns that
bound into the one inequality that the local constructions can use: for
every current $H\subset Z$, the Néron height of $H$ is at most a uniform
multiple of an inverse moment $I_H$ built from place weights and
component data of $H$; see~\eqref{eq:cancellation}. The proof compares
heights of $H$ and $Z$ (Proposition~\ref{prop:height-comparisons}),
keeps track of the different of $L/K$ through Riemann--Hurwitz, and uses
a Cauchy--Schwarz inequality.

\subsection{Heights and local invariants}\label{sec:height-notation}
Let $L$ be the field of~\eqref{eq:cover}, with exact constant field
$k_L$; put $c_L=[k_L:\F_p]$ and $t=[L:K]/c_L$, the degree of
$C_L\to\mathbb P^1_{k_L}$. For an abelian variety $H/K$ write
$E_\HN(H)$ for the invariant cotangent bundle of the Néron model of $H$
over $\mathbb P^1_{\F_p}$ (the \emph{original} model, before any base
change), and $h_\HN(H)=\deg E_\HN(H)$. If $H_L$ is semistable, put
\[
  h_\st(H)=h_L(H)/t ,
\]
with $h_L$ as in Section~\ref{sec:normalization-setting}. A finite
morphism of curves multiplies degrees of pulled-back bundles, and the
semistable height, by the same factor, so $h_\st$ does not depend on the
semistabilizing cover used to compute it. For the pullback
$\pi:C_L\to\mathbb P^1_{\F_p}$ one has
$\deg_{k_L}\pi^*\mathcal E=t\deg\mathcal E$.

For a place $v$ of $K$ and a place $w\mid v$ of $L$, let $e_v$ and
$\delta_v$ be the ramification index and the different exponent of
$L_w/K_v$; they do not depend on $w$ because $L/K$ is Galois. For
$w\mid v$ one has $\deg_{k_L}w=f_w\deg v/c_L$, hence
\begin{equation}\label{eq:place-sum}
  \sum_{w\mid v}\deg_{k_L}w=t\,\frac{\deg v}{e_v}.
\end{equation}

\begin{definition}[Toric rank and period index]\label{def:period-index}
  Let $H/K$ be an abelian variety with $H_L$ semistable, and let $v$ be a
  place of $K$. Choose $w\mid v$ and a finite unramified extension
  $L'_w/L_w$ over which the Raynaud extension
  $1\to T\to\widetilde H\to\mathcal B\to0$ of $H_{L'_w}$ has split torus
  and the period lattice $Y\subset\widetilde H(L'_w)$ is constant. Let
  $X=\Hom(T,\Gm)$ and $\Lambda=\Hom(X,\Z)$, and let $\iota:Y\to\Lambda$,
  $\iota(y)(\chi)=\ord_w\chi(y)$, with $\ord_w$ normalized by
  $\ord_w(\pi_w)=1$. The \emph{toric rank} is $r'_v(H)=\rk X$ and the
  \emph{period index} is
  \[
    \Delta'_{H,v}=[\Lambda:\iota(Y)]\qquad(\text{for }r'_v(H)>0).
  \]
\end{definition}

The map $\iota$ is injective with finite cokernel, because a polarization
makes the period pairing positive definite \citep[III.7.2, III.8.2]{FC90}.
The invariants do not depend on $w$ (they are Galois conjugate) or on the
unramified extension $L'_w$ (which does not change $\ord_w$). Under a
further extension of ramification index $e'$, $\iota$ is multiplied by
$e'$, so $(\Delta')^{1/r'}$ is multiplied by $e'$; this is the scaling
used when level structures are added or removed. If $H$ is principally
polarized, the polarization identifies $X$ with $Y$, and $\Delta'_{H,v}$
is the absolute value of the determinant of the integral monodromy matrix
$\mathbf M_v$ of the period pairing. The seed manuscript calls
$\Delta'_{H,v}$ the geometric component cardinality; that identification
(due to Grothendieck) is not used below, only
Definition~\ref{def:period-index}. Duality transposes the period pairing,
so $\Delta'_{H^\vee,v}=\Delta'_{H,v}$, and toric ranks and period indices
are additive and multiplicative, respectively, in products.

\begin{proposition}[Height comparisons]\label{prop:height-comparisons}
  \begin{enumerate}[label=(\alph*)]
  \item \emph{Inclusion.} Let $Z'$ be a principally polarized abelian
    variety of dimension $G'$ over $K$, semistable over $L$, and let
    $i:H\hookrightarrow Z'$ be an abelian subvariety of dimension $n$. Then
    \[
      h_\st(H)\le8n(4G'+1)h_\st(Z')\le C_{\rm inc}(G')h_\st(Z'),\qquad
      C_{\rm inc}(G')=8G'(4G'+1).
    \]
    The constant does not depend on $b_{Z'}(H)$, the characteristic, the
    constant field, the genus or the bad support.
  \item \emph{The original Néron lattice.} If $H_L$ is semistable and
    $n=\dim H$, then
    \[
      0\le h_\HN(H)-h_\st(H)\le n\mathcal D,\qquad
      \mathcal D=\sum_v\frac{\delta_v}{e_v}\deg v .
    \]
  \item \emph{Component energy.} There is $\kappa_{n,p}>0$ such that
    every $n$-dimensional $H/K$ with $H_L$ semistable satisfies
    \[
      \sum_{v:\,r'_v(H)>0}\frac{\deg v}{e_v}\,
      (\Delta'_{H,v})^{1/r'_v(H)}\le\kappa_{n,p}\,h_\st(H).
    \]
    The constant does not depend on any polarization of $H$.
  \item \emph{Nonnegativity and height zero.} $h_\st(H)\ge0$, and if
    $h_\st(H)=0$ then $H_{\overline K}$ is isogenous to a constant abelian
    variety.
  \end{enumerate}
\end{proposition}

The proofs occupy Sections~\ref{sec:cotangent-proof}--\ref{sec:energy-proof}.
The key input for (a) is a bound on the largest slope of the cotangent
bundle by the height (Lemma~\ref{lem:cotangent-slope}).

\subsection{Cotangent slopes and duality}\label{sec:cotangent-proof}
For a semistable abelian variety over the function field of a smooth
proper curve over a finite field, the Hodge height is invariant under
duality:
\begin{equation}\label{eq:height-duality}
  h(H^\vee)=h(H).
\end{equation}
Indeed the ratio of the two determinant Hodge lines has finite order
\citep[IX, Lemma~2.4, p.~208; VIII.1.0.4, p.~188]{MB85}. This concerns
the canonical identity models; it is not invariance under arbitrary
isogeny.

\begin{lemma}[Cotangent-slope bound]\label{lem:cotangent-slope}
  Let $H$ be an $n$-dimensional abelian variety over the function field
  of a smooth proper curve over a finite field, and let $E_\HN$ be the
  invariant cotangent bundle of its Néron model. Then
  \[
    \mu_{\max}(E_\HN)\le8(4n+1)\deg\det E_\HN .
  \]
  For semistable reduction the right side is $8(4n+1)$ times the Hodge
  height.
\end{lemma}

\begin{proof}
  \emph{Step 1: a principally polarized semistable $W$.} Let $W$ be
  principally polarized and semistable of dimension $s$, with Hodge
  bundle $E_W$ and height $H_W=\deg\det E_W$. After a finite extension,
  possibly inseparable, choose a symmetric rigidified line bundle $\Theta$
  representing the principal polarization, and put $L_\Theta=\Theta^a$
  with $a=3$ if $p\ne3$ and $a=4$ if $p=3$. Then $L_\Theta$ is very ample
  and its polarization kernel $W[a]$ has order prime to $p$. The
  extension is harmless because the inequality to be proved is
  homogeneous under finite covers (Step~4).

  By \citet[IV, Corollary~8.2, pp.~105--106]{MB85}, after finite base
  change and inflation there is a semistable group model on which the
  kernel of $[2a]$ is finite; inflation preserves the identity component
  and hence the cotangent bundle. Choose an integer $c$ killing the
  finitely many geometric component groups of this model, and enlarge the
  field so that all geometric points of $W[8c^4]$ are rational. Then
  \citet[II, Theorem~3.5, pp.~58--59]{MB85}, applied to this model (not to
  a possibly larger full Néron model), extends $L_\Theta$ cubically. The
  closure of $K(L_\Theta^2)$ is finite by the choice of $[2a]$, and that
  of $K(L_\Theta)$ is finite étale. The resulting line is relatively
  ample, its direct image $\mathcal F$ is locally free with the expected
  generic fibre, and its formation commutes with base change
  \citep[VI.3.1, Theorem~3.5 and Corollary~3.5.3, pp.~140--144]{MB85}.

  \emph{Step 2: $\mathcal F$ is semistable.} The integral theta group acts
  on $\mathcal F$ with central weight one, and its geometric generic
  representation is irreducible \citep[IV.2.4, V.2.4.2]{MB85}. After a
  finite étale cover, make the finite quotient of the theta group
  constant. The inverse image of an element $\tau$ of that quotient is a
  $\Gm$-torsor with associated line $T_\tau$, and the action gives
  $\mathcal F\otimes T_\tau\simeq\mathcal F$. If $\tau$ has order $d$,
  multiplication in the central extension gives $T_\tau^d\simeq\OO$, so
  $\deg T_\tau=0$. By uniqueness of the Harder--Narasimhan filtration, the
  maximal destabilizing subbundle of $\mathcal F$ is carried to itself by
  all these twisted isomorphisms; if it were proper, its geometric generic
  fibre would be a proper invariant subspace, contradicting irreducibility.
  So $\mathcal F$ is semistable on the cover, hence on the original curve.

  \emph{Step 3: the slope bound for $W$.} Put $R=\rk\mathcal F$. The key
  formula gives
  \[
    (\det\mathcal F)^2\otimes(\det E_W)^{R}\ \text{is torsion},\qquad
    \mu(\mathcal F)=-H_W/2
  \]
  \citep[VIII.1.0--1.3(ii), pp.~187--190]{MB85}; the base is normal and
  excellent and the kernel for the squared line is finite, as required
  there. Evaluation at the zero section and the first intrinsic jet at
  zero give integral, generically surjective maps $\mathcal F\to\OO$ and
  $K_0=\ker(\mathcal F\to\OO)\to E_W$. Write
  $\im(\mathcal F\to\OO)=\OO(-D_0)$ with $D_0$ effective. Dualizing
  $0\to K_0\to\mathcal F\to\OO(-D_0)\to0$ and taking preimages of
  Harder--Narasimhan subbundles in the rank-one extension gives
  \[
    P_{K_0^\vee}(y)\le P_{\mathcal F^\vee}(y+1)-\deg D_0
    =\tfrac12(y+1)H_W-\deg D_0,
  \]
  since $\mathcal F^\vee$ is semistable of slope $H_W/2$. The generically
  injective map $E_W^\vee\hookrightarrow K_0^\vee$ gives
  $P_{E_W^\vee}\le P_{K_0^\vee}$ on $[0,s]$ (take images of
  Harder--Narasimhan subbundles, saturate, and interpolate). At $y=s-1$,
  using $\mu_{\max}(E_W)=-\mu_{\min}(E_W^\vee)=P_{E_W^\vee}(s-1)+H_W$,
  \[
    \mu_{\max}(E_W)\le(s/2+1)H_W-\deg D_0\le(s/2+1)H_W .
  \]

  \emph{Step 4: covers and general semistable $H$.} Under a further finite
  cover of curves, the Hodge height and the degrees of pulled-back
  subbundles are multiplied by the same factor, so the bound of Step~3
  descends, also along inseparable covers. For a semistable $H$ of
  dimension $n$ take $W=(H\times H^\vee)^4$ with Zarhin's principal
  polarization: $s=8n$, $E_H$ is a direct summand of $E_W$, and
  $h(W)=8h(H)$ by~\eqref{eq:height-duality}. Hence
  $\mu_{\max}(E_H)\le\mu_{\max}(E_W)\le(4n+1)\cdot8h(H)$.

  \emph{Step 5: arbitrary reduction.} Take a semistabilizing cover of
  normalized degree $t'$, let $E_\st$ be its semistable cotangent bundle
  and $H_1=\deg\det E_\st$. The canonical lattices satisfy
  $E_\st\hookrightarrow\pi^*E_\HN$ with cokernel of length
  $\beta=t'h_\HN-H_1\ge0$. Let $\mathcal S\subset E_\HN$ be a subbundle of
  maximal slope and rank $\varrho$. Then $\pi^*\mathcal S\cap E_\st$ has
  degree at least $t'\deg\mathcal S-\beta$, so with $C_n=8(4n+1)$ and
  Step~4,
  \[
    t'\mu_{\max}(E_\HN)\le C_nH_1+\beta/\varrho\le C_nH_1+\beta
    =t'h_\HN+(C_n-1)H_1\le C_nt'h_\HN ,
  \]
  using $H_1\le t'h_\HN$.
\end{proof}

\subsection{Proof of the inclusion estimate (a)}\label{sec:inclusion-proof}
Work on $C_L$ and write $h$ for the unnormalized height $h_L$; the common
factor $t$ cancels at the end. For the inclusion $i:H\hookrightarrow Z'$
consider the dual map $f=i^\vee:Z'^\vee\to H^\vee$.

\emph{$f$ is smooth and surjective over $K$.} It is surjective because
$f\circ\lambda_{Z'}\circ i=i^\vee\lambda_{Z'}i$ is a polarization. For
smoothness, including the case of inseparable polarization degree, work
over an algebraic closure and put $J=(\ker f)^0_\red$. Factor $f$ as the
abelian quotient $q:Z'^\vee\to B=Z'^\vee/J$ followed by an isogeny
$\psi:B\to H^\vee$. Since $i=q^\vee\circ\psi^\vee$ is a closed immersion,
$\ker\psi^\vee=0$ as a group scheme, and Cartier duality for dual isogenies
\citep[I, Theorem~9.1, p.~41]{Mil08} makes $\psi$ an isomorphism.

\emph{The dual Hodge bundle injects.} Néron functoriality
\citep[I, Remark~17.2, p.~70]{Mil08} extends $f$ over $C_L$ and gives a
sheaf map $E_{H^\vee}\to E_{Z'^\vee}$, injective because $f$ is smooth on
the generic fibre; no exactness or smoothness on bad fibres is claimed.
Let $\mathcal S$ be the saturation of the image and $\mathcal T=\mathcal
S/E_{H^\vee}$, of finite length. Then
\[
  h(H^\vee)+\deg\mathcal T=\deg\mathcal S\le n\,\mu_{\max}(E_{Z'^\vee}),
  \qquad\deg\mathcal T\ge0 .
\]
The principal polarization identifies $E_{Z'^\vee}$ with $E_{Z'}$, and
\eqref{eq:height-duality} and Lemma~\ref{lem:cotangent-slope} give
$h(H)=h(H^\vee)\le8n(4G'+1)h(Z')$. Dividing by $t$ proves (a). The vertical
defect $\deg\mathcal T$ has the favourable sign, and no bound on the
induced polarization of $H$, including its $p$-part, is needed. A
quotient of $E_{Z'}$ would give the wrong direction of slopes; the
injection of the \emph{dual} Hodge bundle is what makes the argument work.

\subsection{Proof of the Néron-lattice comparison (b)}
\label{sec:neron-lattice-proof}
Fix $v$ and $w\mid v$, and let $R'/R$ be the extension of complete
discrete valuation rings for $L_w/K_v$, with ramification index $e=e_v$
and different exponent $\delta=\delta_v$. Let $U$ be the Lie lattice of
the original Néron model over $R$ and $U'$ that of the semistable
identity model over $R'$. The base-change map of Néron models gives an
injection $R'\otimes_RU\hookrightarrow U'$.

Choose an affine smooth open subscheme of the semistable identity model
containing the zero section. Its Weil restriction to $R$ is smooth, and
the generic trace morphism to $H$ extends over it by the Néron mapping
property; hence $\Tr_G(U')\subset U$. If $(a_i)$ is an $R$-basis of $R'$
and $(b_i)$ the trace-dual basis of the inverse different, then
\[
  x=\sum_ib_i\Tr_G(a_ix)\quad(x\in U'),\qquad\text{so}\qquad
  \mathfrak D_{R'/R}U'\subset R'\otimes_RU .
\]
Thus every elementary divisor of $R'\otimes U\subset U'$ lies between $0$
and $\delta$ in $\ord_w$-units. Dualizing, $E_{L}\subset\pi^*E_\HN$
locally at $w$ with colength between $0$ and $n\delta_v$. Summing over
$w$ with~\eqref{eq:place-sum},
\[
  0\le t\,h_\HN(H)-h_L(H)\le\sum_vn\delta_v\cdot t\frac{\deg v}{e_v},
\]
and dividing by $t$ gives (b).

\subsection{Proof of nonnegativity and the height-zero criterion (d)}
\label{sec:height-zero-proof}
Apply Zarhin's construction to $H$ and pass to a further cover giving a
prime-to-$p$ fine level structure. The principally polarized
$W=(H\times H^\vee)^4$ has height $8h(H)$ by~\eqref{eq:height-duality}.
Its generic moduli map extends to a proper toroidal compactification, on
which the determinant Hodge line is the pullback of the ample Hodge line
on the projective minimal compactification
\citep[IV.6.7--6.9, V.2.5, pp.~130--131, 152--153]{FC90}. The semiabelian
identity model is canonical \citep[\S7.4, Proposition~3]{BLR90}, so the
pulled-back degree is exactly $h(W)$, boundary included. It is therefore
nonnegative. If it is zero, the map to the minimal compactification is
constant, since a nonconstant map from a proper curve has positive degree
against an ample line. Then $W$ is constant over an algebraic closure,
and so are its abelian subvarieties, by rigidity of homomorphisms between
constant abelian varieties; in particular $H_{\overline K}$ is isogenous
to a constant abelian variety. The level-cover degree cancels from these
homogeneous statements.

\subsection{Proof of the component-energy bound (c)}\label{sec:energy-proof}
\emph{Boundary-vanishing forms.} For each $s\ge1$ let
$\mathcal A^*_{s,\ell}$ be the minimal compactification of the moduli
space of principally polarized $s$-dimensional abelian varieties with
level-$\ell$ structure over the finite field $\F_p(\zeta_\ell)$, with
Hodge line $\omega$ and reduced boundary ideal $\mathcal I_\partial$.
Choose $k_{s,p}>0$ such that $\mathcal I_\partial\otimes\omega^{k_{s,p}}$
is globally generated; this is possible by ampleness of $\omega$ and
Serre's theorem, and the choice is made once. For a given principally
polarized family, global generation provides a section $f$ that is
nonzero at the generic moduli point of the family; its pullback vanishes
on every reduced toroidal boundary divisor.

\emph{Only positive definite Fourier--Jacobi indices occur.} At a cusp of
rank $r$, the Fourier--Jacobi expansion of $f$ has indices $\mathsf Q$ in
the cone of rational positive semidefinite forms with $2\ell\mathsf Q$
integral \citep[V.1.9(i), pp.~146--147]{FC90}. Every index with nonzero
coefficient is positive definite. Indeed, if $\mathsf Q$ were singular,
choose a primitive integral vector in its kernel and a compatible fan
containing the rank-one ray generated by the square of that vector. The
character of $\mathsf Q$ has order zero along the boundary divisor of that
ray. Distinct characters of order zero remain distinct on the boundary
torus, so the grading by characters and the vanishing of $f$ on the
boundary force the coefficient of $\mathsf Q$ to vanish. This also
excludes $\mathsf Q=0$. The argument works with line-valued coefficients
after a local trivialization, in every characteristic, and independence
of the cone decomposition identifies the expansions after refinement.

\emph{Local vanishing order.} For a semistable principally polarized
family with toric rank $r>0$ at $v$, the monodromy matrix $\mathbf M_v$ is
positive definite and integral, with $\det\mathbf M_v=\Delta'_v$
\citep[III.7.2, III.8.2]{FC90}. For a positive definite index, by the
arithmetic--geometric mean inequality and $\det(2\ell\mathsf Q)\ge1$,
\[
  \Tr(\mathsf Q\mathbf M_v)\ge r(\det\mathsf Q\det\mathbf M_v)^{1/r}
  \ge\frac r{2\ell}(\Delta'_v)^{1/r}.
\]
All coefficient lines evaluate integrally: the extension parameter
extends over the discrete valuation ring and its split torus torsor is
trivial there. One integral trivialization fixes all character frames
simultaneously, and the period homomorphism has valuation $\mathbf M_v$;
so no separate rescaling of coefficients is allowed or needed.
Cancellation cannot lower the valuation, and formal convergence follows
from positive definiteness of $\mathbf M_v$. Hence
$\ord_vf\ge(\Delta'_v)^{1/r}/(2\ell)$. Summing over the zero divisor of
the pulled-back section of $\omega^{k_{s,p}}$ gives, for a principally
polarized $s$-dimensional $W$ on a curve with level structure,
\[
  \sum_{v:\,r_v>0}(\Delta'_v)^{1/r_v}\deg v\le2\ell k_{s,p}h(W).
\]
Removing the level structure multiplies both sides by the same factor:
under semistable base change $\mathbf M_w=e_w\mathbf M_v$, so
$(\Delta'_w)^{1/r_v}=e_w(\Delta'_v)^{1/r_v}$.

\emph{Arbitrary $H$.} For an $n$-dimensional $H$ apply this to
$W=(H\times H^\vee)^4$, of dimension $8n$. Then $r(W)=8r(H)$,
$\Delta'(W)=\Delta'(H)^8$ (since $\Delta'(H^\vee)=\Delta'(H)$) and
$h(W)=8h(H)$. So the energy terms are unchanged and the height is
multiplied by eight. Taking $\kappa_{n,p}=16\ell k_{8n,p}$ gives, on $C_L$,
$\sum_w(\Delta'_{H,w})^{1/r}\deg_{k_L}w\le\kappa_{n,p}h_L(H)$, with no
dependence on any polarization of $H$. Grouping the places $w\mid v$
by~\eqref{eq:place-sum} and dividing by $t$ gives (c). This completes the
proof of Proposition~\ref{prop:height-comparisons}.

\subsection{The different is retained}\label{sec:different}
Return to the normalized ambient of Section~\ref{sec:normalized-ambient}.
Let $r'_v$ be the toric rank of $A$ at $v$; it is positive exactly when
it is positive for $A_*$ or for any nonzero current $H\subset Z$. Put
\[
  \mathcal D=\sum_v\frac{\delta_v}{e_v}\deg v,\qquad
  \mathcal U=\sum_{v:\,r'_v>0}\frac{\deg v}{e_v}.
\]
The bad places of $C_L$ are those above places with $r'_v>0$, so
\eqref{eq:place-sum} gives $\deg_{k_L}S_L=t\,\mathcal U$. The
Riemann--Hurwitz formula for the separable cover $C_L\to\mathbb P^1_{k_L}$
of degree $t$ gives $2g(C_L)-2=-2t+t\mathcal D$. Hence
\begin{equation}\label{eq:RH}
  \frac mt=-2+\mathcal D+\mathcal U,\qquad
  h_\st(A_*)\le C_{g,p}\max\{0,-2+\mathcal D+\mathcal U\}.
\end{equation}
Places of potentially good but not good reduction do not contribute to
$S_L$, but their different is still present in $\mathcal D$.

\subsection{Matching weights and the cancellation inequality}
\label{sec:weights}
Call a place $v$ \emph{nongood} if $A$ (equivalently, every nonzero
current $H$) has bad reduction at $v$. By
Lemma~\ref{lem:level-cover}(iii), $L/K$ is unramified at all other
places. Partition the nongood places into
\begin{itemize}
\item $T_0$: places with $r'_v>0$ at which $L/K$ is tamely ramified
  (possibly unramified);
\item $\mathcal W$: places with $r'_v>0$ at which $L/K$ is wildly
  ramified;
\item $P_0$: places with $r'_v=0$, i.e.\ potentially good but not good
  reduction.
\end{itemize}
At $v\in P_0$ the extension $L_w/K_v$ is ramified: otherwise the good
reduction of $A_{L_w}$ would descend along the étale base change. For
$v\in\mathcal W\cup P_0$ define the \emph{depth}
\[
  \dep_v=\begin{cases}b_v+1&\text{if $L_w/K_v$ is wildly ramified,}\\
  1&\text{if $L_w/K_v$ is tamely ramified,}\end{cases}
\]
where $b_v$ is the largest index $i$ with $G_{v,i}\ne1$ in the lower
ramification filtration of $G_v=\Gal(L_w/K_v)$. Hilbert's formula
$\delta_v=\sum_{i\ge0}(\#G_{v,i}-1)$ gives
\begin{equation}\label{eq:different-depth}
  \delta_v\le(e_v-1)\dep_v\quad(v\in\mathcal W\cup P_0),\qquad
  \delta_v=e_v-1\quad(v\in T_0).
\end{equation}

For a nonzero current $H\subset Z$ define weights $w_v$ and local values
$x_v=x_v(H)$ on the nongood places by
\[
  w_v=\frac{\deg v}{e_v},\ \ x_v=(\Delta'_{H,v})^{1/r'_v(H)}
  \quad(v\in T_0);\qquad
  w_v=\dep_v\frac{\deg v}{e_v},\ \ x_v=1\quad(v\in\mathcal W\cup P_0),
\]
and their total mass, first moment and inverse moment
\[
  V=\sum_vw_v,\qquad E_H=\sum_vw_vx_v,\qquad I_H=\sum_v\frac{w_v}{x_v}.
\]
The mass $V$ does not depend on $H$; $E_H$ and $I_H$ do, through the
period indices of $H$ at tame toric places. These are the global
quantities; Section~\ref{sec:local-bumps} produces matching local terms.

\begin{proposition}[Cancellation]\label{prop:cancellation}
  Put
  \[
    \rho=8C_{\rm inc}(G)C_{g,p}+G,\qquad \alpha=d_g\rho .
  \]
  For every nonzero abelian $K$-subvariety $H\subset Z$ of dimension $n$:
  \begin{equation}\label{eq:own-height}
    0<h_\st(H)\le h_\HN(H)\le\rho(\mathcal D+\mathcal U)\le\alpha V,
    \qquad V>0,
  \end{equation}
  and
  \begin{equation}\label{eq:cancellation}
    \frac{h_\HN(H)}{I_H}\le\alpha(\kappa_{n,p}\alpha+1).
  \end{equation}
\end{proposition}

The right side of~\eqref{eq:cancellation} depends only on $g$, $p$ and
$n\le G$. Height, bad support, genus of $C_L$ and the different are all
unbounded, and none of them was assumed bounded: they cancel in the
ratio.

\begin{proof}
  \emph{Positivity.} The variety $H$ is isogenous to $A_*^r$ for some
  $r\ge1$ (Lemma~\ref{lem:ambient}), and $A_*$ is not geometrically
  isogenous to a constant abelian variety. Hence neither is $H$, and
  Proposition~\ref{prop:height-comparisons}(d) gives $h_\st(H)>0$.

  \emph{Height bound.} By Proposition~\ref{prop:height-comparisons}(b),
  (a) with $Z'=Z$, $h_\st(Z)=8h_\st(A_*)$ (by~\eqref{eq:height-duality}),
  and~\eqref{eq:RH},
  \[
    h_\HN(H)\le h_\st(H)+n\mathcal D\le8C_{\rm inc}(G)C_{g,p}
    (\mathcal D+\mathcal U)+G\mathcal D\le\rho(\mathcal D+\mathcal U).
  \]
  The different is supported on nongood places. By~\eqref{eq:different-depth},
  each nongood $v$ contributes at most $(e_v-1)w_v$ to $\mathcal D$, and
  $\mathcal U\le\sum_vw_v$ because $\dep_v\ge1$. Hence
  $\mathcal D+\mathcal U\le\sum_ve_vw_v\le d_gV$ by
  Lemma~\ref{lem:level-cover}(i), and $h_\HN(H)\le\alpha V$. Moreover
  \eqref{eq:RH} and $h_\st(A_*)>0$ give $\mathcal D+\mathcal U>2$, so
  $V>0$.

  \emph{First moment.} On $T_0$, the terms $w_vx_v$ are the energy terms
  of Proposition~\ref{prop:height-comparisons}(c) at a subset of the
  places with $r'_v>0$; so their sum is at most
  $\kappa_{n,p}h_\st(H)\le\kappa_{n,p}\alpha V$. On $\mathcal W\cup P_0$,
  $w_vx_v=w_v$. Hence $E_H\le(\kappa_{n,p}\alpha+1)V$.

  \emph{Cauchy--Schwarz.} Writing $w_v=\sqrt{w_vx_v}\sqrt{w_v/x_v}$ gives
  $V^2\le E_HI_H$, so $I_H\ge V/(\kappa_{n,p}\alpha+1)$, and therefore
  $h_\HN(H)\le\alpha V\le\alpha(\kappa_{n,p}\alpha+1)I_H$.
\end{proof}

%% file: abelian-ubc/local-bumps.tex
\section{Local bumps}\label{sec:local-bumps}

The cancellation inequality~\eqref{eq:cancellation} bounds the height of
a current $H\subset Z$ by a multiple of the inverse moment
$I_H=\sum_vw_v/x_v$. This section and the next construct, at each
nongood place $v$, a nonnegative perturbation $f_v$ of the canonical
metric of $\mathcal L_H$ that keeps the metric semipositive, vanishes at
all integral points of interest, and has mean at least a uniform
multiple of $w_v/x_v$. Section~\ref{sec:multiplicity} converts these
bumps into sections with high multiplicity at all rational torsion
points.

There are three local situations. At tame places of positive toric rank
(Section~\ref{sec:tame-metric}) a cosine in a short dual direction of the
period lattice suffices; its mean is governed by the period index. At
places where a deep ramification group fixes the period lattice
(Section~\ref{sec:period-fixed-metric}), including potentially good
places, we use the ideal of points fixed modulo $\pi'^{\dep}$; its mean
is governed by the depth $\dep$. The remaining case, where deep inertia
moves some periods but fixes others whose lengths are uncontrolled, is
treated in Section~\ref{sec:moving}.

\subsection{Normalizations and the local--global dictionary}
\label{sec:local-normalization}
Fix a nonzero current abelian $K$-subvariety $H\subset Z$ of dimension $n$
with $b_Z(H)\le D$, and write $\mathcal L=\mathcal L_H$; it is rigidified,
symmetric and very ample. For a place $v$ of $K$ we normalize the
absolute value of $K_v$ by $|\pi_v|=\exp(-1)$, and we write $H^\an_{K_v}$
for the Berkovich analytification. The line $\mathcal L$ carries its
canonical (cubical) metric $\|\cdot\|_{v,\can}$, with canonical measure
$c_1(\overline{\mathcal L}_v)^n$ of total mass $(\mathcal L^n)$.

\emph{Weights.} If $\|\cdot\|'=e^{-\phi}\|\cdot\|_{v,\can}$ for a continuous
function $\phi$, we call $\phi$ the \emph{weight} of $\|\cdot\|'$ relative
to the canonical metric. If $\mathcal N$ is a line bundle on a projective
model with generic line $\mathcal L^a$, its \emph{root weight} is the
weight of the $a$-th root of its model metric. A continuous function
$f\ge0$ on $H^\an_{K_v}$ is an \emph{admissible bump} if the metric of
weight $f$ is a uniform limit of root metrics of relatively nef
projective rational models of powers of $\mathcal L$. Its \emph{half-mean}
is
\[
  J_v(f)=\frac1{2(\mathcal L^n)}\int_{H^\an_{K_v}}f\,
  c_1(\overline{\mathcal L}_{v,\can})^n .
\]
The factor $\frac12$ is a convention which makes the centering in
Section~\ref{sec:global-calculation} work.

\emph{Testing points.} A \emph{testing point} at $v$ is a point of
$H^\an_{K_v}$ coming from $H(V)$ for a finite unramified extension
$V/K_v$; write $\mathcal T_v$ for the set of testing points. Every point of
$H(K)$, in particular every rational torsion point, is a testing point at
every place.

\begin{proposition}[Local bumps]\label{prop:local-bumps}
  For all $n\le G$ and $D\ge1$ there is $j_{n,p}(D)>0$, depending only on
  $n$, $p$ and $D$ (with $g$ and $\ell$ fixed by $G$ and $p$), with the
  following property. For every nonzero current $H\subset Z$ of dimension
  $n$ with $b_Z(H)\le D$ there are admissible bumps $f_v$, with $f_v=0$
  for all good places $v$, such that $f_v$ vanishes on $\mathcal T_v$ and
  \begin{equation}\label{eq:local-means}
    J(H):=\sum_v(\deg v)J_v(f_v)\ge j_{n,p}(D)\,I_H .
  \end{equation}
  More precisely, $(\deg v)J_v(f_v)\ge w_v/(128\,n\,x_v)$ for $v\in T_0$,
  and $(\deg v)J_v(f_v)\ge c_{n,p}(D)\,w_v$ for $v\in\mathcal W\cup P_0$,
  with $c_{n,p}(D)>0$ given in Section~\ref{sec:local-assembly}. The
  assertion includes nonsplit Raynaud extensions, arbitrary good
  quotients and mixed fixed and moving period directions.
\end{proposition}

The proof is completed in Section~\ref{sec:local-assembly}.

\paragraph{The local--global dictionary.}
In all local constructions at a nongood place $v$ we put $F=K_v$ and
choose a place $w\mid v$ of the fixed field $L$ of~\eqref{eq:cover}. We
take $F'$ to be the compositum of $L_w$ with a finite unramified
extension of $F$ over which the Raynaud data of $H$ are split; $F'/F$ is
Galois with the same inertia group and the same lower ramification
filtration as $L_w/K_v$. Let $R'$ be its valuation ring and $\pi'$ a
uniformizer, so $|\pi'|=\exp(-1/e)$. With these choices the local
invariants are, \emph{by definition}, the global ones of
Section~\ref{sec:heights}:
\[
  e=e_v,\qquad r=r'_v(H),\qquad \Delta=\Delta'_{H,v},\qquad
  \dep=\dep_v,
\]
and the deep group used at a place of $\mathcal W\cup P_0$ is the last
nontrivial lower ramification group $G_{v,b_v}$ (or the inertia group
$G_{v,0}$ at a tame place of $P_0$). This is a choice of local data, not
an additional claim: a different semistabilizing $F'$ would change $e$
and $\Delta$, and the lower bounds below would no longer match the weights
$w_v/x_v$. Since $(\Delta')^{1/r}/e$ is invariant under further
ramification while $(\Delta')^{-1/r}/e$ is not, the matching at tame
places requires precisely the field $L_w$ used to define $I_H$.

\subsection{Projective models from degeneration data}\label{sec:local-models}
In Sections~\ref{sec:local-models}--\ref{sec:period-fixed-metric} write
$A=H_{F'}$ and keep $\mathcal L$ for its line. Let
\[
  1\to T\to\widetilde A\to\mathcal B\to0,\qquad
  A^\an=\widetilde A^\an/Y,\qquad X=\Hom(T,\Gm),\qquad\Lambda=X^*
\]
be the Raynaud extension over $R'$, with $\mathcal B$ an abelian scheme
and $Y$ the period lattice; we use the line bundle, period embeddings,
Poincaré isomorphisms and cocycles of the degeneration data
\citep[II.1, III.7.1--8.2]{FC90}. The tropicalization
$u:A^\an\to\Lambda_\R/Y$ records $\chi\mapsto-e\log|\chi|$ on a lift to
$\widetilde A^\an$; thus $u$ is measured in $\ord_{\pi'}$-units, and the
toric coordinates of $F'V$-points, $V/F$ unramified, lie in $\Lambda$.

\emph{Symmetrization.} Replace the Raynaud data of $\mathcal L$
temporarily by those of $\mathcal L\otimes[-1]^*\mathcal L\simeq\mathcal L^2$.
Symmetrization cancels the toric character of the action, so the Raynaud
line of $\mathcal L^2$ is the pullback of a symmetric ample line $M$ on
$\mathcal B$. The canonical metric of $\mathcal L$ has weight $q(u)/e$
relative to the square root of the model metric defined by $M$, where
$q$ is a positive definite quadratic form on $\Lambda_\R$ with Hessian
$B$ satisfying $B\circ\iota=\lambda_{\mathcal L}|_Y:Y\to X$. Accordingly,
potentials for $\mathcal L^2$ obey the period law of $2q$:
\[
  P(u+y)=P(u)+2B(y,u)+2q(y)\qquad(y\in Y).
\]
Taking square roots at the end restores $\mathcal L$.

\emph{Potentials and charts.} We use convex rational piecewise affine
functions $P$ on $\Lambda_\R$ with this period law, normalized by
$P(0)=0$ and with a vertex at $0$. For the ample construction we take the
maximal domains of affinity of $P$ and their faces as cells, so $P$ bends
strictly across every wall between maximal cells. For a bounded rational
cell $\Delta_0\subset\Lambda_\R$ use the chart
\[
  R_{\Delta_0}=R'\bigl[\pi'^a\chi^m:\ a\in\Z,\ m\in X,\
  a+\langle m,u\rangle\ge0\ \text{for all }u\in\Delta_0\bigr].
\]
The defining monoid is finitely generated and saturated; equivalently,
$R_{\Delta_0}$ is the intersection of the Gauss valuation rings of the
vertices of $\Delta_0$ with $F'[X]$. It is normal, flat and of finite
type, and its generic torus has character lattice $X$. Face charts are
monomial localizations. Glue them and form the associated $T$-bundle over
$\mathcal B$. If a positive integer $d$ clears $P$, write
$dP=-a_{\Delta_0}-\langle m_{\Delta_0},u\rangle$ on a cell and use the
line frame $\pi'^{a_{\Delta_0}}\chi^{m_{\Delta_0}}e_M^d$. The ratios of
these frames are units on face charts. On overlaps of the base, a
character contributes its degree-zero coefficient line, which glues the
local frames to an invertible sheaf. The period law of $P$ makes the
period cocycle preserve these lattices.

\emph{Relative completeness.} We check the conditions of a relatively
complete model \citep[III.3.1, pp.~60--61]{FC90}. The vertex at $0$ gives
the open semiabelian subscheme. The associated-torus construction extends
the torus action to the model and to the relative line obtained by
removing the good factor $M^d$, and the period maps act on the model and
its line. Finitely many orbits of cells give a finite-type invariant open
subscheme whose period translates cover the model. For valuative
completeness, centre a valuation on the proper good base and trivialize
the torsor there. Pairing each character and its negative with the
period ideals says that its valuation is bounded above and below by
integral multiples of $v(\pi')$. If $v(\pi')=0$, all character valuations
vanish and the centre lies in the generic torus. Otherwise the coordinate
valuations lie in a bounded rational box, which meets only finitely many
cells. Elimination of rational linear inequalities shows that these
cells cover ordered-group-valued points just as they cover real points.
Conversely, a centre in a bounded cell chart gives the character bounds
from its defining monomials. This proves the required equivalence for
arbitrary valuation rings.

\emph{Ampleness.} The supporting affine function of a maximal cell gives
a monomial section; its good coefficient line is an ample power of $M$
twisted by a degree-zero line. Strict bending makes the equality locus of
the supporting function exactly that cell. Combining its monomial with
suitable sections on the good base gives affine nonvanishing open sets,
and they form a basis of the topology: the affine Farkas lemma writes the
valuation function of a regular chart monomial as a nonnegative constant
plus a nonnegative combination of the facet inequalities of the cell;
adding a large multiple of $P$ minus the cell's supporting function makes
it nonnegative everywhere; and powers of the chosen good-base section
clear the finitely many coefficient denominators. Thus a high power of
the cell section extends each chart function, and one more factor
confines its nonvanishing locus to the given affine open. This is the
ampleness condition of \citet[III.3.1(2)]{FC90}.

\emph{The projective quotient.} On the special fibre, the closure of a
finite-type covering open meets only finitely many of its period
translates, and the period action is free
\citep[III.4.5--4.6, p.~65]{FC90}. These statements concern the special
fibre and its thickenings, and \citet[Proposition~III.4.8]{FC90} then
gives the projective formal quotient and algebraizes its ample line. The
equivalence between degeneration data and actual pairs
\citep[III.6.4 and III.7.2, pp.~75--76]{FC90}, applied to the given period
embedding and line cocycle, identifies the generic pair with
$(A,\mathcal L^{2d})$. The root metric on $\mathcal L$ has weight
$P/(2e)$ relative to the square root of the $M$-model. Clearing $d$
changes only the power of the line. When a common refinement of several
such models is needed, take the closure of the generic diagonal in their
product and normalize. The pulled-back lines are relatively nef;
ampleness is asserted only for the original maximal-affinity models.

\subsection{Approximation and elementary operations}\label{sec:operations}
\emph{Strongly convex targets.} Let $\varphi$ be a $Y$-periodic function
such that $2q+\varphi$ is strongly convex, and let a grid containing $0$ be
specified on which $\varphi=d\varphi=0$. Rational convex potentials with
the period law of $2q$ approximate $2q+\varphi$ uniformly while keeping
its values at the grid. To see this, choose finitely many rational strict
supporting minorants on a period fundamental domain and include all
their period translates; the negative quadratic term in the translation
parameter gives local finiteness and bounded cells. To keep the grid
points as vertices, adjoin, for each grid point $\lambda$, the affine
functions
\[
  2q(\lambda)+\langle\nabla(2q)(\lambda)+\eta\varepsilon,u-\lambda\rangle,
  \qquad\varepsilon\in\{0,\pm e_1,\ldots,\pm e_r\}.
\]
For small rational $\eta$ these agree with $2q+\varphi$ at their own grid
point, are strictly smaller at the other grid points, and exceed
$2q+\varphi$ by at most $\eta^2/(2\mu)$, where $\mu$ is a lower bound for
its Hessian. Letting $\eta$ and the minorant error tend to zero gives
rational relatively nef models on the same line whose root metrics
converge uniformly to the metric of weight $\varphi/(2e)$.

\emph{Maxima.} The maximum of two admissible weights is admissible. On a
common model blow up the fractional sum of their line lattices. The
invertible quotient of their direct sum has nonnegative degree on every
vertical curve, because at least one summand maps generically
nontrivially to it, and its weight is the maximum.

\emph{Galois descent.} A Galois-invariant semipositive metric over $F'$
descends to $F$, also in the wildly ramified case. Form equivariant graph
models and take the quotient by the finite group. A linearized line has
a power, by the group order, that descends: on an invariant neighbourhood
of an orbit, tensor all translates of a local nonvanishing frame; the
transition ratios are invariant units. The quotient is projective by the
same invariant-section construction, and nefness is detected after finite
pullback on curves. Taking roots gives the original metric. Averaging a
weight over $\Gal(F'/F)$ corresponds to the root of a tensor product of
semipositive metrics, so it preserves admissibility, testing zeros and
half-means. All these operations keep the specified generic line.

\subsection{Canonical measures and half-means}\label{sec:canonical-measures}
The canonical measures can be computed on the projective models above:
place at the generic analytic point of each special component its
intersection number with the model line, including the component
multiplicity. Uniform limits of nef models give the canonical measure and
the usual metric-change pairings. For toric functions, the normalized
pushforward of the canonical measure to $\Lambda_\R/Y$ is Haar measure;
this is the full-abelian-variety case of
\citet[Theorem~6.7 and Remarks~6.8--6.10, pp.~715--716]{Gub10}. The
quadratic form has constant Monge--Ampère density, and the good fibre
contributes its fixed top degree to every cell.

On a common proper refinement, an exceptional component mapping to a
lower-dimensional subset has zero top degree for the pulled-back
canonical model line, by the projection formula. So only strict transforms
of canonical components contribute, and their points are the
\emph{generic-good Gauss points} $\xi_u$, $u\in\Lambda_\R$: the points over
$u$ that restrict to the generic point of the good special fibre. This
remains true after blowing up zeros of good theta coefficients. Since the
perturbing function is integrated against canonical curvature, a lower
bound at the points $\xi_u$ passes to the canonical integral.

Uniform approximation is compatible with this passage. Changing one nef
factor by a weight of sup norm $\epsilon'$ changes a pairing with a
difference of two nef metrics by at most $2(\mathcal L^n)\epsilon'$, by the
metric-change formula and positivity; changing the test function costs at
most $(\mathcal L^n)$ times its sup norm. The absolute value of $F$ is
kept under all field extensions, so normalized integrals and half-means
are unchanged.

\subsection{Two basic bumps}\label{sec:basic-bumps}

\begin{lemma}[Congruence-ideal modification]\label{lem:congruence-ideal}
  Let $a,c\ge1$ be integers and $\mathcal N$ a line bundle on a projective
  $R'$-model with generic line $\mathcal L^a$ and root weight $\gamma$.
  Let $\mathcal I$ be an ideal with $\pi'^c\OO\subset\mathcal I\subset\OO$;
  on its blowup $\beta$ write $\mathcal I\OO=\OO(-D_{\mathcal I})$ and let
  $\mathcal X_s$ be the full special fibre. If
  $\beta^*\mathcal N(-D_{\mathcal I})$ is relatively nef, then so is
  $\beta^*\mathcal N(-D_{\mathcal I}+c\mathcal X_s)$, on the same generic
  line, and its root weight is $\gamma+\psi$ with
  \begin{equation}\label{eq:congruence-weight}
    \psi=\frac{c/e+\log\|\mathcal I\|}{a},\qquad 0\le\psi\le\frac c{ae}.
  \end{equation}
  The function $\psi$ vanishes at every point at which the values of
  $\mathcal I$ lie in $\pi'^c\OO$. A sufficient condition for nefness is
  that $\mathcal I\mathcal N$ be generated by global sections.
\end{lemma}

\begin{proof}
  The exceptional divisor contributes $a^{-1}\log\|\mathcal I\|$ to the
  root weight; $c\mathcal X_s$ contributes $c/(ae)$ and has degree zero on
  vertical curves. The inclusions $\pi'^c\OO\subset\mathcal I\subset\OO$
  give the bounds, and at the specified points $\|\mathcal I\|=|\pi'|^c$.
  If $\mathcal I\mathcal N$ is generated, so is $\beta^*\mathcal N(-D_\mathcal
  I)$. The same calculation passes to uniform limits of the background
  metrics.
\end{proof}

For a nonzero $\chi\in Y^*=\Hom(Y,\Z)$ write
$|\chi|_B^2=B^{-1}(\chi,\chi)$, where $B^{-1}$ is the dual form on
$\Lambda_\R^*\supset Y^*$.

\begin{lemma}[A toric cosine]\label{lem:toric-cosine}
  For nonzero $\chi\in Y^*$ the function
  \begin{equation}\label{eq:toric-cosine}
    f_\chi(u)=\frac{1-\cos(2\pi\chi(u))}{64\,e\,|\chi|_B^2}\ge0
    \qquad\text{satisfies}\qquad J_v(f_\chi)=\frac1{128\,e\,|\chi|_B^2}.
  \end{equation}
  The weights $\pm f_\chi$ are both admissible on $\mathcal L$, and
  $f_\chi=df_\chi=0$ wherever $\chi(u)\in\Z$.
\end{lemma}

\begin{proof}
  The Cauchy--Schwarz inequality $\chi\chi^{\mathsf t}\le|\chi|_B^2B$ gives
  $\Hess(q\pm ef_\chi)\ge(1-\pi^2/16)B>0$. Apply the strongly convex
  approximation of Section~\ref{sec:operations} on the grid $\{u:\chi(u)
  \in\Z\}\supset Y$ to $2(q\pm ef_\chi)$, and take roots to return to
  $\mathcal L$; clearing rational model slopes changes only model powers.
  The exact continuous function supplies all the stated zeros. Integrating
  the nontrivial character against Haar measure gives the mean $\frac12$
  of $1-\cos$, hence~\eqref{eq:toric-cosine}.
\end{proof}

\subsection{Tame places of positive toric rank}\label{sec:tame-metric}
Let $v\in T_0$, so $r=r'_v(H)>0$ and $\Delta=\Delta'_{H,v}$. In bases, the
period map $\iota$ and the polarization satisfy $B\,U=W_\lambda$ with
$W_\lambda$ integral nonsingular (the matrix of $\lambda_{\mathcal L}|_Y$)
and $|\det U|=\Delta$. Hence $\det B\ge\Delta^{-1}$. Minkowski's theorem
gives $0\ne\chi\in X=\Lambda^*$ with
\[
  |\chi|_B^2\le r(\det B)^{-1/r}\le r\,\Delta^{1/r}
\]
(the unit ball contains a cube of side $2/\sqrt r$). Since $X\subset Y^*$, Lemma~\ref{lem:toric-cosine}
applies to $\chi$. Every testing point has tropical coordinate in
$\Lambda/Y$, on which $\chi$ is integral, so it is a zero of $f_\chi$, and
\[
  J_v(f_\chi)\ge\frac{\Delta^{-1/r}}{128\,r\,e}\ge
  \frac1{128\,n}\cdot\frac1{e_v\,x_v}.
\]
Galois averaging and descent (Section~\ref{sec:operations}) keep this mean
and the zeros. Multiplying by $\deg v$ gives the bound of
Proposition~\ref{prop:local-bumps} at $v\in T_0$.

\subsection{Deep inertia fixing the periods}\label{sec:period-fixed-metric}
Let $D_\sigma\subset\Gal(F'/F)$ be a nontrivial subgroup of the inertia
group which acts trivially on $R'/\pi'^{\dep}$, fixes $Y$, and acts
nontrivially on the special fibre of $\mathcal B$. In the application,
$\dep=b_v+1$ and $D_\sigma\subset G_{v,b_v}$ at wild places, and $\dep=1$,
$D_\sigma=G_{v,0}$ at tame places of $P_0$.

The polarization embeds $Y$ in $X$ with finite cokernel equivariantly, so
$D_\sigma$ fixes $X$ as well. Its action on the symmetrized Raynaud line
descends to the good line $M$: a possible character would be a
homomorphism from the finite group $D_\sigma$ to the torsion-free $X$, and
so vanishes.

\emph{The fixed-point ideal.} Let $\mathcal J$ be the ideal of the inverse
image of the fixed subscheme of $D_\sigma$ on $\mathcal B\bmod\pi'^\dep$.
In the projective embedding by $M^3$, $\mathcal J$ is generated by
$\pi'^\dep$ and the minors $s_i\,\tau(s_j)-s_j\,\tau(s_i)$ for all $i,j$
and $\tau\in D_\sigma$. So $\mathcal JM^6$ is generated and
$\pi'^\dep\OO\subset\mathcal J\subset\OO$. Its reduction is proper, since
$D_\sigma$ acts nontrivially on the special fibre. Every period projects
to a $D_\sigma$-fixed section of the good base, and translation by it
preserves the fixed subscheme, hence the ideal. So $\mathcal J$ descends
through each finite-thickening period quotient of
Section~\ref{sec:local-models}.

\emph{The modified line.} Let $(\mathcal X_j,\mathcal L_j)$ be canonical
approximating models with generic line $\mathcal L^{2d_j}$. Blow up
$\mathcal J$, with exceptional divisor $D_j$ and full special fibre
$\mathcal X_{s,j}$. The line
\[
  \beta_j^*\mathcal L_j^{9}\bigl(-d_jD_j+d_j\dep\,\mathcal X_{s,j}\bigr)
\]
has generic line $\mathcal L^{18d_j}$ and is relatively nef. Here is the
curve check, keeping the coefficient twists. On $\mathrm{Bl}_\mathcal
J\mathcal B$ the line $M^9(-D)$ is relatively ample, since $\mathcal JM^6$
is generated and $M^3$ is very ample. Each toric component carries its
$d_j$-th power tensored with degree-zero character lines. Over the finite
residue field, finitely many generating character lines have finite
order; pull back the special base by a multiplication map killing them,
which is finite and surjective even if inseparable. Then the torsor
splits and the line becomes an external product of this nef good-base
line and a convex toric line. All vertical curve degrees are nonnegative
after the pullback, hence before it. The term $d_j\dep\mathcal X_{s,j}$ has
degree zero on vertical curves.

\emph{The bump and its mean.} Apply Lemma~\ref{lem:congruence-ideal} with
model line $\mathcal L_j^9$ (so $a=18d_j$), ideal $\mathcal J^{d_j}$ (which
has the same blowup) and $c=d_j\dep$. The root weight added is
$\frac1{18}(\dep/e+\log\|\mathcal J\|)$, independent of $j$; in the
canonical limit we obtain the admissible bump
\[
  f=\frac1{18}\bigl(\dep/e+\log\|\mathcal J\|\bigr),\qquad
  0\le f\le\frac\dep{18e}.
\]
Every canonical component dominates the generic point of the good special
fibre, where $\mathcal J$ is a unit; so $f(\xi_u)=\dep/(18e)$ at all
generic-good Gauss points, and by Section~\ref{sec:canonical-measures}
\[
  J_v(f)=\frac\dep{36e}.
\]

\emph{Testing zeros.} Let $x$ be a point over a finite unramified $V/F$.
It has a Raynaud lift $\widetilde x$ over $F'V$, because $H^1(F'V,Y)=0$ for a
constant torsion-free lattice. For $\tau\in D_\sigma$, viewed in
$\Gal(F'V/V)$, the difference $\tau(\widetilde x)-\widetilde x$ is a cocycle
$D_\sigma\to Y$ for the trivial action, i.e.\ a homomorphism from a finite
group to a torsion-free group, hence zero. So the good projection of
$\widetilde x$ is $D_\sigma$-fixed, its reduction modulo $\pi'^\dep$ lies in
the fixed subscheme, and the values of $\mathcal J$ at $x$ lie in
$\pi'^\dep\OO$; the lemma gives $f(x)=0$. Averaging and descent keep both
the mean and the zeros.

\emph{Potentially good places.} The same construction with $Y=0$ applies,
with the same mean $\dep/(36e)$. It requires that nontrivial inertia act
nontrivially on the good special fibre: an origin-preserving automorphism
acting trivially there fixes all prime-to-$p$ torsion, hence fixes the
good abelian scheme. Section~\ref{sec:local-assembly} shows that the
inertia of $L/K$ acts faithfully, so there is no redundant inertia.

%% file: abelian-ubc/moving-periods.tex
\section{Deep inertia moving some periods}\label{sec:moving}

We keep the notation of Section~\ref{sec:local-bumps}. The remaining
local case is a place $v\in\mathcal W$ at which the last nontrivial lower
ramification group acts faithfully on the period lattice $Y$. Choose an
element $\sigma$ of order $p$ in that group; it acts trivially on
$R'/\pi'^{\dep}$ and nontrivially on $Y$.

\paragraph{The difficulty and the plan.}
A natural bump is again a congruence ideal: points fixed by $\sigma$ are
congruent to their conjugates modulo $\pi'^\dep$, and the ideal of
$2\times2$ minors $s\,\sigma(s')-s'\sigma(s)$ measures this. But $\sigma$
fixes some period directions and moves others, and the lengths of the
fixed periods are not controlled by anything in~\eqref{eq:cancellation}.
A bump whose error depends on those lengths is useless. The construction
therefore (1) splits the lattices into fixed and moving blocks after an
isogeny of bounded degree (Section~\ref{sec:moving-split}); (2) builds
theta sections whose norms factor over the two blocks
(Sections~\ref{sec:roofs}--\ref{sec:coefficient-lattices}); (3) uses a
minor in which the fixed-block factor cancels exactly
(Section~\ref{sec:fixed-width}); (4) averages over translations in the
fixed directions, which replaces the uncontrolled fixed width by the
bounded index $\nu$ (Sections~\ref{sec:fixed-translations}--
\ref{sec:moving-average}); and (5) takes the maximum with a cosine in the
moved directions, so that no case distinction on the depth is needed
(Section~\ref{sec:moving-cosine}).

\subsection{Splitting the lattices}\label{sec:moving-split}
Write $A=H_{F'}$, of dimension $n$ and toric rank $r$, and put
$N_\sigma=1+\sigma+\cdots+\sigma^{p-1}$ and
\[
  X'=X^\sigma\oplus\ker N_\sigma=X_0\oplus X_1,\qquad
  Y'=Y^\sigma\oplus\ker N_\sigma=Y_0\oplus Y_1 .
\]
The sums are direct because $N_\sigma=p$ on invariants and the lattices are
torsion-free, and $pX\subset X'$ because
$px=N_\sigma x+\sum_{i<p}(1-\sigma^i)x$ with $N_\sigma(1-\sigma^i)=0$;
likewise for $Y$. So the indices satisfy $i_X=[X:X'],\ i_Y=[Y:Y']\le p^r$.

Push the Raynaud extension out along $T\to T'=\Hom(X',\Gm)$, giving
$\phi:\widetilde A\to\widetilde A'$. Its kernel is killed by $p$, so
$[p]=\psi\phi$ for some $\psi$, and then $\phi\psi=[p]$. The degeneration
data with periods $\phi(Y')$ define an abelian variety $A_0$ over $F'$.
The map $\phi\circ[p]$ sends $Y$ into $\phi(pY)\subset\phi(Y')$ and induces
$U:A\to A_0$; the map $\psi$ sends $\phi(Y')$ into $pY'\subset Y$ and
induces $\Psi:A_0\to A$; both composites are multiplication by $p^2$.
Counting semiabelian degrees and period indices,
\[
  \deg\Psi=p^{2n}i_Y/i_X\le p^{3n},\qquad\deg U=p^{2n}i_X/i_Y .
\]
Both maps are $\sigma$-equivariant.

Put $L_0=\Psi^*\mathcal L$. Its period map is $\lambda_0=p^2\lambda|_{Y'}$
(the character map $\psi^*:X\to X'$ is multiplication by $p$), so its
Hessian is block diagonal for the fixed and moving subspaces, with
integral blocks $B_0$, $B_1$ on $Y_0$, $Y_1$; write $q_i(u)=B_i(u,u)/2$.
Let $d=\rk Y_0$ and $m=\rk Y_1$; then $m>0$ because $\sigma$ acts
nontrivially on $Y$. Put $\nu=[X_0:\lambda_0(Y_0)]$ if $d>0$ and $\nu=1$
otherwise. Then
\begin{equation}\label{eq:nu-volume}
  \nu\le[X':\lambda_0(Y')]\le\chi(L_0)=\deg\Psi\cdot\chi(\mathcal L)
  \le p^{3n}\chi(\mathcal L)\le p^{3n}6^nD,
\end{equation}
using~\eqref{eq:volume} for the last step. The middle inequality comes
from the Fourier expansion of theta functions: each character coset
modulo $\lambda_0(Y')$ contributes a good coefficient space of the same
positive dimension $\chi(M_0)$, for a good coefficient line $M_0$ in the
degeneration data of $L_0$, and their direct sum is $H^0(A_0,L_0)$
\citep[II.5--6.2, pp.~43--52]{FC90}.

\subsection{Half-period roofs}\label{sec:roofs}
The max-of-affine theta envelope of a full lattice and its quasi-period
law are classical \citep[\S5.2 and Lemma~5.6, pp.~216--217]{MZ08}. We use
half-period translates of that envelope, and check the normalization and
integrality needed for model frames.

Let $B$ be a positive definite integral form on a lattice $\mathcal Y$ of
rank $j$, put $q(u)=B(u,u)/2$, and let $R$ be its covering radius. For
each $\alpha\in\mathcal Y/2\mathcal Y$ choose a shortest representative
$v_\alpha$ and set
\begin{equation}\label{eq:half-period-roof}
  S_\alpha=\tfrac12v_\alpha+\mathcal Y,\qquad
  P_\alpha(u)=\max_{z\in S_\alpha}\{B(z,u)-q(z)\}+q(\tfrac12v_\alpha),
  \qquad p(u)=\max_\alpha P_\alpha(u).
\end{equation}
These are functions on the real tropical space; no algebraic point is
divided by two. They have the following properties.
\begin{enumerate}[label=(\roman*)]
\item $P_\alpha$ does not depend on the choice of $v_\alpha$. Since
  $S_\alpha=-S_\alpha$ and $\frac12v_\alpha$ is a shortest element of
  $S_\alpha$, each $P_\alpha$ is even, convex, nonnegative and zero at
  $0$; indeed $P_\alpha(u)\ge|B(\frac12v_\alpha,u)|$.
\item Reindexing $z\mapsto z+y$ gives the quasi-period law
  $p(u+y)=p(u)+B(y,u)+q(y)$ for $y\in\mathcal Y$. Isometries preserving
  $\mathcal Y$ permute the half-period cosets, so $p$ is invariant under
  them.
\item Writing $z=\frac12v_\alpha+y$,
  \[
    2P_\alpha(u)=\max_{y\in\mathcal Y}\{B(v_\alpha+2y,u)-B(y,y)
    -B(v_\alpha,y)\}.
  \]
  So $2p$ has integral slopes in the character lattice and integral
  constants. It is the difference of quadratic values that is integral
  after doubling, not the individual $q(\frac12v_\alpha)$.
\item At $0$ all $P_\alpha$ are active, with slopes including
  $\pm\frac12\lambda_0(v_\alpha)$. The shortest representatives of the
  parity classes of a basis have coordinate matrix congruent to the
  identity modulo $2$, hence nonzero determinant; the convex hull of
  their signed slopes is a neighbourhood of $0$, so $p$ has a full corner
  at $0$.
\item Completing squares,
  \[
    P_\alpha(u)=q(u)+\tfrac12\dist_B(0,S_\alpha)^2
    -\tfrac12\dist_B(u,S_\alpha)^2,\qquad |p-q|\le R^2/2 .
  \]
\item The affine maxima are locally finite. Their maximal domains are
  bounded rational cells with finitely many period orbits; we use these
  cells and their faces, so the bending is strict across every wall.
\end{enumerate}

Apply this to both blocks, obtaining $p_i$ with covering radii $R_i$
($p_0=0$ and $R_0=0$ if $d=0$). Fix
\[
  a=4,\qquad A_i=a\,p_i .
\]
The $A_i$ have integral slopes and constants, independently of the period
widths and of the depth, and they are $\sigma$-invariant by (ii). Apply
the symmetrized construction of Section~\ref{sec:local-models} to $L_0$
with potential $2(p_1+p_0)$, which has the period law of $2(q_0+q_1)$,
and clearing integer $2$. It gives an equivariant ample model line
$\mathcal C$ with generic line $L_0^4$ and root weight $(p_1+p_0)/e$
relative to the square root of its good model; its monomial frames have
integral exponents even when the vertices of the cells have unbounded
denominators. Write $M_{\mathcal C}$ for its good coefficient line (it is
not the line $M$ of Section~\ref{sec:local-models}). The normalized generic
$\sigma$-action extends integrally: its divisor on the normal model has
zero vertical coefficients because the model norms are invariant, and its
cocycle condition follows by density.

\subsection{Full coefficient lattices and theta sections}
\label{sec:coefficient-lattices}
For $x=x_1+x_0\in X'$ put
\[
  c_i(x_i)=\Bigl\lceil\sup_{u_i}\{-\langle x_i,u_i\rangle-A_i(u_i)\}
  \Bigr\rceil,\qquad c(x)=c_1(x_1)+c_0(x_0).
\]
Thus $\pi'^{c(x)}\chi^x$ times a primitive coefficient is the most
divisible Fourier term that is integral on the model $\mathcal C$. We use
the full good coefficient module $H^0(\mathcal B,M_{\mathcal C}\otimes
\OO_x)$, not a single selected coefficient. It is free and commutes with
reduction, by ample vanishing on the good abelian scheme. A primitive
section has nonzero reduction, so it has norm $1$ at the generic good
special point and norm at most $1$ at all integral points.

Start with $\pi'^{c(x)}$ times a primitive coefficient section and sum its
period translates. The scalar change under a period $y$, and the shift of
$c$, are
\begin{equation}\label{eq:theta-scalar}
  d_x(y)=\tfrac a2B(y,y)-\langle x,y\rangle,\qquad
  c_i(x_i+a\lambda_0z)=c_i(x_i)+\langle x_i,z\rangle+\tfrac a2B_i(z,z).
\end{equation}
The second identity follows by substituting $u_i-z$ in the supremum and
using the quasi-period law; its shift is an integer, so the ceiling causes
no loss. For the first, use the actual period operator: it changes the
Fourier weight $x$ to $x-a\lambda_0(y)$ and acts on the coefficient by the
good-base translation and Poincaré isomorphism of the degeneration data
\citep[III.2, data (4)--(7), pp.~57--58]{FC90}. The scalar part of the
symmetrized cocycle of $L_0^2$ has valuation $c_+(y)$ with
$c_+(y+z)=c_+(y)+c_+(z)+2B(y,z)$ and $c_+(-y)=c_+(y)$, so
$c_+(y)=B(y,y)=2q(y)$. Its power $a/2$ contributes $aq(y)$, and translating
the weight character contributes $-\langle x,y\rangle$. This gives the
first identity, and the two together show that every Fourier term stays
exactly at its integrality threshold. After extracting this scalar, every
period map is an integral isomorphism of good coefficient lines: it is a
generic Poincaré/translation isomorphism, its divisor has no horizontal
part, and the only vertical prime of the normal good model is the
integral special fibre, whose coefficient is removed with the scalar. So
the remaining map and its inverse preserve primitive sections.

The positive quadratic term in~\eqref{eq:theta-scalar} makes the tails tend
to zero as regular sections on every bounded family of charts. Exact
period reindexing, descent on finite thickenings and proper formal
existence give integral theta sections. Representatives of
$X_i/a\lambda_0(Y_i)$ and bases of all good coefficient modules give a
finite free lattice $S\subset H^0(A_0,L_0^a)$ spanning the generic
sections: distinct cosets have disjoint Fourier supports, and the period
recurrence identifies their sum with the whole generic section space. It
is $\sigma$-stable, because the potentials are invariant and
$\sigma(\pi')/\pi'$ is a unit.

\emph{Norms at Gauss points.} At a generic-good Gauss point $\xi_u$, the
norm of the primitive generator of the coset $(\alpha,\beta)$ (moving and
fixed parts) factors as $b_{1,\alpha}(u_1)\,b_{0,\beta}(u_0)$, the maxima
of its exponential affine terms in each block. If $\mathfrak b$ is the
evaluation base ideal of $S$, then
\[
  \|\mathfrak b(\xi_u)\|=b_1(u_1)\,b_0(u_0),\qquad
  b_i=\max_\alpha b_{i,\alpha},\qquad 0<b_i\le1,
\]
and at any analytic point over $u$ the section norms are at most the Gauss
norm. Blow up $\mathfrak b$ to obtain a generated line $\mathcal N$ with
generic line $L_0^a$. Its root weight $g_0$ relative to the canonical
metric satisfies
\begin{equation}\label{eq:g0-bound}
  g_0\le\frac{\rho_1(u_1)+\rho_0(u_0)}e,\qquad
  \rho_i=p_i+\frac ea\log b_i-q_i,\qquad
  -\tfrac12R_i^2\le\rho_i\le\tfrac12R_i^2,
\end{equation}
at every analytic point over $u$, with equality at $\xi_u$. The function
$q_i+\rho_i$ is a maximum of normalized affine theta terms, hence convex,
and $\rho_i$ is periodic. For the upper bound use $b_i\le1$ and
$p_i-q_i\le R_i^2/2$. For the lower bound take $u_i$ in the centred
Voronoi cell of $Y_i$. Since $p_i\ge0$ and $p_i(0)=0$, one has $c_i(0)=0$
exactly, and keeping the primitive Fourier term of weight $0$ gives
$b_i(u_i)\ge\exp[-ap_i(u_i)/e]$, so $\rho_i(u_i)\ge-q_i(u_i)\ge-R_i^2/2$;
periodicity extends this everywhere. There is no ceiling loss, and
generation at every good special point is not needed.

\subsection{Cancellation of the fixed width}\label{sec:fixed-width}
Choose a shortest nonzero $v_1\in Y_1$ and put $m_1=\lambda_0(v_1)\in X_1$.
Since $v_1$ is primitive in $Y_1$, the moving cosets of $0$ and $m_1$ modulo
$a\lambda_0(Y_1)$ are distinct. The shortest elements
$\pm\frac12v_1$ of its half-period coset give $p_1(u)\ge|B_1(v_1,u)|/2$,
so $A_1(u)\ge|\langle m_1,u\rangle|$ and $c_1(0)=c_1(m_1)=0$ exactly. For
$0\ne y_1\in Y_1$, minimality of $v_1$ and Cauchy--Schwarz give
$|B_1(v_1,y_1)|\le B_1(y_1,y_1)$, and since $a=4$ and $B_1$ is integral,
\[
  \tfrac a2B_1(y_1,y_1)-\langle m_1,y_1\rangle\ge B_1(y_1,y_1)\ge1,
  \qquad\tfrac a2B_1(y_1,y_1)\ge2 .
\]
So, by~\eqref{eq:theta-scalar}, all Fourier terms with nonzero moving
period are smaller than the leading ones by at least $|\pi'|$.

Fix a fixed-block coset $\beta$ and the primitive theta sections
$\Theta_{0,\beta}$ and $\Theta_{m_1,\beta}$. At $u_1=0$ their terms with
moving period zero have the distinct moving characters $0$ and $m_1$,
with fixed-variable coefficient norms both equal to $b_{0,\beta}(u_0)$;
all other terms are smaller by at least $|\pi'|$, uniformly in $u_0$, by
the inequalities above and transport of primitive coefficients. The minor
\[
  Q_\beta=\Theta_{0,\beta}\,\sigma\Theta_{m_1,\beta}-
  \Theta_{m_1,\beta}\,\sigma\Theta_{0,\beta}
\]
has leading moving characters $\sigma m_1$ and $m_1$, which are distinct:
a nonzero $\sigma$-fixed element of $\ker N_\sigma$ would satisfy
$pm_1=0$. The coefficient of $w=\sigma m_1$ therefore has norm exactly
$b_{0,\beta}(u_0)^2$, since the fixed-variable Gauss algebra is
multiplicative and every omitted contribution is strictly smaller. This
coefficient does not depend on $u_1$, so it may be kept at all moving
coordinates. Choose $\beta$ maximizing $b_{0,\beta}(u_0)$ and divide by the
squared base norm $b_1^2b_0^2$ when passing to $\mathcal N^2$. The fixed
factor cancels, and with $b_1\le1$,
\begin{equation}\label{eq:minor-lower}
  \|Q_\beta(\xi_u)\|_{\mathcal N^2}\ge
  \exp\bigl[-(\langle w,u_1\rangle+2ap_1(u_1))/e\bigr].
\end{equation}

\emph{The congruence ideal.} On $\mathcal N^2$ let $\mathcal J$ be generated
by all minors $s\,\sigma(s')-s'\sigma(s)$ of an $R'$-basis of $S$ and by
$\pi'^\dep$ times all products of two basis sections. Since $\mathcal N$
is generated, $\pi'^\dep\OO\subset\mathcal J\subset\OO$ and
$\mathcal J\mathcal N^2$ is generated. Lemma~\ref{lem:congruence-ideal},
for the line $\mathcal N^2$ with generic line $L_0^{2a}$, gives the
admissible root weight $g_0+\psi$ with
\[
  \psi=\frac{\dep/e+\log\|\mathcal J\|}{2a},\qquad
  0\le\psi\le\frac\dep{2ae}.
\]
At every $\sigma$-fixed point over $F'V$, for $V/F$ finite unramified,
properness extends the point to the equivariant model, and its
projective coordinates are fixed modulo $\pi'^\dep$ up to one common unit;
so $\psi=0$ there. On the centred moving Voronoi cell,
$\|u_1\|_{B_1}\le R_1$ and $\|v_1\|_{B_1}\le2R_1$ (as $\frac12v_1$ lies in
that cell), so $|\langle w,u_1\rangle|=|B_1(\sigma v_1,u_1)|\le2R_1^2$ and
$p_1(u_1)\le q_1(u_1)+R_1^2/2\le R_1^2$. Since $Q_\beta\in\mathcal J$, with
$a=4$~\eqref{eq:minor-lower} gives
\begin{equation}\label{eq:moving-psi}
  \psi(\xi_u)\ge\frac\dep{8e}-\frac{5R_1^2}{4e},
\end{equation}
and periodicity extends this to all moving coordinates.

\subsection{A covering-radius bound}\label{sec:covering-radius}
For a Euclidean lattice $\mathcal Y$ of rank $j\ge1$ let $m^*(\mathcal Y)$
be the smallest squared length of a nonzero vector of its dual. Then
\begin{equation}\label{eq:covering-radius-dual}
  R(\mathcal Y)^2\le\frac{T_j}{m^*(\mathcal Y)},\qquad T_0=0,\quad
  T_j=\tfrac14+\tfrac43T_{j-1}=\tfrac34\bigl((4/3)^j-1\bigr).
\end{equation}
Indeed, choose a shortest dual vector $\alpha$; it is primitive. Put
$\mathcal H=\alpha^\perp$. Since $\mathcal Y/(\mathcal Y\cap\mathcal H)$ is
free of rank one, the dual of $\mathcal Y\cap\mathcal H$ is the projection
of $\mathcal Y^*$ to $\mathcal H$. Lift a nonzero projected vector and
subtract a multiple of $\alpha$ so that its component along $\alpha$ has
length at most $\|\alpha\|/2$; minimality of $\alpha$ makes its projected
squared length at least $\frac34m^*(\mathcal Y)$. Given a point, first
round its $\alpha$-coordinate to an integer, with error orthogonal to
$\mathcal H$ of length at most $1/(2\sqrt{m^*(\mathcal Y)})$, and then round
inside $\mathcal H$ using $\mathcal Y\cap\mathcal H$. Induction on $j$
gives~\eqref{eq:covering-radius-dual}.

\subsection{Fixed translations on the same line}
\label{sec:fixed-translations}
To average over translations in the fixed directions we must compare a
translated metric with a metric on the \emph{same} line $L_0$. Let $z$ be
a torus point with tropical coordinate $\zeta$, and keep the ratio line
$P_z=\tau_z^*L_0\otimes L_0^{-1}$.

\emph{An integral model of the ratio line.} Torus translation fixes the
good base, so the Raynaud pullback of $P_z^2$ has the ratio trivialization
$e_{P,2}$ of two copies of the same good line. Its canonical potential, in
valuation units, is
\[
  2q(u+\zeta)-2q(u)=2B(\zeta,u)+2q(\zeta).
\]
The torus--period commutation formula
\citep[proof of III.4.5, p.~65]{FC90} gives its period multiplier
$\chi^{2\lambda_0(y)}(z)$. Choose an integer $t_z\ge1$ such that
$m_z=2t_zB(\zeta,-)\in X'$ and $c_z=2t_zq(\zeta)\in\Z$, and use, in integral
local trivializations of the torus torsor, the fractional frames
\[
  \pi'^{-c_z}\chi^{-m_z}e_{P,2}^{\,t_z}.
\]
The characters are local semi-invariants which keep the transition units
of the associated degree-zero character line. Under a period $y$, the
multiplier of $e_{P,2}^{t_z}$ and the character correction have valuations
$2t_zB(\zeta,y)$ and $-\langle m_z,y\rangle$, whose sum is zero. Their
ratio is the Poincaré isomorphism of the good coefficient lines; it has no
horizontal divisor and order zero along the integral special fibre of the
normal good model, so it and its inverse are integral. The residual unit
maps satisfy the cocycle inherited from the original ratio action.

Descend this invertible sheaf on the finite thickenings of a projective
period quotient from Section~\ref{sec:local-models}; coherent formal
existence on that proper model algebraizes it, and the tensor
compatibility of the degeneration construction
\citep[III.6, p.~72, and III.7.2]{FC90} identifies its generic line with
$P_z^{2t_z}$. To compare with a translated nef model, pull both lines back
to the normalization of the closure of their generic graph in the product
of the two projective models.

\emph{Vertical numerical triviality.} On every normalized special
component the ratio line has an affine toric support function, hence no
slope jumps, and a degree-zero good character twist. Over the finite
residue field, multiplication by an integer killing the finitely many
classes of a character basis splits the special torus torsor and
trivializes the twists; after this finite surjective pullback the line has
degree zero on every curve, and by the degree formula it did before. The
special components of the period cover map finitely onto the quotient
components, because no nonzero period fixes a tropical vertex; so the
degrees remain zero on the quotient and on the common proper model. The
ratio line and its inverse are therefore vertically numerically trivial.

\emph{Transport.} Tensoring the translated nef line with this inverse keeps
it nef. If $\beta_\can$ is the canonical weight, the resulting weight on
$L_0$ is
\[
  \tau_z^*(\beta_\can+g)-(\tau_z^*\beta_\can-\beta_\can)=\beta_\can+g\circ\tau_z .
\]
The constant $q(\zeta)$ is kept throughout. The possibly unbounded $t_z$
only clears model powers, and roots restore this weight with no further
scaling. Thus: \emph{if $g$ is an admissible weight on $L_0$, so is
$g\circ\tau_z$.}

\subsection{Averaging over fixed translations}\label{sec:moving-average}
Let $\Gamma=pX_0^*$, a lattice in the fixed block of the tropical space,
and average the translated weights $(g_0+\psi)\circ\tau_z$ over
representatives of $\Gamma/(\Gamma\cap Y_0)$ (no averaging if $d=0$). The
translations have $\sigma$-fixed lifts: if $F''=(F')^{\langle\sigma\rangle}$
with uniformizer $\pi''$, then $\ord_{\pi'}\pi''=p$, and for
$\lambda\in X_0^*$ the $\sigma$-fixed torus point $\lambda(\pi'')$ has
tropical coordinate $p\lambda$. These translations preserve the set of
$\sigma$-fixed points, on which $\psi$ vanishes, and do not change $u_1$.

The average $\overline\rho_0$ of the translates of $\rho_0$ is
$\Gamma$-periodic, and $q_0+\overline\rho_0$ is convex. When $d>0$, for
$0\ne\alpha\in X_0$ the inclusions $\nu B_0^{-1}(X_0)\subset Y_0\subset
X_0^*$ make $\nu B_0^{-1}(\alpha,\alpha)$ a positive integer. So the dual
$\Gamma^*=p^{-1}X_0$ has $m^*(\Gamma)\ge1/(p^2\nu)$,
and~\eqref{eq:covering-radius-dual} gives $R(\Gamma)^2\le p^2\nu T_d$.

A periodic function $\varrho$ with $q_0+\varrho$ convex has oscillation at
most half the squared covering radius. Indeed, at a maximum $u_{\max}$ of
$\varrho$ the convex function $q_0+\varrho$ lies below
$q_0-q_0(u_{\max})+(q_0+\varrho)(u_{\max})$, so it is differentiable there
with gradient $\nabla q_0(u_{\max})$, and convexity gives
$\varrho(u)\ge\max\varrho-\frac12B_0(u-u_{\max},u-u_{\max})$; now translate
$u_{\max}$ by a period to within the covering radius of $u$. Therefore
\[
  \osc(\overline\rho_0)\le F_{d,p,\nu}:=\tfrac12p^2\nu T_d,\qquad
  F_{0,p,1}=0 .
\]

\emph{The averaged bump.} Put $E_0=\max(\rho_1+\overline\rho_0)/e$, subtract
it from the average of $g_0+\psi$, and take the maximum with $0$:
\[
  f_0=\max\bigl\{0,\ \overline{g_0+\psi}-E_0\bigr\}.
\]
By Section~\ref{sec:fixed-translations} and the maximum construction,
$f_0$ is an admissible bump. It vanishes at every $\sigma$-fixed point
over $F'V$: there $\psi=0$ on all translates, and by~\eqref{eq:g0-bound}
the average of $g_0$ is at most $(\rho_1+\overline\rho_0)/e\le E_0$. At a
generic-good Gauss point, equality in~\eqref{eq:g0-bound},
$\osc(\rho_1)\le R_1^2$ and~\eqref{eq:moving-psi} give
\[
  f_0(\xi_u)\ge\frac\dep{8e}-\frac{\tfrac94R_1^2+F_{d,p,\nu}}e,
  \qquad\text{hence}\qquad
  J_{L_0}(f_0)\ge\frac\dep{16e}-\frac{\tfrac98R_1^2+\tfrac12F_{d,p,\nu}}e .
\]

\subsection{The moved directions and the final bump}
\label{sec:moving-cosine}
Put $V_1=Y_1\otimes\R$. The splitting of $Y'$ and the trivial action on
$Y_0$ give $(\sigma^*-1)(Y')^*=(\sigma^*-1)Y_1^*\subset V_1^*$. Define
\[
  W_\sigma=\max\bigl\{|\chi|_{B}^{-2}:\ 0\ne\chi\in(\sigma^*-1)(Y')^*\bigr\};
\]
it involves only the moving block $B_1$. Let $m^*_1=m^*(Y_1)$. The moving
block has no invariant vector, so a shortest dual vector of $Y_1$ has a
nonzero image under $\sigma^*-1$, of squared length at most $4m^*_1$; thus
$W_\sigma\ge1/(4m^*_1)$ and~\eqref{eq:covering-radius-dual} gives
$R_1^2\le4T_mW_\sigma$. The Minkowski estimate of
Section~\ref{sec:tame-metric} gives $m^*_1\le m(\det B_1)^{-1/m}\le m$,
since the integral form $B_1$ has determinant at least one; hence
$W_\sigma\ge1/(4m)$ and
\[
  J_{L_0}(f_0)\ge\frac\dep{16e}-\frac{C\,W_\sigma}e,\qquad
  C=C_{m,d,p,\nu}=\max\bigl\{1,\tfrac92T_m+2mF_{d,p,\nu}\bigr\}.
\]

Choose $\chi$ attaining $W_\sigma$ and let $f_{\rm tor}=f_\chi$ be the cosine
of Lemma~\ref{lem:toric-cosine} on $(A_0,L_0)$, so
$J_{L_0}(f_{\rm tor})=W_\sigma/(128e)$. Write $\chi=(\sigma^*-1)\eta$ with
$\eta\in(Y')^*$. On a $\sigma$-fixed tropical class, $(\sigma-1)u\in Y'$, so
$\chi(u)=\eta((\sigma-1)u)\in\Z$ and $f_{\rm tor}$ vanishes; in particular
it vanishes at all $\sigma$-fixed points over $F'V$. Both $f_0$ and
$f_{\rm tor}$ are admissible on the same line $L_0$, so by the maximum
construction $f_*=\max\{f_0,f_{\rm tor}\}$ is admissible, and positivity of
the canonical measure gives, with no case split on the depth,
\[
  J_{L_0}(f_*)\ge\frac1e\max\Bigl\{\frac{W_\sigma}{128},\
  \frac\dep{16}-CW_\sigma\Bigr\}\ge\frac\dep{16(128C+1)e},
\]
the last step by taking the weighted average with weights $128C$ and $1$.

\emph{Return to $A$.} Pull $f_*$ back by $U$ and divide by $p^4$. Cubical
multiplication gives $U^*L_0=(\Psi U)^*\mathcal L=[p^2]^*\mathcal L
\simeq\mathcal L^{p^4}$ isometrically for canonical metrics, pullback by
a finite morphism preserves admissibility, and the projection formula for
canonical measures gives
\[
  J_v(U^*f_*/p^4)=J_{L_0}(f_*)/p^4\ge\frac\dep{16(128C+1)p^4e}.
\]
Since $U$ is $\sigma$-equivariant, it maps every testing point of $A$
(lifted to $F'V$, where it is fixed by $\sigma\in\Gal(F'V/V)$) to a
$\sigma$-fixed point; so $U^*f_*$ vanishes on $\mathcal T_v$. Average over
$\Gal(F'/F)$ and descend. By~\eqref{eq:nu-volume} the constant depends only
on $n$, $p$ and $D$, not on the fixed period widths or on the depth. The
auxiliary power $a=4$ is fixed; the model powers used for the ratio lines
are removed by roots and do not change the mean.

\subsection{Faithful inertia and the proof of
Proposition~\ref{prop:local-bumps}}\label{sec:local-assembly}
\emph{Faithfulness.} Let $v$ be nongood. The Tate module $V_{\ell}(H)$ of
$H_{F'}$ has the Raynaud filtration with graded pieces
$X^*\otimes\Q_\ell(1)$, $V_\ell(\mathcal B)$ and $Y\otimes\Q_\ell$, and
inertia of $F'$ acts trivially on them. The image of the wild inertia of
$K_v$ on $V_\ell(H)$ is a pro-$p$ subgroup of an $\ell$-adic group, hence
finite, and reduction modulo $\ell$ is injective on it because its kernel
is pro-$\ell$. So the wild part of the inertia of $L_w/K_v$ acts faithfully
on $V_\ell(A_*)$, and hence on $V_\ell(H)\simeq V_\ell(A_*)^r$ for every
nonzero current $H$; the roots of unity in $L$ add no ramification.

At a place of $\mathcal W$, suppose the last nontrivial lower ramification
group $G_{v,b_v}$ has a nontrivial kernel $D_\sigma$ on $Y$. Then $D_\sigma$
fixes $X$, and it acts nontrivially on the good special fibre: otherwise
a lift of an element of $D_\sigma$ to wild inertia acts trivially on every
graded piece, hence is a unipotent element of finite order in
characteristic zero, hence trivial on $V_\ell(H)$, contradicting
faithfulness. So Section~\ref{sec:period-fixed-metric} applies at depth
$\dep_v=b_v+1$. Otherwise $G_{v,b_v}$ acts faithfully on $Y$; choose
$\sigma$ of order $p$ in it and apply Sections~\ref{sec:moving-split}--
\ref{sec:moving-cosine}. At a place of $P_0$ we have $Y=0$: if $L_w/K_v$
is wild, apply Section~\ref{sec:period-fixed-metric} with
$D_\sigma=G_{v,b_v}$, which acts nontrivially on the good special fibre by
the same argument; if it is tame, use $D_\sigma=G_{v,0}$ and $\dep_v=1$,
which acts nontrivially by the argument at the end of
Section~\ref{sec:period-fixed-metric} (an element acting trivially there
acts trivially on $V_\ell(H)$, hence on $A[\ell]$, hence is trivial in
$\Gal(L/K)$). No redundant ramification of the cover is charged.

\emph{Constants.} Define
\[
  c_{n,p}(D)=\min\Bigl\{\frac1{36},\ \min_{m,d,\nu}
  \frac1{16(128\,C_{m,d,p,\nu}+1)p^4}\Bigr\},
\]
the inner minimum over $1\le m\le n$, $0\le d\le n-1$ and
$1\le\nu\le p^{3n}6^nD$, and
\[
  j_{n,p}(D)=\min\Bigl\{\frac1{128\,n},\ c_{n,p}(D)\Bigr\}>0 .
\]

\begin{proof}[Proof of Proposition~\ref{prop:local-bumps}]
  At good places take $f_v=0$. At $v\in T_0$,
  Section~\ref{sec:tame-metric} gives $(\deg v)J_v(f_v)\ge w_v/(128nx_v)$.
  At $v\in\mathcal W\cup P_0$, the case analysis above and
  Sections~\ref{sec:period-fixed-metric} and~\ref{sec:moving-cosine} give
  $J_v(f_v)\ge c_{n,p}(D)\dep_v/e_v$, i.e.\ $(\deg v)J_v(f_v)\ge
  c_{n,p}(D)w_v=c_{n,p}(D)w_v/x_v$. All bumps are admissible, nonnegative
  and vanish on $\mathcal T_v$. Summing over $v$ gives~\eqref{eq:local-means}.
\end{proof}

%% file: abelian-ubc/multiplicity.tex
\section{Uniform multiplicity}\label{sec:multiplicity}

We now turn the local bumps of Proposition~\ref{prop:local-bumps} into a
single section that vanishes to high order at every rational torsion
point of a current subvariety. The mechanism is the classical one: perturb
the canonical adelic metric by a small multiple of the bumps, centred so
that the canonical part contributes nothing; the perturbed line has
positive top self-intersection, hence many small sections; and at a
rational torsion point the bumps vanish, so a small section is
\emph{very} small there, which forces its first nonzero jet to have high
order. The cancellation inequality~\eqref{eq:cancellation} makes the ratio
between degree and order uniform.

Throughout, $A$ is a $K$-simple $g$-dimensional abelian variety with
$A_{\overline K}$ not isogenous to a constant abelian variety, and $Z$,
$\mathcal L_Z$, $b_Z$ are as in Section~\ref{sec:normalized-ambient}.

\begin{theorem}[Uniform multiplicity]\label{thm:multiplicity}
  For every integer $D\ge1$ there is $R_{g,p}(D)>0$, depending only on
  $g$, $p$ and $D$, with the following property. If $H\subset Z$ is a
  positive-dimensional abelian $K$-subvariety with $b_Z(H)\le D$, there
  are integers $s,t\ge1$ and a nonzero section
  $\sigma\in H^0(H,\mathcal L_H^s)$ such that
  \[
    \ord_x(\sigma)\ge t\quad\text{for every }x\in H(K)_\tor,\qquad
    \frac{s+1}t\le R_{g,p}(D).
  \]
  One may take $R_{g,p}(D)=16G\Lambda_{g,p}(D)$, with
  $\Lambda_{g,p}(D)$ as in~\eqref{eq:slope-mean-ratio}. Neither $s$ nor
  $\sigma$ depends on a chosen torsion point.
\end{theorem}

Sections~\ref{sec:model-jet-proof}--\ref{sec:global-approximation}
supply the two technical inputs: integral jets on the full Néron model,
and existence of small sections for limits of relatively nef metrics.
Section~\ref{sec:global-calculation} carries out the global calculation.

\subsection{A model norm on every component}\label{sec:model-jet-proof}
Fix $H$ as in Theorem~\ref{thm:multiplicity}, let $\mathcal H\to\mathbb
P^1_{\F_p}$ be its full original Néron model and $\mathcal H^0$ its
identity component, and write $\mathcal L=\mathcal L_H$.

\begin{lemma}[Full-model norms and jets]\label{lem:full-model-jets}
  Choose an integer $c\ge1$ killing the geometric component groups of
  $\mathcal H$ at all bad places. Then $\mathcal L^{c^2}$ has a rigidified
  cubical extension $\mathcal M$ on $\mathcal H$, chosen independently of
  any marked point, with the following properties.
  \begin{enumerate}[label=(\roman*)]
  \item At every place $v$, the model norm of $\mathcal M$ agrees with the
    canonical norm at all testing points.
  \item Let $\sigma$ be a nonzero section of $\mathcal L^s$ with $c^2\mid s$,
    and let $x\in\mathcal T_v$. The first nonzero full jet of $\sigma$ at
    $x$, of order $r_x$, is an element of
    $x^*\mathcal M^{s/c^2}\otimes\Sym^{r_x}E_\HN(H)$ over the integral
    points, and its norm is at most
    $\sup_{y\in\mathcal T_v}\|\sigma(y)\|_{v,\can}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \emph{The cubical extension.} On the smooth identity model
  $\mathcal H^0$, close a divisor of $\mathcal L$ on the generic fibre and
  rigidify along the zero section. Regularity makes the closure Cartier.
  The ratio of two such extensions has a vertical divisor, a combination
  of the integral fibres of $\mathcal H^0$, and rigidification forces
  every coefficient to vanish. The same argument for the second and
  third powers extends the symmetry and the cube identity
  \citep[II.1.1, pp.~40--42]{MB85}. Since $[c]$ maps $\mathcal H$ into
  $\mathcal H^0$, pulling back by $[c]$ gives a cubical $\mathcal M$ with
  generic fibre $[c]^*\mathcal L=\mathcal L^{c^2}$.

  \emph{(i)} By the Néron property, testing points are exactly the
  integral points $\mathcal H(\OO_V)$. A finite framed affine cover has
  compact formal generic fibres, so the logarithm of the ratio between
  model and canonical norms is bounded on all integral points.
  Multiplication by an auxiliary integer $b\ge2$ prime to $p$ preserves the
  integral points and, by the cube structure, multiplies this logarithmic
  ratio by $b^2$; iterating forces it to vanish.

  \emph{(ii)} Regard $\sigma$ as a generic section of $\mathcal M^{s/c^2}$,
  and let $d$ be its minimal vertical order at $v$. Normality makes
  $\pi_v^{-d}\sigma$ integral, and its reduction is nonzero on an open
  subset of some special component. A point of that open subset over a
  finite residue extension lifts, by smoothness, to an integral point over
  an unramified extension, so
  \[
    \sup_{V/K_v\text{ finite unramified}}\ \sup_{y\in\mathcal H(\OO_V)}
    \|\sigma(y)\|=|\pi_v|^d .
  \]
  Jets of order below $r_x$ that vanish generically vanish integrally,
  because the quotients by powers of the ideal of the section $x$ are
  locally free over the discrete valuation ring. Hence the first nonzero
  jet of the integral section $\pi_v^{-d}\sigma$ is integral, and the jet
  of $\sigma$ has norm at most $|\pi_v|^d$. Translation by the integral
  section $x$ identifies its cotangent lattice with $E_\HN(H)$ on every
  component, and the associated graded ring of the smooth model is the
  full symmetric algebra in all degrees and characteristics. So the jet
  lies in $x^*\mathcal M^{s/c^2}\otimes\Sym^{r_x}E_\HN(H)$, without
  factorial denominators. By (i), $|\pi_v|^d$ is the testing supremum of
  the canonical norm.
\end{proof}

\subsection{Positive intersection supplies small sections}
\label{sec:small-section-proof}
Let $\pi:\mathcal X\to\mathbb P^1_{\F_p}$ be a normal flat projective model
of relative dimension $n$, and let $\mathcal M'$ be a relatively nef line
bundle with ample generic fibre. Then, for a suitable fixed integer
$a>0$,
\begin{equation}\label{eq:relative-nef-sections}
  \liminf_{\substack{s\to\infty\\ a\mid s}}
  \frac{(n+1)!\,h^0(\mathcal X,\mathcal M'^s)}{s^{n+1}}\ge\mathcal M'^{\,n+1}.
\end{equation}
The cofinal statement is all that is needed.

\begin{proof}
  On a normalized common graph, compare a generic projective embedding
  with a multiple $a\mathcal M'$; their difference is vertical. Add a
  sufficiently positive effective divisor $D_0$ of the base so that
  $\mathcal A=a\mathcal M'+\pi^*D_0$ is nef: vertical curves are handled
  by relative nefness, and horizontal curves have nonnegative degree on
  the ample embedding plus the resulting effective vertical divisor. For a
  nef line on a projective scheme, ample perturbation and the Hilbert
  polynomial show that $h^0$ grows like its top self-intersection divided
  by $(n+1)!$. The same argument bounds $h^0$ on the possibly nonreduced
  divisor $\pi^*D_0$ by its leading intersection, with scheme
  multiplicities. Filtering $s\pi^*D_0$ by its $s$ successive copies, and
  using that base lines restrict trivially to the finite scheme $D_0$,
  \[
    h^0(\mathcal X,(a\mathcal M')^s)\ge h^0(\mathcal X,\mathcal A^s)
    -s\,h^0\bigl(\pi^*D_0,(a\mathcal M')^s|_{\pi^*D_0}\bigr).
  \]
  The leading subtracted term is $s^{n+1}\deg D_0\,(a\mathcal M'_\eta)^n/n!$,
  which cancels exactly the base-twist term in $\mathcal A^{n+1}$ because
  $(\pi^*D_0)^2=0$. Dividing by $a^{n+1}$ gives~\eqref{eq:relative-nef-sections}.
  Birational pullback to the normal model preserves sections and the top
  intersection.
\end{proof}

\emph{Small sections for limit metrics.} Let a continuous adelic metric on
$\mathcal L$ be a uniform limit of relatively nef projective rational
model metrics, and suppose its top self-intersection is positive. Choose a
sufficiently close model approximation, and enlarge its norms by positive
rational constants exceeding the approximation errors at the finitely many
places where it differs from the canonical good-reduction model. This base
twist preserves relative nefness and keeps the top intersection positive.
By~\eqref{eq:relative-nef-sections} a model-integral nonzero global
section exists for every sufficiently large divisible power, and it has
sup norm at most $1$ for the exact metric at every place. The denominators
and the first admissible power need not be bounded.

\subsection{Global approximations}\label{sec:global-approximation}
\emph{Ample approximation of a nef model.} A relatively nef projective
model line $M'$ can be approximated by relatively ample models on the same
generic line. Choose a relatively ample $H_0$ and an integer $a$ such that
$M'^a_\eta\otimes H_{0,\eta}^{-1}$ is generated; clear the denominators of
generating sections, so that their vertical base ideal contains $\pi^{c'}$,
and blow it up, with exceptional divisor $E'$. The graph embedding of the
linear system makes $H'=\beta^*M'^a(-E')$ relatively ample, and
$0\le E'\le c'\mathcal X_s$. So $\beta^*M'^kH'$ is relatively ample and its
normalized metric differs from that of $M'$ by at most $c'/(k+a)$, after
including the original line denominator. This tends to zero uniformly,
without assuming that $M'$ is semiample.

\emph{Patching local models.} To combine finitely many relatively ample
completed local models, choose a common power whose complete section
systems embed all of them and the reference model away from those places.
Put $V_s=H^0(H,\mathcal L^s)$ and let $E_0$ be the reference bundle of
complete sections on $\mathbb P^1$. A local complete-section lattice
$\Lambda_v\subset V_s\otimes K_v$ lies between $\pi_v^{c_v}E_0$ and
$\pi_v^{-c_v}E_0$; its image in this finite-length quotient descends to
$\OO_{\mathbb P^1,v}$, because finite jet rings equal those of the
completion. Taking inverse images of these finitely many submodules in
$E_0(\sum c_vv)$ gives a vector bundle $E$ with exactly the prescribed
completed lattices and equal to $E_0$ elsewhere. The generic complete
embedding has a flat projective closure in $\mathbb P(E)$ (quotient-line
convention), with relatively ample $\OO(1)$. After completion this is the
prescribed local model: a flat closed model in projective space is the
contraction of its generic ideal, that is, its ideal is saturated with
respect to the uniformizer, so the flat closure is unique. Normalization
is finite, does not change these metrics and preserves nefness. Common
normalized graphs give simultaneous approximations for finitely many
families of metrics. The jet norms of Lemma~\ref{lem:full-model-jets} are
always computed on the original full Néron model.

\subsection{The global calculation}\label{sec:global-calculation}
Let $H\subset Z$ be positive-dimensional with $b_Z(H)\le D$, of dimension
$n$, and let $f_v$ be the bumps of Proposition~\ref{prop:local-bumps},
with half-means $J_v=J_v(f_v)$ and $J(H)=\sum_v(\deg v)J_v$.

\emph{The slope-to-mean ratio.} Combining~\eqref{eq:cancellation},
Lemma~\ref{lem:cotangent-slope} and~\eqref{eq:local-means}, and taking a
maximum over $1\le n\le G$, gives
\begin{equation}\label{eq:slope-mean-ratio}
  \frac{\mu_{\max}(E_\HN(H))}{J(H)}\le\Lambda_{g,p}(D):=
  \max_{1\le n\le G}\frac{8(4n+1)\,\alpha(\kappa_{n,p}\alpha+1)}
  {j_{n,p}(D)} .
\end{equation}
Height, bad support, depth, fixed period widths and the order of any
torsion point do not enter this constant. Note that $J(H)\ge
j_{n,p}(D)I_H>0$ by~\eqref{eq:local-means} and
Proposition~\ref{prop:cancellation}.

\emph{The centred metric.} Fix $\epsilon=1/(8G)$ for the whole descent,
put $v_{\mathcal L}=(\mathcal L^n)$, and use at each place the norms
\[
  \|\cdot\|_{v,\epsilon}=\exp\bigl[-\epsilon(f_v-J_v)\bigr]\,
  \|\cdot\|_{v,\can}.
\]
Call the resulting adelic line $\overline{\mathcal L}_\epsilon$. Its weight
$\epsilon f_v$ (up to the constant $-\epsilon J_v$) is a convex combination
of the canonical weight and the admissible weight $f_v$, so
$\overline{\mathcal L}_\epsilon$ is a uniform limit of relatively nef
models, and its curvature is
$c_1(\overline{\mathcal L}_{v,\epsilon})=(1-\epsilon)c_1(\overline{\mathcal
L}_{v,\can})+\epsilon c_1(\overline{\mathcal L}_{v,f})$. Hence each mixed
measure $c_1(\overline{\mathcal L}_{v,\epsilon})^jc_1(\overline{\mathcal
L}_{v,\can})^{n-j}$ is positive and dominates $(1-\epsilon)^j$ times the
canonical measure. Since $f_v\ge0$,
\[
  \int(f_v-J_v)\,c_1(\overline{\mathcal L}_{v,\epsilon})^j
  c_1(\overline{\mathcal L}_{v,\can})^{n-j}
  \ge\bigl[2(1-\epsilon)^j-1\bigr]J_vv_{\mathcal L}
  \ge\tfrac34J_vv_{\mathcal L}\qquad(0\le j\le n\le G),
\]
using $(1-\epsilon)^j\ge1-j/(8G)\ge\frac78$. The canonical top
intersection is zero: multiplication by an integer $b\ge2$ has degree
$b^{2n}$ but multiplies the $(n+1)$-fold intersection of the canonical
line by $b^{2n+2}$. Telescoping the metric-change formula therefore gives
\begin{equation}\label{eq:intersection}
  \overline{\mathcal L}_\epsilon^{\,n+1}\ge\tfrac34(n+1)\,\epsilon\,
  v_{\mathcal L}\,J(H)>0 .
\end{equation}
This uses only relative semipositivity and the section-existence
statement of Section~\ref{sec:small-section-proof}; no unqualified
equality between volume and top intersection is asserted.

\emph{Evaluation lines.} Let $c$ and $\mathcal M$ be as in
Lemma~\ref{lem:full-model-jets}. For a rational torsion point $x\in H(K)$
of order $N$ put $F_x=x^*\mathcal M$, a line bundle on $\mathbb P^1$. The
cubical structure gives
\[
  F_x^{N^2}\simeq([N]x)^*\mathcal M=0^*\mathcal M\simeq\OO,\qquad
  \deg F_x=0 .
\]
This uses multiplication, not division, and holds also when $p\mid N$.

\begin{proof}[Proof of Theorem~\ref{thm:multiplicity}]
  By~\eqref{eq:intersection} and Section~\ref{sec:small-section-proof},
  for every sufficiently large $s$ divisible by $c^2$ and by the fixed
  model denominators there is a nonzero $\sigma\in H^0(H,\mathcal L^s)$
  with $\|\sigma\|_{v,\epsilon}\le1$ everywhere at every place. The choice
  of $s$ and $\sigma$ involves no torsion point.

  Let $x\in H(K)_\tor$ and let $r_x$ be the order of the first nonzero
  full jet $j_x$ of $\sigma$ at $x$. At every place $x$ is a testing
  point, and the bumps vanish on all testing points, so for $y\in\mathcal
  T_v$
  \[
    \|\sigma(y)\|_{v,\can}=e^{-s\epsilon J_v}\|\sigma(y)\|_{v,\epsilon}
    \le e^{-s\epsilon J_v}.
  \]
  By Lemma~\ref{lem:full-model-jets}(ii), $\log\|j_x\|_v\le-s\epsilon J_v$
  in the integral structure of
  $\mathcal E_x=F_x^{s/c^2}\otimes\Sym^{r_x}E_\HN(H)$. So $j_x$ generates a
  saturated line subbundle of $\mathcal E_x$ on $\mathbb P^1$ of degree at
  least $\sum_v(\deg v)s\epsilon J_v=s\epsilon J(H)$. Every vector bundle on
  $\mathbb P^1$ splits into line bundles, and $\deg F_x=0$, so
  \[
    s\epsilon J(H)\le\mu_{\max}(\mathcal E_x)=r_x\,\mu_{\max}(E_\HN(H)).
  \]
  This is a statement about full ideal-power jets,
  $\mathcal I^r/\mathcal I^{r+1}=\Sym^r(\mathcal I/\mathcal I^2)$, not about
  ordinary derivatives with factorial denominators. The zero point is a
  rational torsion point and $s\epsilon J(H)>0$, so
  $\mu_{\max}(E_\HN(H))>0$, and~\eqref{eq:slope-mean-ratio} gives
  \[
    r_x\ge\frac{s\epsilon J(H)}{\mu_{\max}(E_\HN(H))}\ge
    \frac s{8G\Lambda_{g,p}(D)}\qquad\text{for every }x\in H(K)_\tor .
  \]
  Put $t=\lfloor s/(8G\Lambda_{g,p}(D))\rfloor$. For all sufficiently large
  admissible $s$ we have $t\ge1$ and $(s+1)/t\le16G\Lambda_{g,p}(D)$, and
  $\ord_x(\sigma)=r_x\ge t$ for all $x\in H(K)_\tor$.
\end{proof}

\begin{remark}\label{rem:cyclic-orbit}
  In particular the section vanishes to order at least $t$ at every point
  of $\langle Q\rangle$ for any $Q\in H(K)_\tor$. The cyclic subgroup
  consists of distinct rational points even when $p$ divides the order of
  $Q$; neither an étale division scheme nor injectivity of reduction is
  used.
\end{remark}

%% file: abelian-ubc/sections.tex
\section{Sections and strict dimension descent}\label{sec:sections}

Theorem~\ref{thm:multiplicity} gives, on a current $H\subset Z$, a section
that vanishes to order at least $t$ at every rational torsion point, with
$(s+1)/t$ bounded. This section shows that a bounded multiple of any
rational torsion point then lies on a strictly smaller abelian
$K$-subvariety of bounded degree. There are three steps:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Covering} (Lemma~\ref{lem:covering}): the points of high
  multiplicity lie on a proper closed subset of bounded total degree.
\item \emph{Geometric capture} (Proposition~\ref{prop:geometric-capture}):
  a proper closed subset of bounded degree containing a cyclic group
  forces a bounded multiple of its generator into a proper geometric
  abelian subvariety of bounded degree.
\item \emph{Rational core} (Proposition~\ref{prop:rational-core}): a
  geometric abelian subvariety can be replaced by an abelian
  $K$-subvariety, at the cost of a bounded multiplier and degree.
\end{enumerate}
For the classical subgroup obstruction coming from multiplicity, compare
\citet[pp.~217--218, Theorem~1]{Nak07}. That theorem is stated over
$\mathbb C$; the proof below uses full principal parts and ideal powers in
arbitrary characteristic instead of its characteristic-zero statement.

\subsection{Degrees and a mixed Bézout inequality}\label{sec:bezout}
In Sections~\ref{sec:bezout}--\ref{sec:geometric-capture} let $k$ be an
algebraically closed field, $\mathsf A/k$ an abelian variety of dimension
$n\ge1$, and $L$ a symmetric very ample line bundle on $\mathsf A$. Closed
subsets are given their reduced structure. For an irreducible closed
$V\subset\mathsf A$ put $\deg_LV=(L^{\dim V}\cdot V)$, and for a closed
subset $X$ let $\gamma(X)$ be the sum of $\deg_L$ over all irreducible
components of $X$, of whatever dimensions. Thus $(L^n)=\deg_L\mathsf A$.

\begin{lemma}[Mixed Bézout]\label{lem:mixed-bezout}
  For closed subsets $X,Y\subset\mathsf A$,
  $\gamma(X\cap Y)\le4^n\gamma(X)\gamma(Y)$.
\end{lemma}

\begin{proof}
  Embed $X\times Y$ by the Segre embedding. The product of components of
  dimensions $r,s$ has degree $\binom{r+s}r\deg_LX_i\deg_LY_j\le
  4^n\deg_LX_i\deg_LY_j$. The diagonal is cut out by the linear equations
  $z_{ij}=z_{ji}$ in Segre coordinates. A hyperplane section does not
  increase the sum of the degrees of reduced components: keep the
  components contained in the hyperplane, and use the usual effective
  hyperplane section on the others. Iterate. On the diagonal the Segre
  line restricts to $L^2$, whose degree on a component of dimension $u$ is
  $2^u$ times its $L$-degree; discarding this factor gives the claim.
\end{proof}

\subsection{Bounded-degree covering}\label{sec:covering}

\begin{lemma}[Bounded-degree covering]\label{lem:covering}
  Let $0\ne\sigma\in H^0(\mathsf A,L^s)$ with $s\ge1$, and let $t\ge1$.
  There is a proper closed subset $X\subsetneq\mathsf A$ containing every
  closed point $x$ with $\ord_x(\sigma)\ge t$, such that
  \begin{equation}\label{eq:fat-degree}
    \gamma(X)\le n\,(L^n)\sum_{c=1}^nc!\Bigl(\frac{2(n+1)(s+1)}t\Bigr)^c .
  \end{equation}
\end{lemma}

For $u\ge1$ let $Y_u$ be the set of closed points $x$ with
$\ord_x(\sigma)\ge u$. The proof has four steps: $Y_u$ is the base locus
of an explicit linear system in $L^{s+1}$; the members of that system
vanish to controlled order along subvarieties on which $\sigma$ vanishes to
higher order; a weighted Bézout inequality bounds base components at
which every member vanishes to high order; and a pigeonhole argument on
the chain $Y_q\supset Y_{2q}\supset\cdots$ produces $X$.

\begin{proof}
  Write $\mathfrak m_\eta$ for the maximal ideal of $\OO_{\mathsf A,\eta}$;
  stalks of powers of $L$ are identified with $\OO_{\mathsf A,\eta}$ by
  local trivializations.

  \emph{Step 1: jet equations.} Let $\mathcal I$ be the ideal of the
  diagonal in $\mathsf A\times\mathsf A$, and
  $P_u=p_{1*}(p_2^*L^s\otimes\OO_{\mathsf A\times\mathsf A}/\mathcal I^u)$
  the bundle of principal parts of order $u-1$, with $P_0=0$. Its fibre at
  $x$ is $L^s_x/\mathfrak m_x^uL^s_x$. Pulling $\sigma$ back along $p_2$ and
  restricting to $V(\mathcal I^u)$ gives $j_u\sigma\in H^0(\mathsf A,P_u)$,
  and $x\in Y_u$ if and only if $j_u\sigma(x)=0$. Since
  $\mathcal I^{u-1}/\mathcal I^u\simeq\Sym^{u-1}\Omega^1_{\mathsf A}$ and
  $\Omega^1_{\mathsf A}\simeq\OO^n$, the bundles
  $E_u=P_u^\vee\otimes L^{s+1}$ sit in exact sequences
  \[
    0\to E_{u-1}\to E_u\to L^{\oplus r_u}\to0,\qquad
    r_u=\rk\Sym^{u-1}\Omega^1_{\mathsf A}.
  \]
  We have $H^i(\mathsf A,L)=0$ for $i>0$: pull back by multiplication by a
  large integer $b$ prime to $p$; since $[b]$ is finite étale of degree
  prime to $p$, the trace splits $\OO\to[b]_*\OO$, so $H^i(L)$ injects
  into $H^i([b]^*L)=H^i(L^{b^2})$, which vanishes for large $b$ by Serre
  vanishing ($L$ is symmetric). By induction on $u$, $H^1(E_{u-1})=0$, so
  global sections of $L^{\oplus r_u}$ lift, and $E_u$ is globally
  generated because $L$ and $E_{u-1}$ are. Let $\Lambda_u\subset
  H^0(\mathsf A,L^{s+1})$ be spanned by the pairings
  $\langle\varphi,j_u\sigma\rangle$, $\varphi\in H^0(E_u)$. Since the values
  $\varphi(x)$ span $E_u(x)$, all pairings vanish at $x$ exactly when
  $j_u\sigma(x)=0$. So $Y_u$ is the base locus of $\Lambda_u$, and
  $Y_u\subset Y_1=\operatorname{Supp}\operatorname{div}(\sigma)\ne\mathsf A$.

  The members of $\Lambda_u$ are differential operators of order at most
  $u-1$ applied to $\sigma$, in the sense of principal parts, and an
  operator of order $k$ maps $J^b$ into $J^{b-k}$ without division by
  $k!$. Explicitly: on an affine open $U=\Spec R$ with $L|_U$ trivial,
  $P_u(U)=(R\otimes_kR)/I^u$ with $R$ acting on the left, $j_u\sigma$ is the
  class of $1\otimes\sigma$, and $f=\langle\varphi,j_u\sigma\rangle$ is
  $\varphi(1\otimes\sigma)$ for a left $R$-linear $\varphi$. Let $J\subset R$
  be an ideal with $\sigma|_U\in J^b$, $b\ge u$. For $g_1,\ldots,g_b\in J$
  write $1\otimes g_i=g_i\otimes1+\delta_i$ with $\delta_i\in I$. Expanding
  $\prod_i(g_i\otimes1+\delta_i)$, terms with at least $u$ factors
  $\delta_i$ lie in $I^u$, and the others are left multiples of products of
  at least $b-u+1$ of the $g_i$. Hence
  \begin{equation}\label{eq:jet-order}
    f|_U\in J^{b-u+1}.
  \end{equation}

  \emph{Step 2: order along a subvariety.} Let $V\subset\mathsf A$ be
  irreducible of dimension $d$, with $\ord_x(\sigma)\ge b$ for all closed
  $x\in V$. We show that $\sigma\in\mathfrak m_{\eta_V}^b$ at the generic
  point $\eta_V$ of $V$. This is the Hasse-derivative argument made
  explicit. Near a smooth closed point of $V$ choose an affine open
  $U=\Spec R$ with $L|_U$ trivial and $x_1,\ldots,x_n\in R$ such that
  $dx_1,\ldots,dx_n$ is a basis of $\Omega^1_U$ and $x_{d+1},\ldots,x_n$
  generate the ideal $J$ of $V\cap U$ (use the conormal sequence of the
  smooth $V$ and shrink $U$). Then $x_{d+1},\ldots,x_n$ is a regular
  sequence along $V\cap U$, so $\operatorname{gr}_JR=(R/J)[T_{d+1},\ldots,
  T_n]$, and $\bigcap_aJ^a=0$ since $R$ is a noetherian domain. Suppose
  $\sigma|_U\in J^a\setminus J^{a+1}$ with $a<b$. Then
  $\sigma|_U=\sum_{|\alpha|=a}c_\alpha x^\alpha+\rho$, with monomials
  $x^\alpha$ in $x_{d+1},\ldots,x_n$, $\rho\in J^{a+1}$, and some
  $c_\alpha\notin J$. Pick a closed $x\in V\cap U$ with $c_\alpha(x)\ne0$.
  The $x_i-x_i(x)$ form a regular system of parameters at $x$, so
  $\operatorname{gr}_{\mathfrak m_x}\OO_{\mathsf A,x}=k[X_1,\ldots,X_n]$;
  as $J\subset\mathfrak m_x$, the class of $\sigma$ in
  $\mathfrak m_x^a/\mathfrak m_x^{a+1}$ is $\sum_\alpha c_\alpha(x)X^\alpha
  \ne0$, contradicting $\ord_x(\sigma)\ge b$. Hence $\sigma|_U\in J^b$, and
  by~\eqref{eq:jet-order} every $f\in\Lambda_u$ with $u\le b$ lies in
  $\mathfrak m_{\eta_V}^{b-u+1}$.

  \emph{Step 3: weighted Bézout.} Let $\Lambda\subset H^0(\mathsf A,
  L^{s+1})$ have base locus $\mathcal B_\Lambda$, let $1\le c\le n$ and
  $m\ge1$, and let $C_1,\ldots,C_r$ be distinct irreducible components of
  $\mathcal B_\Lambda$ of codimension $c$ such that every $f\in\Lambda$ lies
  in $\mathfrak m_{\eta_j}^m$ at the generic point $\eta_j$ of $C_j$. Other
  components of $\mathcal B_\Lambda$ need not have this property. We claim
  \begin{equation}\label{eq:weighted-bezout}
    \sum_{j=1}^r\deg_LC_j\le c!\Bigl(\frac{s+1}m\Bigr)^c(L^n).
  \end{equation}
  Put $Z_0=[\mathsf A]$. Given an effective cycle $Z_{i-1}$ of pure
  dimension $n-i+1$ with no component contained in $\mathcal B_\Lambda$,
  choose $f_i\in\Lambda$ vanishing on no component of $Z_{i-1}$ (possible
  since $k$ is infinite). Then $\operatorname{div}(f_i)\cdot Z_{i-1}$ is
  effective of pure dimension $n-i$ and $L$-degree $(s+1)\deg_LZ_{i-1}$.
  For $i<c$ let $Z_i$ be this cycle with its components contained in
  $\mathcal B_\Lambda$ deleted, and let $Z_c=\operatorname{div}(f_c)\cdot
  Z_{c-1}$. Then $\deg_LZ_c\le(s+1)^c(L^n)$.

  Fix $C=C_j$ with generic point $\eta$. A deleted component lies in
  $\mathcal B_\Lambda$ and has dimension larger than $\dim C$, so it does
  not contain the component $C$ of $\mathcal B_\Lambda$. By induction, the
  components of $Z_i$ containing $C$ are those of $V(f_1,\ldots,f_i)$
  containing $C$, all of codimension $i$, and $f_1,\ldots,f_c$ is a system
  of parameters of the regular local ring $\OO_{\mathsf A,\eta}$. Near
  $\eta$ the cycle $Z_i$ therefore agrees with the proper intersection
  $\operatorname{div}(f_1)\cdots\operatorname{div}(f_i)$, and since the
  $f_i$ form a regular sequence in the Cohen--Macaulay rings
  $\OO_{\mathsf A,W}$, each component $W\supset C$ of $Z_i$ has the usual
  multiplicity $\ell(\OO_{\mathsf A,W}/(f_1,\ldots,f_i))$, where $\ell$ is
  length (iterate the formula
  $\ell(N/fN)=\sum_W\ell(N_W)\,\ell(\OO_{W,W'}/f)$ for a nonzerodivisor $f$
  on a one-dimensional module $N$ over $\OO_{\mathsf A,W'}$). Since
  $(f_1,\ldots,f_c)\subset\mathfrak m_\eta^m$ and $\operatorname{gr}
  \OO_{\mathsf A,\eta}$ is a polynomial ring in $c$ variables, $C$ has
  multiplicity at least $\ell(\OO_{\mathsf A,\eta}/\mathfrak m_\eta^m)=
  \binom{m+c-1}c\ge m^c/c!$ in $Z_c$. Summing over $j$
  gives~\eqref{eq:weighted-bezout}; the components removed at earlier steps
  are accounted for because they never contain a $C_j$.

  \emph{Step 4: covering.} If $t\le n$, take $X=Y_1$: then
  $\gamma(X)\le\deg_L\operatorname{div}(\sigma)=s(L^n)$, which is less than
  the $c=1$ term of~\eqref{eq:fat-degree}. Let $t\ge n+1$ and
  $q=\lfloor t/(n+1)\rfloor$, so $(n+1)q\le t$ and $q\ge t/(2(n+1))$. For a
  closed $x\in Y_t\subset Y_{(n+1)q}$ choose irreducible components $V_i$ of
  $Y_{iq}$ with $x\in V_{n+1}\subset V_n\subset\cdots\subset V_1$. Their
  dimensions lie in $\{0,\ldots,n-1\}$, so $V_{j+1}=V_j$ for some
  $1\le j\le n$. Let $X$ be the union, over $1\le j\le n$, of the
  irreducible components common to $Y_{jq}$ and $Y_{(j+1)q}$. Then
  $Y_t\subset X\subset Y_1$; in particular $X$ is proper.

  Fix $j$ and such a common component $V$, of codimension $c$. It is a
  component of $Y_{jq}$, the base locus of $\Lambda_{jq}$, and
  $\ord_x(\sigma)\ge(j+1)q$ on $V$. By Step~2 with $b=(j+1)q$ and $u=jq$,
  every $f\in\Lambda_{jq}$ lies in $\mathfrak m_{\eta_V}^{q+1}$. By
  \eqref{eq:weighted-bezout} with $m=q+1$, these components have total
  degree at most
  \[
    c!\Bigl(\frac{s+1}{q+1}\Bigr)^c(L^n)\le
    c!\Bigl(\frac{2(n+1)(s+1)}t\Bigr)^c(L^n).
  \]
  Every component of $X$ occurs among them; summing over $1\le c\le n$ and
  $1\le j\le n$ gives~\eqref{eq:fat-degree}.
\end{proof}

\begin{remark}[Comparison with the two source versions]\label{rem:covering-sources}
  The seed manuscript and the author's current manuscript state this
  lemma with the same bound and prove it by the same four steps. The seed
  proves $H^1(L)=0$ by the multiplication-map argument kept above, where
  the current manuscript cites a vanishing theorem; the seed asserts that
  an operator of order $k$ maps $J^b$ into $J^{b-k}$ and that a nonzero
  transverse Hasse coefficient detects low multiplicity, and the current
  manuscript writes out~\eqref{eq:jet-order} and Step~2 explicitly; and the
  current manuscript states the weighted Bézout inequality for a selected
  set of base components and verifies the multiplicities in Step~3, which
  the seed leaves implicit. We use these explicit verifications. The
  statement, the constants and the strategy are unchanged.
\end{remark}

\subsection{Geometric capture}\label{sec:geometric-capture}

\begin{proposition}[Geometric capture]\label{prop:geometric-capture}
  Let $Q\in\mathsf A(k)$ have finite order $N$, put $\Gamma=\langle Q\rangle$,
  and let $X\subsetneq\mathsf A$ be a proper closed subset with
  $\gamma(X)\le\delta$ containing at least $\varepsilon N$ points of $\Gamma$,
  where $\delta\ge1$ and $0<\varepsilon\le1$. Then there are a proper
  abelian subvariety $J\subsetneq\mathsf A$, possibly zero, and an integer
  $1\le a\le\mathsf a(n,\delta,\varepsilon)$ such that $[a]Q\in J$ and
  $\deg_LJ\le\mathsf E(n,\delta,\varepsilon)$, where
  \[
    \gamma_0=\delta,\quad\eta_0=\varepsilon/\delta,\quad
    \gamma_{i+1}=4^n\gamma_i^2,\quad\eta_{i+1}=\frac{\eta_i^2}{2\gamma_{i+1}},
    \qquad
    \mathsf E=(4^n\gamma_{n-1})^{n+1},\quad
    \mathsf a=\Bigl\lceil\frac{2\mathsf E}{\eta_{n-1}^2}\Bigr\rceil .
  \]
\end{proposition}

The idea is to follow an irreducible piece $X_i$ of high density in
$\Gamma$. If many differences of its cyclic points translate $X_i$ off
itself, intersecting with a translate lowers the dimension at a
controlled cost in degree and density. Otherwise many differences lie in
the stabilizer of $X_i$, whose identity component then captures a bounded
multiple of $Q$.

\begin{proof}
  Choose an irreducible component $X_0$ of $X$ containing at least
  $\eta_0N$ points of $\Gamma$; it has degree at most $\gamma_0$ and
  dimension at most $n-1$. Suppose an irreducible $X_i$ has degree at most
  $\gamma_i$ and contains a set $U=X_i\cap\Gamma$ with $|U|\ge\eta_iN$.

  \emph{Difference counting.} Since
  $\sum_{u\in\Gamma}|U\cap(U-u)|=|U|^2\ge\eta_i^2N^2$ and each term is at
  most $N$, at least $\eta_i^2N/2$ differences $u\in\Gamma$ satisfy
  $|U\cap(U-u)|\ge\eta_i^2N/2$.

  \emph{Dimension drop.} Let $S_i$ be the translation stabilizer of $X_i$.
  If one of these differences $u$ is not in $S_i$, then $X_i\cap(X_i-u)$ is
  a proper intersection of two irreducible sets of the same dimension, so
  it has smaller dimension. Translation does not change $L$-degrees, so by
  Lemma~\ref{lem:mixed-bezout} it has total degree at most $\gamma_{i+1}$,
  hence at most $\gamma_{i+1}$ components; one of them contains at least
  $\eta_i^2N/(2\gamma_{i+1})=\eta_{i+1}N$ points of $\Gamma$. Continue with
  that component as $X_{i+1}$.

  \emph{Stabilizer case.} Otherwise all these differences lie in $S_i$, and
  the subgroup $\Gamma\cap S_i$ has at least $\eta_i^2N/2$ elements, i.e.\
  index $e_i\le2/\eta_i^2$ in $\Gamma$. Set-theoretically
  $S_i=\bigcap_{x\in X_i}(X_i-x)$, and at most $n+1$ translates suffice.
  Indeed, start with one translate $X_i-x_0$ (which contains $0$). At each
  step choose a translate that cuts every irreducible component not
  contained in $S_i$: for a point $z$ of such a component outside $S_i$,
  the set of $x\in X_i$ with $z+x\notin X_i$ is a nonempty open subset of
  the irreducible $X_i$, and finitely many such open sets meet. Every such
  component then drops in dimension, so after at most $n+1$ translates none
  remains, and the intersection is $S_i$. By Lemma~\ref{lem:mixed-bezout},
  $\gamma(S_i)\le4^{n\cdot n}\gamma_i^{n+1}\le(4^n\gamma_i)^{n+1}$. Let
  $J=(S_i)^0_\red$, a proper abelian subvariety (as
  $\dim S_i\le\dim X_i<n$). Both $\deg_LJ$ and the number $c_i$ of components
  of $S_i$ are at most $(4^n\gamma_i)^{n+1}$, and $[c_ie_i]Q\in J$.

  \emph{Termination.} There are at most $n-1$ dimension drops before
  reaching a point. If $X_i$ is a point, it contains at most one point of
  $\Gamma$, so $N\le1/\eta_i$, and we take $J=0$ and $a=N$. Since
  $\gamma_i$ increases and $\eta_i$ decreases, $\mathsf E$ and $\mathsf a$
  bound all cases.
\end{proof}

\subsection{The rational core}\label{sec:rational-core}
Let $(Z',\lambda)$ be a principally polarized abelian variety of dimension
$G'$ over a field $F$ of characteristic $p$, with the very ample line
$\mathcal L'=((1,\lambda)^*\mathcal P)^3$, and for a geometric abelian
subvariety $i_J:J\hookrightarrow Z'_{\overline F}$ put
$b(J)=\sqrt{\deg(i_J^\vee\lambda i_J)}$, so
that~\eqref{eq:volume} holds.

\begin{lemma}\label{lem:subvariety-separable-definition}
  Every geometric abelian subvariety of $Z'$ is defined over a finite
  separable extension of $F$.
\end{lemma}

\begin{proof}
  Choose a prime $\ell'\ne p$. The $\ell'$-power torsion of a geometric
  abelian subvariety $B'$ is Zariski dense in $B'$ and lies in
  $Z'[\ell'^\infty](F^{\rm sep})$, because the ambient division schemes are
  finite étale. In projective coordinates defined over $F$, expand the
  coefficients of an equation of $B'$ in a basis of $\overline F$ over
  $F^{\rm sep}$. Evaluating on these torsion points shows that each
  resulting equation with coefficients in $F^{\rm sep}$ vanishes on $B'$.
  So the ideal of $B'$ is generated over $F^{\rm sep}$, and finite
  presentation gives a finite separable field of definition.
\end{proof}

\begin{proposition}[Rational core]\label{prop:rational-core}
  Let $J\subsetneq Z'_{\overline F}$ be an abelian subvariety with
  $b(J)\le D'$, where $D'\ge1$, and put $K_{G'}(D')=(G'!\,24^{G'}D')^{G'+1}$.
  There are a proper abelian $F$-subvariety $H'\subset Z'$, possibly zero,
  with $H'_{\overline F}\subset J$, and an integer $1\le u\le K_{G'}(D')$,
  such that $[u]Q\in H'(F)$ for every $Q\in Z'(F)$ lying in $J$. If
  $H'\ne0$, then $b(H')\le K_{G'}(D')$.
\end{proposition}

The intersection of the Galois conjugates of $J$ is Galois invariant but
may be disconnected and nonreduced; its reduced identity component is the
required subvariety, and the order of its component group is the
multiplier. The point is to bound both by intersecting only boundedly many
conjugates.

\begin{proof}
  If $J=0$, take $H'=0$ and $u=1$. Otherwise, by
  Lemma~\ref{lem:subvariety-separable-definition}, the conjugates $J^\tau$,
  $\tau\in\Gal(F^{\rm sep}/F)$, form a finite family; no bound on their
  number is needed. Work over $\overline F$. Start with $T=J$ and put
  $V=(T_\red)^0$. If $V\not\subset J^\tau$ for some $\tau$, replace $T$ by
  $T\cap J^\tau$; the new reduced identity component lies in
  $V\cap J^\tau\subsetneq V$, so its dimension drops. After at most
  $\dim J$ such replacements, $V$ lies in every conjugate. So $T$ is an
  intersection of $m'\le\dim J+1\le G'$ conjugates.

  Let $W=\bigcap_\tau J^\tau$. Then $V\subset W\subset T$, so
  $V=(W_\red)^0$, and $V$ is Galois invariant because $W$ is. By
  Lemma~\ref{lem:subvariety-separable-definition} and finite Galois
  descent, there is an abelian $F$-subvariety $H'$ with $H'_{\overline F}=V$.
  Only $V$, not $T$, is claimed to be Galois invariant; all reductions and
  identity components are taken over $\overline F$.

  A point $Q\in Z'(F)$ lying in $J$ lies in every $J^\tau$, hence in
  $T(\overline F)$. The component group of $T_\red$ is killed by its order
  $u=\#\pi_0(T_\red)$, also when $p\mid u$, so $[u]Q\in V$; as $Q$ is
  rational, $[u]Q\in H'(F)$.

  For the bounds put $C=G'!\,6^{G'}D'$. By~\eqref{eq:volume}, each conjugate
  has $\mathcal L'$-degree at most $C$, so Lemma~\ref{lem:mixed-bezout}
  gives
  \[
    \gamma(T_\red)\le4^{G'(m'-1)}C^{m'}\le(4^{G'}C)^{G'+1}=K_{G'}(D').
  \]
  Every component has positive integral degree and $V$ is one of them, so
  this bounds $u$ and, when $H'\ne0$, also $b(H')\le\deg_{\mathcal L'}V$.
  Finally $\dim H'\le\dim J<G'$.
\end{proof}

\subsection{Strict dimension descent}\label{sec:strict-descent}
Return to the normalized ambient $Z$ of dimension $G$ over $K$. Let
$R_{g,p}(D)$ be as in Theorem~\ref{thm:multiplicity}, and for $1\le n\le G$
and $D\ge1$ put
\[
  \delta_n(D)=n\,n!\,6^nD\sum_{c=1}^nc!\bigl(2(n+1)R_{g,p}(D)\bigr)^c,
\]
\[
  \mathsf E(D)=\max_{n\le G}\mathsf E(n,\delta_n(D),1),\qquad
  \mathsf a(D)=\max_{n\le G}\mathsf a(n,\delta_n(D),1),
\]
and
\[
  M_{g,p}(D)=\mathsf a(D)\cdot K_G\bigl(\lceil\mathsf E(D)\rceil\bigr).
\]

\begin{lemma}[Capture and rational descent]\label{lem:capture}
  Let $H,\sigma,s,t$ be as in Theorem~\ref{thm:multiplicity}, and let
  $Q\in H(K)_\tor$. There are a proper abelian $K$-subvariety
  $H'\subsetneq H$ and an integer $1\le n_Q\le M_{g,p}(D)$ such that
  $[n_Q]Q\in H'(K)$. If $H'\ne0$, then $b_Z(H')\le M_{g,p}(D)$. The bound
  depends only on $g$, $p$ and $D$, and there is no lower bound on the
  order of $Q$ (for $Q=0$ the order is $1$).
\end{lemma}

\begin{proof}
  Let $n=\dim H$ and work on $\mathsf A=H_{\overline K}$ with the symmetric
  very ample line $\mathcal L_H$, for which $(\mathcal L_H^n)\le n!6^nD$
  by~\eqref{eq:volume}. Every point of $\langle Q\rangle$ is a rational
  torsion point, so $\ord_x(\sigma)\ge t$ there. Lemma~\ref{lem:covering}
  gives a proper closed $X\subsetneq H_{\overline K}$ containing
  $\langle Q\rangle$ with $\gamma(X)\le\delta_n(D)$, using
  $(s+1)/t\le R_{g,p}(D)$. Proposition~\ref{prop:geometric-capture} with
  $\varepsilon=1$ gives a proper geometric abelian subvariety
  $J\subsetneq H_{\overline K}$ and $1\le a\le\mathsf a(D)$ with $[a]Q\in J$
  and $\deg_{\mathcal L_Z}J\le\mathsf E(D)$, hence $b_Z(J)\le\mathsf E(D)$ by
  \eqref{eq:volume}. Proposition~\ref{prop:rational-core}, applied in $Z$ to
  $J$ and the rational point $[a]Q$, gives an abelian $K$-subvariety $H'$
  with $H'_{\overline K}\subset J\subsetneq H_{\overline K}$ and
  $1\le u\le K_G(\lceil\mathsf E(D)\rceil)$ with $[ua]Q\in H'(K)$, and
  $b_Z(H')\le K_G(\lceil\mathsf E(D)\rceil)$ if $H'\ne0$. Put $n_Q=ua$. The
  degrees are measured throughout in the restriction of the one fixed line
  $\mathcal L_Z$.
\end{proof}

\begin{theorem}[Strict dimension descent]\label{thm:strict-descent}
  Put, for integers $D\ge1$,
  \[
    \Phi_{g,p}(D)=\max\Bigl\{D,\ \max_{1\le d\le D}\lceil M_{g,p}(d)\rceil
    \Bigr\}.
  \]
  This is a nondecreasing integer-valued function with $\Phi_{g,p}(D)\ge D$,
  depending only on $g$ and $p$. For every positive-dimensional abelian
  $K$-subvariety $H\subset Z$ with $b_Z(H)\le D$ and every
  $Q\in H(K)_\tor$ there are an abelian $K$-subvariety $H'\subsetneq H$ and
  an integer $1\le n\le\Phi_{g,p}(D)$ with $[n]Q\in H'(K)$. If $H'\ne0$,
  then $b_Z(H')\le\Phi_{g,p}(D)$.
\end{theorem}

\begin{proof}
  The stated properties of $\Phi_{g,p}$ are clear from its definition.
  Theorem~\ref{thm:multiplicity} gives $s,t,\sigma$ for $H$, and
  Lemma~\ref{lem:capture} gives $H'$ and $n=n_Q$ with
  $n\le M_{g,p}(D)\le\Phi_{g,p}(D)$ and $b_Z(H')\le M_{g,p}(D)\le
  \Phi_{g,p}(D)$ when $H'\ne0$.
\end{proof}

%% file: abelian-ubc/descent.tex
\section{The torsion bound}\label{sec:descent}

We now prove Theorem~\ref{thm:ubc}. The essential feature is that every
descent step stays inside the one ambient $Z$, so that
Lemma~\ref{lem:ambient} bounds the number of steps by eight. Forming a
new ambient after each step would lose this bound.

\subsection{Point orders for simple varieties}
Let $\Phi_{g,p}$ be as in Theorem~\ref{thm:strict-descent}. One budget
controls both the current degree and the accumulated multiplier. Define
\begin{equation}\label{eq:recursion}
  D_0=1,\qquad D_{i+1}=D_i\,\Phi_{g,p}(D_i)\quad(0\le i<8),\qquad
  N_g(p)=\max\{C_g(p),D_8\},
\end{equation}
with $C_g(p)$ from Lemma~\ref{lem:constant}. These are finite integers
depending only on $g$ and $p$, and $D_0\le D_1\le\cdots\le D_8$ since
$\Phi_{g,p}\ge1$.

\begin{theorem}[Point orders]\label{thm:point-orders}
  Let $A$ be a $K$-simple abelian variety of dimension $g$ over
  $K=\F_p(T)$. Every point of $A(K)_\tor$ has order at most $N_g(p)$.
\end{theorem}

\begin{proof}
  Let $Q\in A(K)_\tor$. If $A_{\overline K}$ is isogenous to a constant
  abelian variety, the order of $Q$ is at most $C_g(p)$ by
  Lemma~\ref{lem:constant}. Otherwise form $A_*$, $Z$ and the point
  $Q_0\in Z(K)_\tor$ of Section~\ref{sec:normalized-ambient}; it has the
  same order as $Q$, because $A_*\to A$ is bijective on $K$-points and
  $A_*\to Z$ is injective.

  Put $H_0=Z$ and $M_0=1$. We construct abelian $K$-subvarieties
  $H_0\supsetneq H_1\supsetneq\cdots$ and integers $M_i\ge1$ such that
  \[
    [M_i]Q_0\in H_i(K),\qquad M_i\le D_i,\qquad
    b_Z(H_i)\le D_i\ \text{ if }H_i\ne0 .
  \]
  These hold for $i=0$ since $b_Z(Z)=1$. If $H_i\ne0$, apply
  Theorem~\ref{thm:strict-descent} to $H_i$, with $D=D_i$, and to the
  rational torsion point $[M_i]Q_0\in H_i(K)$. It gives an abelian
  $K$-subvariety $H_{i+1}\subsetneq H_i$ and an integer
  $1\le m_i\le\Phi_{g,p}(D_i)$ with $[m_iM_i]Q_0\in H_{i+1}(K)$, and
  $b_Z(H_{i+1})\le\Phi_{g,p}(D_i)\le D_{i+1}$ if $H_{i+1}\ne0$. Put
  $M_{i+1}=m_iM_i\le\Phi_{g,p}(D_i)D_i=D_{i+1}$.

  By Lemma~\ref{lem:ambient} the chain reaches $H_j=0$ with $j\le8$. Then
  $[M_j]Q_0=0$, so the order of $Q$ divides $M_j\le D_j\le D_8$.

  Each application of Theorem~\ref{thm:strict-descent} uses the data of
  the current $H_i$ (its Néron model, component groups and canonical
  metrics), while its constants depend only on $g$, $p$ and $D_i$; the
  stable toric and good places and the inertia action are the same for
  all nonzero $H_i$ (Remark~\ref{rem:fixed-ambient}). No lower bound on
  the order of $[M_i]Q_0$ is needed; it may be $1$.
\end{proof}

\subsection{From orders to the group}

\begin{lemma}[Group size]\label{lem:group-size}
  Let $A$ be an abelian variety of dimension $h$ over a field $F$ of
  characteristic $p$, and suppose every point of $A(F)_\tor$ has order at
  most $N$. Then $A(F)_\tor$ is finite and $\#A(F)_\tor\le N^{2h}$.
\end{lemma}

\begin{proof}
  Every torsion point is killed by $N!$, so $A(F)_\tor\subset
  A[N!](\overline F)$, which is finite. A finite abelian group contains a
  point whose order is its exponent $e$; hence $e\le N$, and
  $A(F)_\tor\subset A[e](\overline F)$. Write $e=p^ae'$ with $p\nmid e'$.
  Then $\#A[e'](\overline F)=e'^{2h}$, and $\#A[p^a](\overline F)=p^{af}$,
  where $f\le h$ is the $p$-rank. Hence
  $\#A(F)_\tor\le e'^{2h}p^{ah}\le e^{2h}\le N^{2h}$.
\end{proof}

\subsection{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:ubc}]
  First let $K=\F_p(T)$. Put
  \[
    B(p,g)=\Bigl(\max_{1\le h\le g}N_h(p)\Bigr)^{2g}.
  \]
  If $C/K$ is $K$-simple of dimension $h$, then
  Theorem~\ref{thm:point-orders} and Lemma~\ref{lem:group-size} give
  \begin{equation}\label{eq:simple-size}
    \#C(K)_\tor\le N_h(p)^{2h}.
  \end{equation}
  For an arbitrary abelian variety $A/K$ of dimension $g$, choose a
  nonzero $K$-simple abelian subvariety $C\subset A$ and form the quotient
  $A\to A/C$. On rational torsion its kernel is $C(K)_\tor$ and its image
  lies in $(A/C)(K)_\tor$. Induction on the dimension
  and~\eqref{eq:simple-size} give
  \begin{equation}\label{eq:general-size}
    \#A(K)_\tor\le\max_{h_1+\cdots+h_r=g}\ \prod_{i=1}^rN_{h_i}(p)^{2h_i}
    \le\Bigl(\max_{1\le h\le g}N_h(p)\Bigr)^{2g}=B(p,g),
  \end{equation}
  where all $h_i$ are positive. Nothing in this argument fixes a
  polarization or a reduction type of $A$, and the $p$-primary torsion is
  included.

  For a general prime power $q=p^f$, the bound~\eqref{eq:prime-field} of
  Remark~\ref{rem:base-field} gives $B(q,g)=B(p,fg)$. Over finite
  extensions of $\F_q(T)$ apply Proposition~\ref{prop:finite-extension}.
\end{proof}

\begin{remark}[Dependence of the constants]\label{rem:constants}
  Unwinding the definitions, $B(p,g)$ is obtained from
  \[
    C_{g,p}=2g^2p^{g-1},\quad d_g=(\ell-1)\#\GL_{2g}(\F_\ell),\quad
    R_{g,p}(D)=16G\Lambda_{g,p}(D),\quad
    K_G(D)=(G!\,24^GD)^{G+1},
  \]
  through $M_{g,p}$, $\Phi_{g,p}$ and~\eqref{eq:recursion}, with $G=8g$.
  Each is defined in the text; the resulting bound is very large, and no
  attempt has been made to optimize it.
\end{remark}